\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks]{hyperref}
\newcommand{\certrepo}{\url{https://github.com/xttglobal/cylinder-wake-hopf-bifurcation}}
\hypersetup{pdftitle={A Hopf bifurcation in the wake of a circular cylinder},pdfauthor={Julius Chandler}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{computation}[theorem]{Computation}
\newtheorem*{theoremAx}{Theorem A}
\makeatletter
\newenvironment{theoremA}{\begin{theoremAx}\phantomsection\def\@currentlabel{A}}{\end{theoremAx}}
\makeatother
\theoremstyle{definition}

\theoremstyle{remark}

\DeclareUrlCommand\code{\urlstyle{tt}\Urlmuskip=0mu\relax}
\newcommand{\verif}{\par\smallskip\noindent\emph{Verification.}\ }
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Rd}{\mathrm{Re}_D}
\newcommand{\St}{\mathrm{St}}
\newcommand{\dd}{\,{\rm d}}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\la}{\lambda}
\newcommand{\om}{\omega}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\diag}{\operatorname{diag}}

\newcommand{\dual}[2]{\langle #1,#2\rangle}
\newcommand{\grad}{\nabla}
\newcommand{\lap}{\Delta}
\newcommand{\Om}{\Omega}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\curl}{\operatorname{curl}}

\newcommand{\loc}{\mathrm{loc}}
\newcommand{\per}{\mathrm{per}}
\newcommand{\V}{\mathcal V}
\newcommand{\B}{\mathcal B}
\newcommand{\K}{\mathcal K}
\newcommand{\T}{\mathcal T}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ten}[1]{\,10^{#1}}
\begin{document}
\title[A Hopf bifurcation in the wake of a circular cylinder]{A Hopf bifurcation in the wake of a circular cylinder}
\author{Julius Chandler}
\address{XTT, Dubai, United Arab Emirates}
\email{contact@xtt.com}
\urladdr{https://orcid.org/0009-0002-4023-0380}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\thanks{The results, proofs and Lean formalisation in this paper were produced by AI systems in research directed by the author at XTT}
\date{Version 2, 3 January 2027. First version posted on Zenodo on 20 December 2026, \href{https://doi.org/10.5281/zenodo.25445417}{doi:10.5281/zenodo.25445417}}
\begin{abstract}
We prove that the steady flow past a circular cylinder undergoes a Hopf bifurcation. For the two-dimensional Navier--Stokes equations outside a disc, with a uniform stream at infinity, we construct a reflection-symmetric steady solution for diameter Reynolds numbers from 46.88 to 46.98. A simple pair of eigenvalues of its linearisation crosses the imaginary axis at a Reynolds number between 46.9279214 and 46.9279524, with Strouhal number between 0.11607050 and 0.11607069. Near the crossing, time-periodic solutions exist exactly on the side of higher Reynolds number. They are smooth up to the cylinder and unique up to time translation, and their frequency increases with the Reynolds number. The proof verifies Galdi's conditions, in a form stated here, and carries out the bifurcation reduction. It combines an explicit approximate wake, an energy estimate near the cylinder coupled to the far Oseen integral equation, a scalar reduction for the crossing eigenvalue and adjoint estimates for the second-order responses. The proof is computer-assisted. Lean checks that the theorem, apart from the smoothness statement, follows from two published theorems, certified computations, data checks and analytic steps proved here.
\end{abstract}
\maketitle

\section{Introduction}
The oscillating wake behind a circular cylinder, the K\'arm\'an vortex
street, is the standard example of a Hopf bifurcation in fluid
mechanics. Experiments and computations have located the onset of
periodic shedding near diameter Reynolds number 47 since the
1980s~\cite{PMB,Jackson}. Galdi~\cite{Galdi} reduced the existence of
the bifurcation to conditions on a steady solution: its linearisation
must be invertible, must have a simple pair of imaginary eigenvalues
with no resonance at their multiples, and this pair must cross the
imaginary axis with nonzero speed. We are not aware of a verification
of these conditions at any Reynolds number. Even a steady solution of the no-slip problem that
attains the prescribed stream at infinity was known only at small
Reynolds number~\cite{FS,KR}; for other boundary data with nonzero
velocity at infinity see~\cite{HW}. We prove that the conditions hold near
diameter Reynolds number $46.928$, and we determine the side and the
frequency of the bifurcating periodic flows. Section~\ref{formal} describes a Lean
formalisation, which checks that Theorem~A follows from two published
theorems, the certified computations, checks of stored data and the
analytic steps proved in the paper, taken as hypotheses.

Three features make this hard. The domain is unbounded, and in the
plane a finite Dirichlet integral does not control the velocity at
infinity. The wake decays slowly and anisotropically, so that the
steady solution must be estimated in weighted norms all the way to
infinity. The crossing must be located exactly, as the zero of an
analytic function, and the frequency of the periodic flow differs from
that of the linear mode already at first order.

\subsection{Setting and result}
The fluid occupies the plane outside a disc of radius $R$, with
kinematic viscosity $\nu_{\rm kin}$ and stream speed $U_\infty$ at
infinity. Our length, speed and time units are $R$, $U_\infty$ and
$R^2/\nu_{\rm kin}$, as in~\cite{Galdi}. With $f_{\rm Hz}$ the
frequency in cycles per second, $\la$ Galdi's Reynolds number and $\om$
the dimensionless angular frequency,
\[
 \Rd=2RU_\infty/\nu_{\rm kin}=2\la,\qquad
 \St=2Rf_{\rm Hz}/U_\infty=\om/(\pi\la),\qquad
 \om=2\pi f_{\rm Hz}R^2/\nu_{\rm kin}.
\]
Write $K_{\rm osc}$ for half the time average of the squared spatial
$L^2$ norm of the velocity minus its time mean.

Galdi's three conditions at a steady solution, stated precisely in
Section~\ref{criterion}, are: (H1) the linearisation about the steady
flow has trivial kernel on the steady space; (H2) the linearisation in
$L^2$ has an algebraically simple eigenvalue $\ii\om_0$, $\om_0>0$, and
$\ii k\om_0$ is not in its spectrum for any integer $k\ge2$; (H3) the
real part of this eigenvalue has nonzero derivative along the steady
branch. Section~\ref{criterion} gives the version of these conditions
used here, (H1$'$)--(H3$'$), with the sign conventions of the
derivative of Galdi's equation. The steady flow below is written as an
explicit field $C$ plus a correction $g$; the field $C$ is a spline on
$1<r<5\times10^5$ joined to an asymptotic wake expansion beyond, and is
specified completely in Section~\ref{base}.

\begin{theoremA}\label{main}
For the no-slip problem in the exterior of the unit disc the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For $46.88\le\Rd\le46.98$, that is, $\la\in I=[23.44,23.49]$,
there is a real analytic branch of reflection-symmetric steady
solutions, extending locally beyond both ends, at which \textup{(H1$'$)}
holds. For each $1<q<6/5$ the disturbance $w=C+g$ and the pressure
gradient are analytic in $X^{2,q}\times L^q$ (Section~\ref{criterion}),
and $\sup_{|x|>a}|w(x)|\to0$ uniformly on $I$ as $a\to\infty$. The
total velocity is $e_1+w$ and, with $r=|x|$,
\[
 \norm{\grad g}_{L^2(1<r<1600)}<1.437\ten{-8},\qquad
 \norm{g}_{L^\infty(r>1600)}\le3.045\ten{-7}.
\]
\item On $46.9216\le\Rd\le46.9342$, that is, $\la\in J=[23.4608,23.4671]$,
the $L^2$ linearisation has an algebraically simple conjugate pair of
eigenvalues $\mu,\bar\mu$, with $\Im\mu>0$ and $\Re(\dd\mu/\dd\la)>.007$.
This pair crosses the imaginary axis exactly once on $J$. At the
crossing $\mu(\la_0)=\ii\om_0$ and
\begin{align*}
 46.9279214&<\Rd<46.9279524,& .11607050&<\St<.11607069,\\
 23.4639607&<\la_0<23.4639762,&8.5560509&<\om_0<8.5560587 .
\end{align*}
Conditions \textup{(H1$'$)--(H3$'$)} hold at $\la_0$, and nonconstant
time-periodic solutions bifurcate from this branch there.
\item Locally in flow, parameter and frequency, such solutions exist
precisely for $\la>\la_0$. For each such $\la$ they are unique up to
time translation. Both $\om$ and $\St$ increase with $\Rd$.
The right derivatives along the periodic family at the crossing satisfy
\[
 .001342<\frac{\dd\St}{\dd\Rd}<.006739,\quad
 .5625<\frac{\dd\om}{\dd\la}<1.3581,\quad
 17.87<\frac{\dd K_{\rm osc}}{\dd\la}<51.40 .
\]
\end{enumerate}
\end{theoremA}

The periodic flows in (iii) are classical solutions, smooth in space and
time up to the wall (Corollary~\ref{smooth}). Scott~\cite{Scott} asked for a proof
that a nonconstant time-periodic classical solution exists at Reynolds
numbers from around $50$ to $1000$. The corollary gives one at every
Reynolds number slightly above the crossing, near $46.93$.

\emph{What is not proved.} We prove nothing about the stability of the
steady flow or of the periodic flows. We do not show that this crossing
is the first or the only instability along the steady branch. Its
location is consistent with the observed onset of shedding near
$\Rd=47$, and no more is claimed. Here and below \emph{supercritical}
means only that the periodic family lies on the side $\la>\la_0$. The
flow is two-dimensional, in the unbounded plane. We do not prove that
the steady solution is unique outside the box~\eqref{box},
nor that it coincides with the solutions of~\cite{FS} or with Leray's
construction. The proof is
computer-assisted; Section~\ref{arithmetic} and Appendix~\ref{rounding}
state the arithmetic used.

\subsection{What was known}
Finn and Smith~\cite{FS} solved the planar exterior problem with a
prescribed nonzero stream for small Reynolds number. Another approach,
due to Leray, prescribes zero wall velocity and the outer velocity on
expanding circles. Amick~\cite[Theorem~29(c)]{Amick} proved
nontriviality of the limit for the symmetric construction. Korobkov,
Pileckas and Russo proved uniform convergence at infinity of planar
exterior solutions of finite Dirichlet integral~\cite[Theorem~1.2]{KPR1}
and nontriviality of the expanding-domain limit without
symmetry~\cite[Theorem~1.1]{KPR2}. Identifying the limit with the
prescribed stream is a separate step; Korobkov and Ren~\cite[Theorem~1]{KR}
did so for small Reynolds number depending on the geometry. Van Baalen's
downstream analysis~\cite{VB} and Guillod and Wittwer's vorticity
asymptotics~\cite{GW} describe the far field of a given flow. We need
instead a bound on the defect of an explicit field throughout the
exterior.

Galdi~\cite{Galdi} gave sufficient conditions for a time-periodic
bifurcation past a cylinder. The mean flow may have a wake too large
for $L^2$, whereas the oscillation can be sought in $L^2$; treating the
two separately avoids asking for a spectral gap at zero. Computer-assisted
proofs for the Navier--Stokes equations include a Hopf bifurcation for
a forced flow on a square with Navier boundary conditions~\cite{AK},
periodic orbits of the forced equations on the three-torus~\cite{BBLV}
and steady flows on bounded three-dimensional domains~\cite{LNO}.
Spectral methods also give such proofs for semilinear equations on
unbounded domains~\cite{CLN}. We are not aware of one for an obstacle
in an unbounded domain with a nonzero stream at infinity.

After the first version of this paper was posted, Tveide~\cite{Tveide} and
Padhi~\cite{Padhi} announced computer-assisted proofs of time-periodic
flows past a cylinder, at a Reynolds number between $45.9$ and $47.9$ and
at $50$ respectively. We do not use their work.

Experiments and computations put the onset near $\Rd=47$~\cite{PMB,Jackson,Williamson,KM},
and identify the sensitive region of the wake~\cite{GL}.
Barkley~\cite{Barkley} distinguished the frequency of the linearisation
about the steady flow from that obtained from the time-mean flow.
Sipp and Lebedev~\cite[eqs.~(2.29), (2.35)]{SL} give, in units
$U_\infty/(2R)$, the angular frequency $.74+(3.3+31)\eps$ of the
periodic flow, where $\eps=1/46.6-1/\Rd$. This gives $\St_c\simeq.1178$, about $1.5\%$ above our value, and
$\St'_c\simeq.00251$, inside our interval.

\subsection{Idea of the proof}
We write down an explicit approximate steady flow: a spline near the
cylinder, joined far downstream to a potential flow plus a Gaussian wake
and its corrections. Its residual is small in norms adapted to the
wake. The exact steady flow is found by a contraction near it. Close to
the cylinder an energy estimate controls the correction; it is proved by
showing that a finite quadratic form has the right number of negative
squares, so that no small singular value can be missed. Far from the
cylinder the correction solves the Oseen integral equation, with
explicit bounds on the convolution against the wake. The two regions
communicate only through finitely many observations of the inner
solution at the outer points. Differentiating the construction in the
Reynolds number gives the speed of the branch.

For the crossing, a rotated and shifted quadratic form is coercive up
to a finite-rank correction. Counting the eigenvalues of the correction
shows that the linearisation has at most one small singular value near
the expected frequency, and none near its multiples. A scalar Schur
complement then reduces the eigenvalue problem to the zero of one
analytic function, located by Rouch\'e's theorem. The side and the
frequency of the periodic flows follow from the third-order coefficient
of the bifurcation equation. It depends on the forced mean flow and the
forced second harmonic, which we estimate through adjoint equations
rather than by solving them accurately.

We use Galdi's Proposition~3.1~\cite{Galdi} only at zero background, and
give the argument corresponding to his Theorem~4.1 for the derivative
of his equation~(1.1). The other imported results are the Helmholtz
decomposition, Stokes regularity, the de Rham pressure theorem, the
Calder\'on--Zygmund inequality and the analytic implicit function
theorem. For~\cite{Galdi} we use the numbering and text of
arXiv:1506.02945v1, its only arXiv version; we have not compared the
numbering with the journal version.

\emph{Computations.} Each numerical step is stated as a numbered
Computation: the exact inequality, for which parameters and on which
set. Each is followed by how it was verified: the arithmetic,
what the program tests and the size of the cover. All roundings are
enclosed, by exact integer or rational arithmetic, interval and ball
arithmetic, directed rounding, or an a-posteriori check of a
floating-point proposal whose stored values then enter the test.
Section~\ref{arithmetic} lists the computations and
Appendix~\ref{rounding} gives the rounding model once. The programs
and records are at
\begin{center}\certrepo.\end{center}
The 46 input arrays of the programs (1.44~GB) are in a separate data
deposit (\href{https://doi.org/10.5281/zenodo.25445345}{doi:10.5281/zenodo.25445345}); their SHA-256 digests are listed in the
repository.

\section{Equations and bifurcation criterion}\label{criterion}
Let $\Om=\{x\in\R^2:r>1\}$. In wake coordinates the total velocity
$U_b=e_1+w$ satisfies
\begin{equation}\label{NS}
 \partial_t w-\Delta w+\la(e_1+w)\cdot\grad w+\grad P=0,\qquad
 \diver w=0,\quad w|_{r=1}=-e_1,\quad w(\infty)=0.
\end{equation}
Symmetry means that reflection in the first coordinate axis acts on
the value as on the argument. Galdi's disturbance is $u(x)=-w(-x)$.
It has wall value $e_1$, and its drift velocity in the equation is
$u-e_1$. Pressure is taken modulo spatial constants, which may depend on time.

For $1<q<\infty$ write $H_q$ for the $L^q$ closure of solenoidal test
fields, $\mathbb P_q$ for the Helmholtz projection and $D^{1,q}$
for distributions with gradient in $L^q$. For $1<q<6/5$ in $X^{2,q}$ require
\[
 v\in L^{3q/(3-2q)},\quad v_2\in L^{2q/(2-q)},\quad
 \grad v\in L^{3q/(3-q)},\quad
 \partial_1v,\ \grad v_2,\ \grad^2v\in L^q .
\]
Use the sum norm and impose divergence zero and zero trace for
$X^{2,q}_0$. The steady assertion is in $X^{2,q}\times D^{1,q}$ for
every such $q$. The sum norm on $X^{2,q}$ is equivalent to the one on pp.~7--8 of~\cite{Galdi},
which uses only $v_1$ in the first term. On unit patches the local
$W^{2,q}$ estimate and embedding bound $v_2$ uniformly by its
$L^{2q/(2-q)}$ norm, its gradient in $L^{3q/(3-q)}$ and its second
derivatives in $L^q$. Interpolation supplies the first exponent.
The same patch argument gives decay at infinity from the tails.
Let $\mathcal Z=H^2(\Om)^2\cap H^1_0(\Om)^2\cap H_2$ be the space of solenoidal
$H^2$ fields with zero trace on the wall $r=1$.
Equivalently $\mathcal Z=W^{2,2}\cap\mathcal D^{1,2}_0$, where the second factor
is the Dirichlet completion of solenoidal tests. Its elements are
functions, not classes modulo constants, since the tests vanish at the wall.
Indeed the completion gives local $H^1$ convergence up to the wall by
radial Poincar\'e. Conversely cut off a zero-trace field at radius $a$,
correcting the divergence on $a<r<2a$ by the scaled Bogovski\u{\i}
operator. The divergence has integral zero by the wall flux and the
gradient cost is $O(a^{-1}\norm v_{2,r>a})$. On the bounded annulus
use solenoidal $H^1_0$ density, then let $a$ tend to infinity.
We complexify the spaces when taking Fourier coefficients. Pairings
are linear in their first slot. With $U_b$ now steady, set
\begin{align}
 A v&=\mathbb P_2[\Delta v-\la(U_b\cdot\grad v+v\cdot\grad U_b)],
 &D(A)&=\mathcal Z,\label{lin}\\
 N(v,h)&=\mathbb P((v\cdot\grad)h).
\end{align}
Use $A_s:X^{2,q}_0\to H_q$ for the corresponding steady operator.
The projection in $N$ is taken in the target space. In Galdi's frame
the convection in the generator is
$\la(\partial_1v-u\cdot\grad v-v\cdot\grad u)$. Both minus signs follow
by differentiating (1.1), as in (3.18) of~\cite{Galdi}, which reads
$L(\la)v=\mathbb P[\Delta v+\la(\partial_1v-u(\la)\cdot\grad v-v\cdot\grad u(\la))]$.
Equation (3.1) there prints
$v\mapsto\mathbb P[\Delta v+\la_0(\partial_1v-u_0\cdot\grad v+v\cdot\grad u_0)]$,
with a plus on $v\cdot\grad u_0$; so does (3.2), and (3.5) refers
back to (3.1). Reflection sends $w$ to $u$ and $e_1+w$ to $u-e_1$,
preserving the bilinear sign. We use (3.18) for the continuation
also where p.~21 refers to (3.21), the periodic operator.

\subsection{The three conditions}
At a steady solution the conditions used here are
\begin{description}[leftmargin=14mm,style=multiline]
\item[(H1$'$)] $\ker A_s=0$ on the full zero-wall space.
\item[(H2$'$)] $\ii\om_0$, $\om_0>0$, is an algebraically simple eigenvalue
of $A$ and $\ii k\om_0$ is in its resolvent for every integer $k\ge2$.
\item[(H3$'$)] $\Re\mu'(\la_0)\ne0$ for the continuation of that eigenvalue
along the steady branch.
\end{description}
Here $A'$ differentiates the steady solution too. For $\tau=\om t$
write the perturbation as $m+W(\tau)$, with $m\in X_0^{2,q}$ and
\[
 W\in\mathcal W=
 H^1_{\per}(0,2\pi;H_2)\cap L^2_{\per}(0,2\pi;\mathcal Z),\qquad
 \overline W^{\,t}:=(2\pi)^{-1}\int_0^{2\pi}W\dd\tau=0 .
\]
The neighbourhood in Theorem~A uses these norms and $|\om-\om_0|$,
$|\la-\la_0|$. We prove the local assertion in these four variables
for the derivative just specified. Index zero upgrades exclusion
of eigenvalues at the higher multiples to a resolvent assertion.

\subsection{The oscillatory inverse}
Let $\V_\kappa$ be the solenoidal subspace of $H^1_0(\Om)^2$ with
$\norm v_{\V_\kappa}^2=\norm{\grad v}_2^2+\kappa\norm v_2^2$,
$\kappa>0$. Write $\mathcal M:\V_\kappa\to\V_\kappa^*$ for the
velocity mass pairing and $L(\mu)$
for the weak form of $\mu-A$. For $\mu=\ii b$, $b\ne0$, the uniform
stream form multiplied by $1-\ii\eta\operatorname{sgn} b$ has real
part at least
\[
 d^2+\eta |b|n^2-\eta\la dn\ge (d^2+\eta |b|n^2)/2,\qquad
 d=\norm{\grad v}_2,\quad n=\norm v_2,\quad 0<\eta\le |b|/\la^2 .
\]
The unrotated drift has purely imaginary diagonal. Lax--Milgram
therefore gives an isomorphism. The perturbation is the divergence
of $\la(v\otimes w+w\otimes v)$. Multiplication by $w$ into $L^2$ is
compact by local Rellich compactness and uniform decay. This proves
index zero. For data $j\in H_2$ the Stokes right hand side is
$F=j-\ii b v-\la(U_b\cdot\grad v+v\cdot\grad U_b)$.
Here $U_b$ is bounded and
$\norm{v\cdot\grad U_b}_2\le\norm v_{q/(q-1)}
\norm{\grad U_b}_{2q/(2-q)}$. The first factor is bounded by the
planar $H^1$ norm. Uniformly in $b$,
\[
 \norm{\grad^2v}_2+\norm{\grad p}_2
 \le C_\Om(\norm F_2+\norm v_{H^1}).
\]
Indeed normalise the pressure to mean zero on $2<r<4$.
Testing with a bounded divergence right inverse controls its $L^2$
norm there by the right hand side. The same argument on $1<r<5$
with this normalisation and local Dirichlet Stokes regularity
up to the smooth wall~\cite[Ch.~IV]{Book} give the estimate inside $r=4$.
For a cutoff $\chi$ rising from zero to one on $2<r<4$ the plane
equations for $\chi v,\chi p$ have data
$\chi F-2\grad\chi\cdot\grad v-v\Delta\chi+p\grad\chi$
and divergence $d_\chi=\grad\chi\cdot v\in H^1$. Take curl first
as in Section~\ref{regsteady}. Away from frequency zero the second
derivatives of $\chi v$ are order-zero multipliers of the data
and of $\grad d_\chi$, hence bounded in $L^2$. Any polynomial
difference vanishes by dilation since $\chi v\in L^2$. Recover
the pressure gradient from the equation.
This proves the estimate and gives $\mathcal Z$ successively along a chain.

For large $|b|$ take $\eta=1$. The perturbation costs at most
$2\sqrt2\la\norm w_\infty nd$, which can be absorbed. Testing against
$v$ now gives $|b|n+|b|^{1/2}d\le C\norm{L(\ii b)v}_2$ on operator
data. Stokes regularity gives the same bound for $\norm{\grad^2v}_2$
on the left, with a changed constant. Thus Fourier inversion is bounded
into $\mathcal W$ after removing the two simple resonant directions.
For the first harmonic let $p,z$ be right and left null vectors at
$\ii\om_0$ and $d_p=(p,z)_2$. Simplicity gives $d_p\ne0$, since otherwise
$\mathcal M p$ would be in the range and there would be a chain of length two.
Project onto $p$ by $(\,\cdot\,,z)_2/d_p$. Use the conjugate projection
at $-1$.
Thus $A^*z=-\ii\om_0 z$. Write $\Pi$ for the sum of the two
Fourier projections. By Parseval and the preceding uniform estimate,
$\om_0\partial_\tau-A$ maps $(1-\Pi)\mathcal W$ isomorphically onto
$(1-\Pi)L^2_{\mathrm{per},0}(0,2\pi;H_2)$, where the last zero denotes
zero time mean.

\subsection{What has to be computed at third order}\label{reduction}
The equation for $v=m+W$ is
$\om\partial_\tau v-Av+\la N(v,v)=0$, interpreted on the mean with
$A_s$. The products are analytic between the indicated spaces.
Use the consistent Helmholtz projections on intersections and project
the difference from the time mean into the zero-mean target.
The trace theorem for $H^1_\tau L^2_x\cap L^2_\tau H^2_x$
gives time continuity into $(L^2,H^2)_{1/2,2}=H^1$ by extension.
The mean space embeds
in $L^\infty$ with gradient in $L^{2q/(2-q)}$, and
$W\cdot\grad W$ belongs to $L^2_\tau L^2_x$ by the $L^4$ product
estimate and to $L^1_\tau L^q_x$ by pairing $L^{2q/(2-q)}$ with
$L^2$. For the mixed products use boundedness of $m$ and pair
$W\in L^\infty_\tau L^{q/(q-1)}_x$ with $\grad m$.
For steady products use the two component exponents defining
$X^{2,q}$ and boundedness. These are the estimates behind the split
in~\cite{Galdi}.

Once $A_s$ is invertible, the analytic implicit function theorem
solves the complementary equation with prescribed leading term
$\Re(a p\e^{\ii\tau})$, $a\in\C$. The projection of the first Fourier
equation, $(\,\cdot\,,z)_2/d_p$, is then real analytic in
$(a,\bar a,\la,\om)$. Translation in $\tau$ multiplies $a$ and this
projection by the same unit complex number. Hence only monomials
$a^{j+1}\bar a^j$ occur, and the projection equals
$\tfrac a2F(\sigma,\la,\om)$, $\sigma=|a|^2$, with $F$ real analytic
(\cite[Ch.~VIII]{GS}). At the crossing
\[
 F_\la=-\mu',\qquad F_\om=\ii .
\]
Indeed the terms with differentiated complementary vector pair to
zero and differentiation of the eigenvalue equation gives
$\mu'=(A'p,z)_2/d_p$. Thus the real Jacobian of
$(\la,\om)\mapsto(\Re F,\Im F)$ at $\sigma=0$ is
$\left(\begin{smallmatrix}-\Re\mu'&0\\-\Im\mu'&1\end{smallmatrix}\right)$,
with determinant $-\Re\mu'\ne0$ by (H3$'$).
The zero-amplitude complementary solution is zero. This proves the
assertion about the local family, including the exhaustion of nearby
nonconstant solutions, directly with the signs of~\eqref{NS}.
The translated family depends analytically on phase in $\mathcal W$
by the action on $a$. Its phase derivative is therefore in
$L^2_\tau\mathcal Z$. Hence $W\in C_\tau\mathcal Z$ and compactness of its time
image in $C_0(\overline\Om)$ gives uniform spatial decay.

\begin{corollary}\label{smooth}
Let $w=w_\la+m+W$ be one of the nonconstant periodic solutions of
Theorem~A(iii), where $w_\la$ is the steady field and $\tau=\om t$. With a
suitable pressure $P$, the pair $(w,P)$ is $C^\infty$ on
$\R\times\overline\Om$ and solves~\eqref{NS} pointwise, and
$\sup_\tau\sup_{|x|>a}|w(\tau,x)|\to0$ as $a\to\infty$. Consequently, for
every $\Rd$ slightly above $2\la_0$ and $\nu=2/\Rd$, the velocity
$u(x,s)=e_1+w(\om s/\la,x)$ is a nonconstant classical solution of
\[
 \partial_su-\nu\lap u+u\cdot\grad u+\grad p=0,\quad \diver u=0,\quad
 u|_{r=1}=0,\quad u(\infty)=e_1,
\]
with period $2\pi\la/\om$ in $s$.
\end{corollary}
\begin{proof}
\emph{Time.} Fix $\la$, $\om$ and $a$. Translation of $\tau$ by $\vartheta$ is an
isometry of $\mathcal W$ and multiplies $a$ by a unit complex number. By
uniqueness in the implicit function theorem $W(\cdot+\vartheta)$ is the solution
with the multiplied amplitude, so $\vartheta\mapsto W(\cdot+\vartheta)$ is real
analytic into $\mathcal W$. Its derivatives at $\vartheta=0$ are the distributional
derivatives of $W$. Thus $\partial_\tau^kW\in\mathcal W$ for every $k\ge0$.
In particular $\partial_\tau^kW$ and $\partial_\tau^{k+1}W$ belong to
$L^2_\tau\mathcal Z$, and $\partial_\tau^kW\in C_\tau\mathcal Z$.

\emph{Space.} Write $H^j_{\loc}$ for $H^j$ on bounded subsets of
$\overline\Om$, up to the wall. Put $v_k=\partial_\tau^kw$. We claim that for each
$\tau$ and $k$ there is a pressure $P_k$ with
\[
 -\lap v_k+\grad P_k=F_k:=-\om\partial_\tau^{k+1}W
 -\la\,\partial_\tau^k\bigl((e_1+w)\cdot\grad w\bigr),\qquad \diver v_k=0,
\]
and $v_k$ equals $-e_1$ on the wall for $k=0$ and vanishes there for
$k\ge1$. Add the steady, mean and zero-mean equations, whose
projections remove gradients in $L^q$, $L^q$ and $L^2$. The sum shows that
$-\lap w-F_0$ annihilates solenoidal test fields for almost every $\tau$.
By the time step this pairing is smooth in $\tau$, so $-\lap v_k-F_k$
annihilates them for every $\tau$ and $k$, and de Rham's theorem gives
$P_k$. On the bounded annulus in use we normalise $P_k(\tau)$ to mean
zero. Its $L^2$ norm there is then bounded by those of $\grad v_k$ and
$F_k$, and likewise for differences at two times.

The steady field $w_\la$ is smooth up to the wall on
bounded sets (Section~\ref{regsteady}). The fields $m$ and $W(\tau)$ are
bounded, and their gradients are in $L^{2q/(2-q)}$, with exponent above 2,
and in $H^1$ respectively. Hence $F_0(\tau)\in L^2_{\loc}$, and regularity for the
stationary Stokes system at a smooth boundary~\cite[Ch.~IV]{Book} gives
$w(\tau)\in H^2_{\loc}$. Differences of $w$ at two times are differences
of $W$, so $v_k\in C_\tau H^2_{\loc}$ for every $k\ge0$.

Suppose that $v_k\in C_\tau H^j_{\loc}$ for every $k\ge0$ and some $j\ge2$.
In the plane $H^j_{\loc}$ is an algebra and multiplies $H^{j-1}_{\loc}$ into
itself. By the product rule $F_k\in C_\tau H^{j-1}_{\loc}$ for every $k$.
The same Stokes estimate, applied also to differences at two times,
gives $v_k\in C_\tau H^{j+1}_{\loc}$ for every $k$. By induction this holds
for all $j$ and $k$, and Sobolev embedding shows that $w$ is $C^\infty$ on
$\R\times\overline\Om$. Then
$\grad P=\lap w-\om\partial_\tau w-\la(e_1+w)\cdot\grad w$ is smooth, and so is
$P$ when it is normalised to vanish at a fixed point.

\emph{Infinity and scaling.} The steady field decays by Theorem~A(i), $m$
by the patch argument following~\eqref{NS} and $W$ by the compactness
noted before the corollary. The solution is not constant, since the
component along $p$ of its first Fourier coefficient, taken with the
projection $(\,\cdot\,,z)_2/d_p$, is $ap/2\ne0$. Finally divide~\eqref{NS} by $\la=\Rd/2$
and put $s=\la t$, $p=P/\la$.
\end{proof}

At $(\la_0,\om_0)$ expand the solution as
\[
 v=\Re(ap\,\e^{\ii\tau})+\sigma M+(a^2h\,\e^{2\ii\tau}+\bar a^2\bar h\,\e^{-2\ii\tau})+O(|a|^3),
\]
so that $a^2h$ is the coefficient of $\e^{2\ii\tau}$. The first
Fourier coefficients are $v_{1}=ap/2$ and $v_{-1}=\bar a\bar p/2$.
In $\la_0N(v,v)$ the coefficients of $\e^{0}$ and $\e^{2\ii\tau}$ at
order $|a|^2$ are $\tfrac{\la_0\sigma}2\Re N(p,\bar p)$ and
$\tfrac{\la_0a^2}4N(p,p)$. Hence
\begin{equation}\label{responses}
 -A_s M=-\tfrac{\la_0}2\Re N(p,\bar p),\qquad
 (2\ii\om_0-A)h=-\tfrac{\la_0}4 N(p,p).
\end{equation}
The coefficient of $\e^{\ii\tau}$ in $\la_0N(v,v)$ at order $a|a|^2$ is
$\tfrac{\la_0a\sigma}2\{N(M,p)+N(p,M)+N(h,\bar p)+N(\bar p,h)\}$.
The complementary part of the first coefficient pairs to zero with $z$,
because $(\ii\om_0-A)^*z=0$. Set $\B(f,g;z)=(N(f,g)+N(g,f),z)_2$.
Projecting by $(\,\cdot\,,z)_2/d_p$ and dividing by $a/2$ gives
$F_\sigma$ below. Differentiating $F(\sigma,\la(\sigma),\om(\sigma))=0$
at $\sigma=0$ gives the second identity:
\begin{equation}\label{F}
 F_\sigma=\frac{\la_0}{d_p}\{\B(M,p;z)+\B(h,\bar p;z)\},\qquad
 \mu'\la_\sigma=\ii\om_\sigma+F_\sigma .
\end{equation}
Also $K_{\rm osc}=\sigma\norm p_2^2/4+O(\sigma^2)$, since the time
average of $\norm{\Re(ap\,\e^{\ii\tau})}_2^2$ is $\sigma\norm p_2^2/2$.
This explains why an approximation to the eigenvalue alone is
insufficient. In particular a small pairing $d_p$ amplifies errors in
both forced solves. We shall estimate the outputs of these solves
directly by using adjoint equations.

\subsection{Notation}
Some letters carry more than one meaning. The table lists them with
the section where each meaning is introduced. Other subscripted
constants are defined where they first occur.
\[
\begin{array}{lll}
 \text{symbol}&\text{meaning}&\text{section}\\\hline
 \kappa&\text{mass weight of }\V_\kappa&\ref{criterion},\ \ref{spectest}\\
 \kappa_w&\text{lower wake weight }.0044&\ref{base}\\
 \mathcal Z,\ Z&\text{domain of the Stokes operator; adjoint trial field}&\ref{criterion};\ \ref{cross}\\
 q&\text{Lebesgue exponent; the symbol }|\zeta|^2-\ii\la\zeta_1&\ref{criterion};\ \ref{steady}\\
 q_f,q_a,\ q_b&\text{convolution caps; Bernoulli variable}&\ref{steady};\ \ref{base}\\
 M,\ \mathcal M&\text{mean response, also radii of balls; mass operator}&\ref{criterion},\ \ref{steady};\ \ref{criterion}\\
 h,\ h_\la,\ h_k&\text{second harmonic; }\la-\la_c\text{; velocity factors}&\ref{criterion};\ \ref{base}\\
 P,\ P(\zeta),\ P_b&\text{pressure; Fourier projection; base pressure}&\ref{criterion};\ \ref{steady};\ \ref{base}\\
 \B,\ B,\ B_i&\text{bilinear form; operator in }a(u,z)\text{; spline basis}&\ref{criterion};\ \ref{steady};\ \ref{base}\\
 D&\text{region }1<r<1600&\ref{base}
\end{array}
\]

\section{From residuals to solutions}\label{base}
We fix the approximate field throughout, including in the tests of
the linear problems, and state every estimate in terms of errors in
that field.

\subsection{A field specified to infinity}
Put $\xi=\log r$, $\theta=\arg x$ and $h_\la=\la-\la_c$, where
$\la_c$ is the nearest binary64 number to $23.465$.
We use a stream function $\Psi$ for the \emph{total} velocity
$\grad^\perp\Psi=(\partial_2\Psi,-\partial_1\Psi)=e_1+C$ and a
Bernoulli variable $q_b=P_b+\la(|e_1+C|^2-1)/2$. Thus if
\[
 f=-\Delta C+\la(\partial_1C+C\cdot\grad C)+\grad P_b,\quad
 Z_b=\e^{-2\xi}(\Psi_{\xi\xi}+\Psi_{\theta\theta}),
\]
then in the polar frame
\begin{equation}\label{rf}
 rf=(q_{b,\xi}-\la Z_b\Psi_\xi-Z_{b,\theta},
       q_{b,\theta}-\la Z_b\Psi_\theta+Z_{b,\xi}).
\end{equation}
The coefficients defining $C,P_b$ are exact binary numbers, stored
in the array \code{base_spline.npz} of the data deposit; its SHA-256
digest is listed in the repository, and \code{DATA.md} there gives
its layout. Use $-\pi\le\theta\le\pi$ and extend the stream oddly and $q_b$ evenly.

On $0\le\theta\le\pi$ the inner formula for $\Psi$ is
\[
 (\e^\xi-(1+2\xi)\e^{-\xi})\sin\theta+
             \sum_{i,j} c_{ij}(h_\la) B_i(\xi) B_{ij}(\theta).
\]
For $q_b$ use the same tensor sum with the Bernoulli coefficients,
all radial rows and no added term. Both are tensor splines of
degree 12 on the stored knots, and each coefficient is a polynomial
of degree 5 in $h_\la$. The array also stores a wake force
$F_{\rm wake}$ as such a polynomial; write $F=F_{\rm wake}(h_\la)$.
This construction imposes both wall traces. Farther out we replace
the spline by a sum of a harmonic function off the positive axis and a function concentrated
in the wake. With $t=r^{-1/2}$ and $y=\sqrt{\la}\theta/(2t)$, the
leading terms of $\Psi-r\sin\theta$ are
\[
 \frac{F}{2\la}(1-\theta/\pi)-\frac{F}{2\la}\operatorname{erfc} y .
\]
The first term accounts for transport outside the wake. The second
cancels its jump. A term proportional to
$r^{-1}(\log r\sin\theta+(\pi-\theta)\cos\theta)$ is needed even
for good matching of the first few orders.
Blend the two scalar fields on the single interval from radial
knot 167 to knot 174 with weight $\chi=10z^3-15z^4+6z^5$,
$z=(\xi-\xi_{167})/(\xi_{174}-\xi_{167})$. Recover
$P_b=q_b-\la(|\grad\Psi|^2-1)/2$. The first two derivatives of
$\chi$ vanish at both ends. Thus divergence is preserved,
and no surface force occurs at either end. The axis
conditions in Section~\ref{basecheck} give a $C^2$ stream, piecewise
$C^3$, and locally Lipschitz pressure. In particular the residual is
a function. Generating the coefficients by least squares plays no
part in the estimates.

The harmonic velocity and its first two derivatives are
$O(r^{-1-j})$, $j=0,1,2$. In the concentrated part, up to a factor
$C_n(1+|\theta|/t)^{-n}$ for any fixed $n$, the orders in $t$ are
one for velocity, two for its second component and the gradient,
three for the longitudinal derivative, the gradient of the second
component and all second derivatives. Indeed differentiation across
the wake costs $t$, along it $t^2$, using $|\sin\theta|\le|\theta|$.
The leading term in $q_b$ cancels $\la C_1$ in forming $P_b$, so
the pressure gradient has order three plus $O(r^{-2})$. The area
element in $(r,\theta/t)$ is $\sqrt r\dd r\dd(\theta/t)$. Thus order
$d$ suffices in $L^p$ if $dp>3$. These bounds give membership in
the spaces of Section~\ref{criterion}. They hold locally uniformly
for complex $\la$ as well, since the cutoffs are independent of
$\la$ and $\Re\la>0$. Hence the field is analytic in those spaces
and in bounded velocity and gradient norms.

\subsection{Measuring the error}
The equation for $g$ is
\begin{equation}\label{cor}
 -\Delta g+\la\partial_1g+\la Bg+\grad p=-f-\la g\cdot\grad g,
 \qquad Bv=C\cdot\grad v+v\cdot\grad C.
\end{equation}
The energy solve reaches $R_2=6400$ and the integral equation starts
at $R_1=1600$. We prove equality on the overlap.

Write $D_a=\{1<r<a\}$, $D=D_{R_1}$, $A_{12}=\{R_1<r<R_2\}$ and
$O=\{r>R_1\}$. Subscripts on integrals can also specify sets by
inequalities. The plane Oseen tensor $E$ is defined by
\[
 \widehat E(\zeta)=\frac{I-\zeta\zeta^T/|\zeta|^2}
                              {|\zeta|^2+\ii\la\zeta_1}.
\]
Sources in convolutions are extended by zero. Count the following
five rows from zero, taking Euclidean length in the third row:
\[
 [v]=(v_1,v_2,\partial_1v,\partial_2v_1,\partial_2v_2).
\]
In $O$ set $L=\la(r-x_1)$ and
\[
 W_k=(1+r)^{-a_k}(1+L)^{-b_k},\quad w_k^*=\alpha_k W_k,\qquad
 \begin{array}{c|ccccc}
 k&0&1&2&3&4\\\hline
 a_k&1/2&1&3/2&1&3/2\\
 b_k&1/2&0&1/2&1&1/2\\
 \alpha_k&1&.5085&5.2205&6.4201&5.8808
 \end{array}
\]
The extra powers on $\partial_1$ express the slow evolution along
the wake. Put
\[
 G=\max(1,\min(r,5\ten6)/R_2),\quad
 \gamma=\min(1,(r/R_2)^{3/2}),\quad \eta_k=G h_k w_k^*.
\]
The fixed factors $h_k$ below allow for differentiation close to
the cut and for angular variation away from the wake. Let
$d=r-R_1$, $m_L=\min(1,L/900)$, $e_d=\exp(-d/20000)$.
Let $p_d$ be log-linear in $\log d$ (that is, interpolate $\log p_d$)
through $(.05,80),(1,4.5),(80,1)$, continued with logarithmic slope
$-.6$ to the left and zero to the right. Put
$u_d=\max(1,40m_L/\sqrt{\max(d,1)})$ for $d\le1601$, and one after.
Use
\begin{align*}
 h_0&=\max(1,5m_L e_d),&
 h_1&=1.2\max(1,\min(6,4d^{-.3})),\\
 h_2=h_4&=1.1 p_du_d,&
 h_3&=\max(p_du_d,2500m_L\max(d,1)^{-.3}e_d\max(1,d^{-.6})).
\end{align*}
For $d>120000$ replace these by $(1,1.2,1.1,1,1.1)$.
The space $\mathcal U$ consists of measurable tuples with finite
norm $\max_k\operatorname {ess\,sup}|v_{[k]}|/\eta_k$. The rows are
independent. In particular $Bv$ and $v\cdot\grad u$ on this space
mean the indicated algebraic products.

For $F_*=33.1$ set
\begin{align*}
 \widehat w_k&=F_* |[Ee_1]_k|+1.1 F_*^2 c_k r^{-1/2}W_k
                +d_k+\mathbf1_{r>R_2}\,.02w_k^*,\\
 c&=(.002836,.000545,.004296,.027554,.004296),\\
 d_k&=7/r^2\quad(k<2),\qquad d_k=14/r^3\quad(k\ge2).
\end{align*}
For positive row bounds $a$ write
\[
 \Phi_i[a]=\widehat w_0 a_2+\widehat w_1 a_{i+2}
               +\widehat w_2 a_0+\widehat w_{i+2}a_1,\quad i=1,2 .
\]
Thus $\Phi$ bounds $B$ given the envelope for $C$. Let $N_k[a]$
denote the absolute convolution bound for $[E*F]_k$ obtained with
$|F_i|\le\la\Phi_i[a]\mathbf1_O$. Take absolute values of each
kernel entry before integrating and combine the two bounds for row
2 in Euclidean norm.

\[
\begin{array}{c|c|l}
\text{set}&\text{radii}&\text{control}\\\hline
D&1<r<1600&\text{energy, zero trace at 1}\\
A_{12}&1600<r<6400&\eta,\ \gamma\eta\\
O&r>1600&\eta,\ d=r-1600\downarrow0\text{ from outside}\\
\text{filled disc}&0\le r<1600&\text{plane potentials and lifts only}
\end{array}
\]
The inverse derivative weights vanish at the cut from outside.
Use essential bounds, taking the appropriate one-sided limits on
each side of any weight break.
\begin{computation}\label{basecomp}
For $\la\in I$, $|[C]_k|\le\widehat w_k-\mathbf1_{r>R_2}\,.02w_k^*$
in $O$. With $\rho=6.16\ten{-10}$ and $\rho_w=4.26\ten{-9}$,
\[
 \left|\int_D f\cdot v\right|\le\rho\norm{\grad v}_{2,D},\qquad
 2\norm{r(1+\log r) f}_{2,D}\le\rho_w
\]
for $v$ vanishing on the cylinder. In $O$,
$|f_i|\le m\la\Phi_i[\eta]$, $m=10^{-8}$, with
$m_a=2.35\ten{-9}$ in place of $m$ on $A_{12}$. More strongly, on
$I'=[23.4401,23.4899]$ the residual at one parameter is bounded by the
envelope at any other: $|f_{\la,i}|\le m\,l\,\Phi_{l,i}[\eta_l]$ in $O$
for independent $\la,l\in I'$.
\end{computation}
\verif The test of~\eqref{rf} uses angular primitives in $D$ and
pointwise polynomial bounds beyond it (Section~\ref{basecheck}). The
base programs expand the field on every cell of the
common refinement of the spline meshes, in exact integer fixed point
with Lemma~\ref{onestep} for the derivatives (A.1), and integrate the
residual norms with upward rounding (A.2). They cover 17\,378 cells on
the 112 strips inside $r=1600$, 29\,082 cells on all 174 strips, the
1\,490 cells of the join, the 72 compact charts of the wake beyond the
spline and the analytic tail. The records give $\rho<6.147730\ten{-10}$,
$\rho_w<4.237790\ten{-9}$, $m<7.63\ten{-9}$ and $m_a<2.297\ten{-9}$. In
$O$ each spatial cell compares the supremum of the residual over the
parameter interval with the infimum of the envelope over it, which gives
the independent-parameter form. A separate exact rational test reconstructs the spline coefficients
from the stored data and checks the derivative enclosures on 527 cells
(40\,722 coefficients).

Put $K_b=[2\,{\rm fl}(11.72),2\,{\rm fl}(11.745)]$ with nearest
binary64 rounding. Each of the 180 lines beginning with \code{q}
in \code{exterior/runs/local_rows.txt} gives a closed radial interval,
a closed interval for $|\theta|\sqrt{\la r/2}$ and five bounds in
thousandths. Define $Q_k(x)$ at fixed physical $x$ by the maximum
over all bins met for \emph{any} $\la\in I\cup K_b$, taking both
neighbours on faces and $.77$ wherever no improvement is available.
Thus the function used in the comparison is independent of the
evaluation parameter. On angular sectors the comparison takes a further
maximum over the outward bounds for both coordinates.
\begin{computation}\label{conv}
On $I$ one has, at every target in $O$,
\[
 N_k[\eta]\le (Q_k(x)+10^{-9})\eta_k,\quad 0\le Q_k(x)\le .77,\qquad
 N_k[\gamma\eta]\le(.92+10^{-9})\gamma\eta_k.
\]
On $A_{12}$, $\widehat w_k\ge\kappa_w\eta_k$ for $k=0,1$,
$\kappa_w=.0044$. Beyond $R_2$, $Gh_k\le937.5$ for $k=0,1$.
Throughout $O$, $(\eta_0^2+\eta_1^2)^{1/2}\le.35$.
\end{computation}
The small additions cover the decimal endpoints of $I$ and may be
dropped on $I'$. The velocity bound follows from $h_0^2\le1+L$,
$h_1\le7.2$ up to $d=120000$ and the cap in $G$.
On $A_{12}$ the second summand in $\widehat w_k$ gives the lower
ratio $1.1F_*^2 c_k/(\alpha_k h_k\sqrt r)$. For $k=0$ even
$h_0\le5$ gives more than $.0085$. For $k=1$ use $7.2$ up to
$d=(2/3)^{10/3}$, giving more than $.00448$. Then
$d^{.3}/\sqrt r$ increases up to $4^{10/3}$, and afterwards
$h_1=1.2$ gives more than $.0134$.
\verif The convolution bounds are reduced in Section~\ref{farcheck} to
upper bounds of integrals of explicit majorants over cells. On bounded
target ranges the programs evaluate them in
binary64 with outward rounding and their own elementary functions
(A.2), on 24\,972 target rectangles in six coverage tests, accepting
26\,638 leaves; an exact rational sweep checks that the accepted leaves
cover each target domain. The smallest slack against $Q_k$ is
$2.70\ten{-6}$. The open strip at $r=1600$ uses
$393(1+2\cdot506)$ cells, and the unbounded range uses exact
rational interval tests.
The two pointwise bounds on $A_{12}$ and beyond $R_2$ are the rational
comparisons above.

\section{The steady solution}\label{steady}
\subsection{An energy solve with a prescribed far field}
Let $H=H^1_{0,\sigma}(\Om)$ be the solenoidal zero-trace space,
$V$ its completion for $\norm{v}_V=\norm{\grad v}_2$. Radial
integration from the wall controls every local $L^2$ norm.
With $u\in H$, $z\in V$, use
\[
 a(u,z)=\int_\Om\grad u:\grad z-\la\int_\Om u\cdot\partial_1z
                      +\la\int_{D_{R_2}}Bu\cdot z .
\]
For $u\in V$ and $z\in H$ integrate the drift the other way.
The conventions agree on their common domain.

\begin{computation}\label{inf}
For every $\la\in I$ there is a finite list $\psi_j\in V$, each
equal outside a disc to the adjoint Oseen convolution of a compactly
supported finite vector measure, with the following property. For
each $u\in H$ one can take $z=a_0u+\sum a_j\psi_j$ with
$0\le a_0\le c$, $|a_j|\le c\norm u_V$, $c$ independent of $u$, so that
\[
 a(u,z)\ge\norm u_V^2,\qquad \norm z_V\le2\norm u_V .
\]
\end{computation}
\verif Section~\ref{energycheck} reduces this to a lower bound for a
quadratic form on cells of a mesh in $(\log r,\theta)$, separately for
symmetric and antisymmetric fields, and to a count of negative squares.
The programs assemble the cell forms in ball arithmetic
(A.3) on $261\times72$ and $261\times78$ cells and eliminate with the
signed rule of A.4. The counts are $76\,504$ and $82\,794$ negative
squares, equal to the test dimensions, and zero for the negated test
blocks. Combine the orthogonal parity forms before rescaling to obtain
one common coefficient of $u$.

\begin{lemma}\label{S}
There is a linear map $S:V^*\to V$, of norm at most two, with
$a(Sb,z)=b(z)$ for $z\in H$ of bounded support. It commutes with
reflection. For $\ell\in V^*$ define
\[
 d(\ell)=\inf_z\{\norm z_V+2\norm{\ell-a(\cdot,z)}_{V^*}\}
\]
over these same tests. Then $|\ell(Sb)|\le d(\ell)\norm b_{V^*}$.
\end{lemma}
\begin{proof}
Fix $\la$. The tests, constants and all little-oh estimates in
this proof refer to this fixed parameter.
Add $\eps(u,z)_2$ to $a$ on $H$, $\eps>0$. With $B$ omitted the
form is coercive. The local term is compact by Rellich compactness
and the trace theorem, integrating $C\cdot\grad u$ by parts with
its outer boundary term. Thus the perturbed problem has index zero.

The tests can have infinite $L^2$ norm. With
$q=|\zeta|^2-\ii\la\zeta_1$, replace the adjoint multiplier $P(\zeta)/q$
on the measure $m$ of a test by $P(\zeta)/(q+\eps)$, $P$ the projection
onto $\zeta^\perp$. The change $-\eps P\widehat m/(q(q+\eps))$ tends to
zero in $L^1$ in frequency and, multiplied by $|\zeta|$, in $L^2$, and
smoothly on an annulus outside the measure and $D_{R_2}$; splicing it in
by cutting off its stream there gives $\psi_j^\eps\in H$ converging in
$V$, with $|a(u,\psi_j^\eps-\psi_j)+\eps(u,\psi_j^\eps)_2|\le
o(1)\norm u_V$ by the two adjoint equations outside the splice annulus.
The mass term on
$a_0u$ has favourable sign. Consequently testing the regularised
problem with the modified $z$ gives injectivity and the bound
$\norm{u_\eps}_V\le(2+o(1))\norm b_{V^*}$. Solve by index zero.
Take a diagonal weak limit on a countable dense linear span in
$V^*$. The uniform norm bound gives convergence on that same
subsequence for every fixed datum by approximation, and gives
linearity. Reflection commutes by uniqueness before passage to the
limit. Compact tests pass to the limit, so $S$ is a bounded right
inverse on these tests.
The stated estimate follows on adding and subtracting $a(Sb,z)$.
\end{proof}

\subsection{Information passed across the overlap}
For a solenoidal field $y$ smooth in $r\le2$ let
$L_y=\grad^\perp(\chi\psi_y)$, where
$\grad^\perp\psi_y=y$, $\psi_y(0)=0$ and $\chi$ is one up to
$r=1$, zero from $r=2$, with the decreasing quintic of
Section~\ref{base} between. For a target $x\in O$ choose a scalar
row of $E(x-z)$, allowing any unit combination for row 2. Regard
it as a field $\phi_x(z)$ in the source variable. Write
\begin{align*}
 \ell_x(v)&=\la\int_D Bv\cdot\phi_x-a(v,L_{\phi_x}),\\
 s_b[y](z)&=-\la\int_{D_b}By\cdot z+a(L_y,z),\qquad b=R_1,\ 1800 .
\end{align*}
In forms with a lift use $\partial_1$ on the first argument.
These functionals on $V$ have bounded support. We also evaluate
$\ell_x$ on local zero-wall fields.

Suppose the datum in Lemma~\ref{S} has compactly supported density
$b_0\in L^{4/3}$ and $c=Sb_0$. On $O$ its row is
\begin{equation}\label{rep}
 [c]_k=-\la[E*(\mathbf1_{A_{12}}Bc)]_k-\ell_x(c)
                    +\int_\Om b_0\cdot(\phi_x-L_{\phi_x}).
\end{equation}
To see this, pair with a smooth compact target density in $O$.
Use its adjoint Oseen convolution with mass $\eps$, minus the
lift, as test against $u_\eps$. The zero extension of $u_\eps$
is solenoidal in the plane, so the free terms on the convolution
give exactly the desired pairing. The multiplier bound $1/|q|$
against a rapidly decreasing transform gives uniform convergence
of the tests and derivatives on compact sets. The mass term on
the lift vanishes. Fubini gives~\eqref{rep}, first for velocities
and then distributionally for derivatives, since $E,\grad E$ are
locally integrable.

For $y=E*F$ with the source bounds below, $s_{R_1}[y]$ has density
$-\la\mathbf1_D By-\Delta L_y+\la\partial_1L_y+\la BL_y$. Its
last term in~\eqref{rep}, meaning the integral of this whole
density against $\phi_x-L_{\phi_x}$, is exactly
\begin{equation}\label{cancel}
 -\ell_x(y-L_y).
\end{equation}
Indeed after cancellation the difference is
$a_{\rm free}(L_y,\phi_x)-a_{\rm free}(y,L_{\phi_x})$, omitting
$B$. Both terms equal minus the free integral on $r<1$ of $y$
against $\phi_x$, by the direct and adjoint equations on $r<2$
and equality of traces. For $s_{1800}$ there is the additional
term $-\la\int_{R_1<r<1800}By\cdot\phi_x$. All these operations
are local. Near $R_1$, $F=O(1+d^{-.6})$ is locally in $L^{8/5}$.
The bound $|\grad E(z)|\le c/|z|$ locally and fractional integration
give $\grad y\in L^8_{\loc}$. The remote part is smooth locally
by the Oseen bounds below.

Let $\mathcal Y_1$ consist of $E*F$ with $F$ supported on $r\ge1800$
and $|F_i|\le\la\Phi_i[\gamma\eta]$, and $\mathcal Y_0$ of those
supported as sources on $r\ge R_1$ with $|F_i|\le\la\Phi_i[\eta]$.
Use $b_1=1800$, $b_0=R_1$ as cut radii. Define the observation
weight
\[
 \beta_k(x)=.23/(1-Q_k(x)),\qquad
 |R|_\beta=\sup_{k,x}\beta_k(x)|R_{[k]}(x)|/\eta_k(x),
\]
using essential suprema for measurable fields. A large observation
at a target with small feedback costs less.

\begin{computation}\label{obs}
For $\la\in I$ the following are upper bounds. In the lower table
multiply each quantity by $\beta_k/\eta_k$ before taking the supremum
over targets and unit combinations. Add $10^{-6}$ to each entry of
that table on $I$ outside $I'$.
The first table holds for all indicated sources at their respective
cuts, with symmetry required only in the middle column. In the lower
table the incident field can be generated at any independent
parameter in $I$ within its stated source class. Only the sharpened
return estimate following the tables requires the stated equation
at the same parameter.
\[
\begin{array}{c|ccc}
 y&\norm{s_{b_i}[y]}_{V^*}&\text{same, symmetric }y&
             \norm{\grad(y-L_y)}_{2,D}\\\hline
 \mathcal Y_1&T=.00794&T_s=.00571&t_1=.00085\\
 \mathcal Y_0&T_0=.06252&.06252&t_0=.02842
\end{array}
\]
\[
\begin{array}{llr}
 d(\ell_x)&&D_*=24.25\\
 |\ell_x(y-L_y)|&y\in\mathcal Y_1&D_1=.03\\
 |\ell_x(y-L_y)|&y\in\mathcal Y_0&D_0=.9\\
 \norm{\phi_x-L_{\phi_x}}_{4,D}&&D_4=805.6\\
 \tfrac12\norm{(\phi_x-L_{\phi_x})/(r(1+\log r))}_{2,D}&&D_R=.18
\end{array}
\]
On $I'$ one may use $T=.00337$, $T_s=.00169$ for $y\in\mathcal Y_1$
whose source on $1800<r<R_2$ is exactly $-\la By$.
\end{computation}
\verif Sections~\ref{sourcecheck}--\ref{endpoint} reduce the tables to
integrals of the kernel majorants against the source envelopes, a
flux construction and a lift. All are evaluated in binary64 with
directed or outward rounding and the programs' own elementary functions
(A.2). The source integrals dominate the
4\,283, 2\,923 and 5\,133 records of three source tables and give
$T<.0079214$, $T_s<.0057034$, $t_1<.000846$, $T_0<.062497$ and
$t_0<.0284182$. The sharpened return uses 5\,113 linked records and
3\,018 further rectangles and gives $.003113164$ and $.001638433$. The
incident observations cover 18 shells with
2\,304 accepted leaves, with ratios below $.998601$ and $.997674$ to
$D_1,D_0$. The dual witness for $D_*$ uses 58\,072 tests in each of
two anchored integrations and 137 chart records. The lift norms use 40\,391 leaves and 403\,920 exact rational
comparisons and give $805.5940$ and $.1799952$. The second table uses
the Euclidean row in its last two entries.

\subsection{The two incident fields}
We seek $c\in V$, $u\in\mathcal U$ with norms at most $X,M$,
respectively. Use symmetric fields for existence. For given $u$ solve
the following two equations, writing $A_b=\{1800<r<R_2\}$:
\begin{align}
 y_1&=-E*\{\mathbf1_{r>R_2}(f+\la Bu+\la u\cdot\grad u)
                           +\la\mathbf1_{A_b}By_1\},\label{y1}\\
 y_0&=-E*\{\mathbf1_{A_{12}}(f+\la u\cdot\grad u+\la By_0)\}.
 \label{y0}
\end{align}
Set $q_f=.77+10^{-9}$, $q_a=.92+10^{-9}$, omitting the additions
on $I'$. Use the bounds of Computation~\ref{obs} with the indicated
additions understood. Put
\[
 \vartheta=2M/\kappa_w,\quad C_f=(1-q_f(1+\vartheta))^{-1},
 \qquad P_1=M+m,\qquad P_0=C_f(m_a+M^2/\kappa_w).
\]
Here and below $2M\cdot937.5<.02$ and $q_f(1+\vartheta)<1$.
Outside $R_2$ the slack in the velocity envelope absorbs both
terms of the difference of two quadratic products, by putting the
undifferentiated factor in the slack. On the annulus the corresponding
cost is $\vartheta\Phi[\eta]$ per unit difference, or
$M^2\Phi[\eta]/\kappa_w$ for a single product. In~\eqref{y1} the
source outside $R_2$ and the returning term have disjoint supports.
Thus iteration of the rows on $A_b$ in the $\gamma\eta$ norm
preserves the ball of radius $P_1$ and contracts with factor $q_a$.
The analogous argument with $\eta$ on $A_{12}$ uses $q_f$. It gives
\[
 y_i\in P_i\mathcal Y_i,\qquad
 \delta y_1\in\delta M\,\mathcal Y_1,\quad
 \delta y_0\in C_f\vartheta\delta M\,\mathcal Y_0 ,
\]
where $\delta M$ denotes the norm of the input difference. The
restricted-source property is preserved for $y_1$ and its differences.

\subsection{Closing the two estimates}
Put $y=y_1+y_0$, $v=c+y-L_y$, $F_D=-\mathbf1_D(f+\la v\cdot\grad v)$.
Define the new pair by
\begin{align}
 c'&=S(s_{1800}[y_1]+s_{R_1}[y_0]+F_D),\label{cp}\\
 R_{[k]}&=-\ell_x(c')-\ell_x(y-L_y)+\int_D F_D\cdot(\phi_x-L_{\phi_x})
                         -[E*(\mathbf1_O f)]_k,\label{R}\\
 u'&=R-\la[E*(\mathbf1_O(Bu'+u'\cdot\grad u'))].\label{up}
\end{align}
The brackets in~\eqref{up} mean all five rows. The implicit solve
contracts on the ball of radius $M$ if $C_f|R|_\beta\le M$.
Indeed $\beta_k(1-Q_k)=.23$, $\beta_k\le1$ imply
\[
 \beta_k[1-(Q_k+10^{-9})(1+\vartheta)]\ge 1/C_f.
\]
Use the same choice of additions on both sides. Subtracting the two
equations and taking the supremum gives the difference bound
$C_f|\delta R|_\beta$.
Indeed the loss on the left is
$\beta_k10^{-9}+\beta_k(Q_k+10^{-9})\vartheta
\le10^{-9}+q_f\vartheta$ since $\beta_k\le1$.

For zero trace at one,
$\norm v_{4,D}\le C_4\sqrt{R_1}\norm{\grad v}_{2,D}$, $C_4=1.631$.
Indeed with radial and angular energies $E_r,E_\theta$,
$\int|v(r,\theta)|^2\dd\theta\le\log r\, E_r$ and
$\norm v_2^2\le c_2^2 R_1^2 E_r$, where
$c_2^2=(\log R_1)/2-1/4+1/(4R_1^2)$. On a circle $\sup|v|^2$
is at most the mean plus $\int|v||\partial_\theta v|\dd\theta$,
by integrating in both directions. Multiply by the circle integral
and integrate radially. The required fourth power is at most
\[
 \log R_1\max_{0\le t\le1}t
       \left(c_2^2 t/(2\pi)+c_2\sqrt{t(1-t)}\right)<1.631^4
\]
with $t=E_r/(E_r+E_\theta)$.

Let $H_4=23.49 C_4^2R_1$, $K_4=23.49 C_4\sqrt{R_1}D_4$.
H\"older's inequality, Lemma~\ref{S} and Computation~\ref{obs} give
successive bounds for the inner gradient, the data, and the outputs:
\begin{align}
 E_*&=X+t_1P_1+t_0P_0,\qquad
 B_*=T_sP_1+T_0P_0+\rho+H_4 E_*^2,\nonumber\\
 X'&=2B_*,\qquad
 M'=C_f(D_*B_*+D_1P_1+D_0P_0+q_fm+D_R\rho_w+K_4 E_*^2).
 \label{box}
\end{align}
The term $q_fm$ uses the residual in all of $O$. For differences,
including nonsymmetric ones, take the positive linear map
\begin{align}
 e&=\delta X+(t_1+t_0 C_f\vartheta)\delta M,\nonumber\\
 b&=(T+T_0 C_f\vartheta)\delta M+2H_4 E_* e,\nonumber\\
 \mathcal J(\delta X,\delta M)&=
 (2b,C_f[D_* b+(D_1+D_0 C_f\vartheta)\delta M+2K_4 E_*e]).
 \label{dif}
\end{align}
All entries are monotone in the upper bounds used.

\begin{computation}\label{boxes}
On $I$, $(X,M)=(1.33\ten{-8},8.7\ten{-7})$ gives
$X'<1.308\ten{-8}$, $M'<8.662\ten{-7}$, $E_*<1.437\ten{-8}$,
and $\norm{\mathcal J}<.997$ for $\max(50\delta X,\delta M)$.
On $I'$ one may take $(3.62\ten{-9},3.12\ten{-7})$ and
$E_*<4.2\ten{-9}$.
\end{computation}
\verif This is a finite set of scalar inequalities in the constants of
Computations~\ref{basecomp}--\ref{obs}, evaluated in exact rational
arithmetic (A.5).
For $I$ substitute in~\eqref{box}--\eqref{dif} with $2.06$ on the
symmetric image and $2.4$ on unrestricted differences, retaining
two in $d(\ell_x)$. With both endpoint additions this gives image
$(1.307663\ten{-8},8.661040\ten{-7})$ rounded up,
$\det(1-\mathcal J)>.0036788$ and
$\max(j_{11}+50j_{12},j_{21}/50+j_{22})<.996546$ for the entries
of $\mathcal J$. On $I'$ the returning source gives $.00169$ for
the image and $.00337$ for differences. A third exact evaluation
bounds the image and $E_*$ by
$3.61412\ten{-9},3.09958\ten{-7},4.18696\ten{-9}$.
Both closed boxes in the reflection-invariant subspace of
$V\times\mathcal U$ are complete. The smaller box also gives a
contraction by entrywise domination in~\eqref{dif}. Banach's theorem
gives a fixed point, common to both boxes on $I'$ by uniqueness
in the larger one.

\subsection{Agreement and the linearised equation}
Initially $u$ has five independent rows. At a fixed point
$v=c+y-L_y$ is a single local $H^1$ field. In~\eqref{rep} the
lifted $y_1$ datum contributes
$-\ell_x(y_1-L_{y_1})-\la\int_{R_1<r<1800}By_1\cdot\phi_x$.
Together with the $1800<r<R_2$ term of~\eqref{y1} this covers
$A_{12}$. Add~\eqref{y0} using~\eqref{cancel} and subtract
\eqref{up}. Only the source on $A_{12}$ remains for $e=[v]-u$,
\[
 e=-\la[E*(\mathbf1_{A_{12}}Be)].
\]
On the bounded annulus $e\in L^{8/5}$ since $.6(8/5)<1$.
The local kernel is dominated by $C/|x|$, so $I_1:L^{8/5}\to L^8$
and then the local $L^{8/7}$ kernel norm give bounded rows.
The weights are bounded below here. In $\mathcal U$ the restricted
equation has norm at most $.77+10^{-9}$ and kills all five rows,
first on the annulus and then on $O$. Testing the sum of the weak
equations across both circles gives~\eqref{cor}, including the
flux condition. Thus $g=v$ has zero wall trace. The exterior velocity
bound $.35M$ is $3.045\ten{-7}$ or $1.092\ten{-7}$. Beyond the cap,
$|g_1|\le781.25M/\sqrt{1+r}$ and
$|g_2|\le937.5(.5085)M/(1+r)$, uniformly. Local continuity below
upgrades these essential bounds to pointwise ones.

We need an inverse at zero even for perturbations that break symmetry.
Fix any solenoidal zero-wall field $v$ satisfying the two bounds
$\norm{\grad v}_{2,D}\le E_*$, $\norm{[v]}_{\mathcal U}\le M$,
with local $H^1$ regularity. In the construction replace $-f$ by a
smooth compactly supported forcing and each quadratic term by
$v\cdot\grad n+n\cdot\grad v$ with $n$ the corresponding unknown,
using its tuple outside. For the prescribed exterior forcing one
can use a separate solution of~\eqref{y0} with that forcing on
all of $O$ and return on $A_{12}$ only. Its source is a finite
multiple of the class defining $\mathcal Y_0$. The constant term
of the resulting affine map is finite. Its differences satisfy
precisely~\eqref{dif}, since both placements of $v$ were allowed.
The implicit linear solve in~\eqref{up} has a Neumann inverse on $\mathcal U$.
Agreement follows by the same homogeneous annulus equation. Thus
the linearised problem at $C+v$ is solvable for every such forcing.
Here the affine contraction is on $V\times\mathcal U$. It need only
handle compact smooth forces.

\subsection{Regularity, index and identification}\label{regsteady}
In each case local $H^1$ and the planar Sobolev
inequality put the right side of the Stokes equation locally in
$L^q$, including at the wall. Distributional de Rham and local
Dirichlet regularity give $W^{2,q}$ there. On the tail the
integrability criterion for $W_k$ in $L^p$ is
$p a_k+\min(p b_k,1/2)>2$, by integration in angle, with a logarithm
at $pb_k=1/2$. Thus the first component belongs to every $L^p$ with
$p>3$, the second for $p>2$, the longitudinal derivative and
$\partial_2 v_2$ for $p>1$, and $\partial_2 v_1$ for $p>3/2$.
These conclusions apply to the unknown in each solve. They give
the required first-order spaces and all the products in $L^q$.

For clarity, no pressure estimate at infinity is needed here. Cut
off the stream on a bounded annulus to get a bounded solenoidal
field $W$ on the plane, unchanged outside. A stream exists by the
zero flux. Cut off the pressure as well. In
$-\Delta W+\grad\widetilde p=F$ all commutators are supported on
the annulus and $F\in L^q$. Take curl and use divergence. Off
frequency zero,
\[
 \widehat{\partial_i\partial_j W}=
 -\frac{\zeta_i\zeta_j}{|\zeta|^2}P(\zeta)\widehat F .
\]
The right side represents an $L^q$ function by the Riesz transform
theorem. The polynomial difference vanishes since on tests
$R^{-2}\varphi(x/R)$ the two terms are $O(R^{-2})$ and
$O(R^{-2/q})$. This proves $X^{2,q}$ regularity and the equation
recovers the pressure gradient.
Only the curl equation was transformed. Equivalently recover the
$L^q$ gradient as the gradient part in the exterior Helmholtz
splitting once all velocity terms are in $L^q$.
The steady field $\la(e_1+C+g)$ solves the stationary Navier--Stokes
equations with zero forcing and zero wall value, so it is smooth up to
the wall on every bounded part of $\Omega$ \cite[Ch.~IX]{Book}; this is
the regularity used when the correction is evaluated pointwise.

For a background $w=C+v$ in $X^{2,q}$ satisfying the bounds just
used, $-A_s$ has index zero. Indeed reflect and apply
\cite[Proposition~3.1]{Galdi} at zero background. That proposition
states, for $\la_0>0$, $1<q\le6/5$ and $u_0\in X^{2,q}$, that the
operator of its (3.1), displayed in Section~\ref{criterion}, maps the
solenoidal zero-trace space $X^{2,q}_0$
into $H_q$ as a Fredholm operator of index zero. At $u_0=0$ it is the
Oseen operator; we use only this case. On bounded
annuli the added terms are compact by the embeddings of $W^{2,q}$
into continuous functions and $W^{1,q}$. On the tail the four
H\"older pairs for the fixed and varying factors are
\[
 (\infty,q),\quad(3,3q/(3-q)),\quad(3/2,3q/(3-2q)),\quad
 (2,2q/(2-q)),
\]
in order for $w_1,w_2,\partial_1w,\partial_2w$. The fixed norms
tend to zero. The linear solve covers the dense projected compact forces, so closed range
and index zero give an isomorphism. In particular (H1$'$) holds.
Use throughout the larger convex box on $I$, also at the endpoints
of $I'$.
Moreover two solutions in this convex set coincide, since their
difference solves the homogeneous linear equation at their midpoint.

To see continuity take $\la_j\to\la$, write $w_j=w(\la_j)$,
$z_j=w_j-w(\la)$, and use the single inverse at $\la$ on
\[
 -A_s z_j=-(\la_j-\la)\mathbb P_q(\partial_1w_j+w_j\cdot\grad w_j)
                           -\la\mathbb P_q(z_j\cdot\grad z_j).
\]
The products before projection are uniformly bounded in $L^q$
with uniformly small tails. Use the inner energy bound, integrability
of $d^{-.6q}$ at the cut, and the common wake estimates. Thus
$z_j$ is bounded in $X^{2,q}_0$. Local compactness in $H^1$ and $L^{2q/(2-q)}$ gives
a subsequence for which the last product is Cauchy in $L^q$.
The same inverse gives strong convergence. The bounds pass to
the limit by local convergence and almost everywhere convergence
of the rows and convergence of their weights. Midpoint uniqueness identifies the limit, proving
continuity on the closed interval.

The convection product is continuous from $X^{2,q}\times X^{2,q}$
to $L^q$. Pair $\partial_1$ with $L^\infty$ and $\partial_2$ in
$L^2$ with $L^{2q/(2-q)}$. The $L^2$ gradient bound follows by
local Sobolev estimates on a bounded-overlap cover of fixed size,
since the gradient and second-derivative exponents in the estimates
are both below two. The same local estimates give bounded velocity.
Subtract a fixed smooth compact boundary lift. The projected equation
is polynomial in parameter and unknown, with derivative $-A_s$ in
the unknown. The analytic implicit function theorem, continuity
and pressure recovery now give (i). Only the local continuation,
not the numerical bounds, extends beyond $I$.

\section{Speed of the steady branch}\label{vary}
A value enclosure on the real axis does not control an eigenvalue
derivative. We shall use
\begin{equation}\label{speed}
 \norm{\grad g'}_{2,D}\le 6.84\ten{-6},\qquad
 \norm{g'}_{\infty,O}\le .000466 \qquad(\la\in J).
\end{equation}
The only complex continuation used to obtain these numbers is of
explicit functions.

\subsection{The data for a difference}
Here $X,M,H_*$ are $3.62\ten{-9},3.12\ten{-7},4.2\ten{-9}$.
Use the smaller bounds of Computations~\ref{obs} and~\ref{boxes}.
For $r_e=5\ten6$ call the subclass of $\mathcal Y_0$ with source
on $r>r_e$ the distant class. Write $B_b$ for the two transport
terms with coefficient $b$.

\begin{computation}\label{variation}
On $I'$ the four bounds for $\partial_\la f$, in order for the
inner dual norm, inner weighted norm, outer factor and factor
beyond $r_e$, are
\[
 3.87\ten{-10},\quad 5.17\ten{-9},\quad
 1.028\ten{-7},\quad 4.01\ten{-9}.
\]
On all of $O$, for independent $l,\la\in I'$,
$|[\partial_l C(l)]_k|\le11\widehat w_k(\la)$. The dual norm of
$\la\mathbf1_{D_{R_2}} B_{C'}(c+Y)$ for the old $c$ and
$Y=y-L_y$ is bounded by $17.85(X+Y_*)$, where
\[
 Y_*=\max\{1.005(P_1/80+.77P_0/40),\
                      .00008P_1+.00076P_0\}.
\]
We also require the uniform operator bound
\begin{equation}\label{uniformtransport}
 \norm{l\mathbf1_{D_{R_2}}B_{\partial_\tau C(\tau)}v}_{V^*}
 \le17.85\norm v_V\qquad(l,\tau\in I',\ v\in V).
\end{equation}
For the distant class, the annular row bound in $\eta$ units
is $.0024$, and the bounds $T_0,t_0,D_0$ may each be multiplied
by $.0024$.
\end{computation}
\verif The four bounds on $\partial_\la f$ come from the base programs
of Computation~\ref{basecomp}, which carry the parameter derivative
through the same cells (A.1, A.2). The records give
$2.122826\ten{-10}$, $1.542597\ten{-9}$, $7.104\ten{-8}$ and
$40\times1.001\ten{-10}$ against the four stated bounds. Two
programs with directed rounding (A.2) evaluate the
derivative of the explicit field and the transport operator on the
annulus, the exterior sum and both joins. The independent bound is
below $11.602351201+2\cdot3.111322131<17.824996$, the far part below
$8.167005$ and the annular part below $3.555094$. Each run has a
negative control that must be rejected.
The distant price $.0024$ comes from the exterior programs of
Section~\ref{farcheck}. For $Y_*$ the first
entry uses $(\eta_0^2+\eta_1^2)^{1/2}\le1.005/\sqrt r$ on the
annulus and the factor $\gamma$ for $y_1$. The second bounds the
lifted fields inside.
Here $\gamma/\sqrt r\le1/80$. The two lifted supremum bounds
are $.00008,.00076$ per unit incident field, respectively.

The force for $y$ has sum of component $L^1$ norms bounded by
$J_y=781.25\cdot2.89(P_1+P_0)$ by the mass estimate in
Section~\ref{farcheck}. On its support $|y|\le U_y=.35\cdot.77
(P_1+P_0)$. The same holds after truncating the force. Since
$\Re\widehat E=|\zeta|^2\widehat E^*\widehat E$, Plancherel gives
$\norm{\grad y}_2^2\le J_y U_y$. First use smooth compact sources,
approximate in $L^{8/5}$ on compact sets using the logarithmic
singularity for uniform convergence of velocities, then truncate
and use weak compactness. This avoids squaring the singular row
bound at the cut. Consequently
\[
 K_g=(H_*+X+\sqrt{J_yU_y})/23.44+17.85(X+Y_*)
\]
bounds the change per unit parameter in the diffusion and local
transport terms after the rescaling below.

The energy test also applies to a given solution $U$ with finite
energy, zero trace and $U\in L^4$, satisfying $a(U,z)=b(z)$ on compact
tests; each $\psi_j$ lies in $L^4$ by the plane $L^4$ bound on $E$.
Cut its stream, zero on the wall, to zero between $R$ and $2R$.
Since $\norm U_2=o(\sqrt R)$ and the stream is $O(R^{3/2})$ in $L^2$
there, the cut fields converge in $V$ and moving the cutoff across the
drift costs $o(1)$, by integration by parts and skew symmetry. Applying
Computation~\ref{inf} to the cut fields and passing to the limit gives
$\norm U_V\le2\norm b_{V^*}$ and the observation estimate of
Lemma~\ref{S}.

\subsection{A derivative with the velocity fixed}
At the old solution freeze $v=g|_D$ and $u=[g]|_O$ in the formula
\begin{align*}
 Z_l(v,u)={}&-\ell_{x,l}(v)-\int_D(f_l+l v\cdot\grad v)
                                  \cdot(\phi_{x,l}-L_{\phi_{x,l}})\\
 &-[E_l*(\mathbf1_O(f_l+lB_{C(l)}u+l u\cdot\grad u))].
\end{align*}
By~\eqref{R}--\eqref{up}, $u=Z_\la(v,u)$. In particular it is the
whole inner field that is held fixed. We claim
\begin{equation}\label{frozen}
 \limsup_{l\to\la}|Z_l(v,u)-Z_\la(v,u)|_{\beta,l}/|l-\la|
                                                   \le .000196.
\end{equation}

Here $J+[-.0206,.0206]=[23.4402,23.4877]\subset I'$.
Freeze $f$ as well, and freeze $C$ in the outer convolution only.
For one row multiplied by $\beta/\eta(\la)$, the inner and outer
parts have bounds $a+b|l-\la|$ for $|l-\la|\le h=.0206$ real.
Writing $r_0=1.01$, $U=r_0M$, use
\begin{align*}
 a_i&=r_0(D_*X/2+D_1P_1+D_0P_0+D_R\rho_w+K_4 H_*^2),\\
 b_i&=r_0D_*X(18+2/23.44),\\
 a_o&=r_0\cdot.77(m+U+U^2/\kappa_w),\qquad b_o=r_0\cdot.77 U\cdot11 .
\end{align*}
In $a_l(c,\cdot)-(l/\la)a_\la(c,\cdot)$ the drift cancels.
The diffusion costs at most $X/23.44$ per unit change. The remaining
term is
\[
 l\mathbf1_{D_{R_2}}B_{C(l)-C(\la)}c
 =\int_\la^l l\mathbf1_{D_{R_2}}B_{\partial_\tau C(\tau)}c\dd\tau .
\]
By~\eqref{uniformtransport} its dual norm is at most
$17.85X|l-\la|$, within the $18X$ allowance per unit change.
The input to $S$ satisfies $B_*\le X/2$ by~\eqref{box}. Use the observation
witnesses at $l$, including the incident bounds for independent
source and target parameters. The ratio of weights is at most
$(23.49/23.44)^2<r_0$. The outer data contain the frozen residual
$f_\la$, while the convolution and its envelope use $l$. The term $m$
in $a_o$ is justified by the independent-parameter clause of
Computation~\ref{basecomp}, $|f_{\la,i}|\le m\,l\,\Phi_{l,i}[\eta_l]$;
a ratio of weights alone would not compare the Oseen columns. In the
outer bound add back the change of transport from $C(l)$ to $C(\la)$
by Computation~\ref{variation}.

\begin{computation}\label{complexbound}
For complex $l$ with $|l-\la|\le12$ the inner and outer parts of
the row above are holomorphic in $l$ and bounded by $10^{30}$ and
$10^{23}$. The corresponding observation functional is bounded by
$10^{37}$.
\end{computation}
\verif The bounds follow from the comparisons below. Their finite
inputs (coefficient sums of the spline, knot widths, the force and
slope sums and the resulting fractions of the three majorants) are
recomputed in exact rational arithmetic (A.5) from the stored
spline. The record gives the stream sum
$1.352727739803$ and fractions $.021601512$, $.234072$, $.06912$ and
$.1$ of the respective majorants.

In the Oseen formula of Section~\ref{farcheck} one has
$\Re(l/2)>5$ and $|l/2|<18$. For distance $p\ge1$ the exponential
terms in each row are at most $500(1+s)p^{-a_k}\exp(-5s)$, $s=p-x_1$,
by the integral for $K_j$ with $K_1,K_0$ subtracted before
differentiation and $|\sin\theta|\le\sqrt{2s/p}$; potential terms
cost $2/p$ and $2/p^2$. Hence $10^4W_k$ bounds a kernel row, and
$10^4(1+|\log p|)$, $10^4/p$ for $p<1$. On $D$ the coefficient sums of
the active radial splines in powers of 13 are below $1.353$ and the knot
widths give at most 48\,000 per flat derivative, so $|C|,|\grad C|<10^{11}$.
For $r_x>3200$ and $|y|\le1600$ the shift of the weight is controlled
by $\sqrt{L(x)}\le\sqrt{L(x-y)}+1600\sqrt{\la/(2(r_x-1600))}$, which
gives a ratio at most $2\cdot18794/6.4201$ in row 3 and
$2^{3/2}\sqrt{18794}/.5085$ in the others. With $\norm v_4<10^{-6}$,
$\norm v_2<6\ten{-5}$ inside and the loose convolution of
Section~\ref{farcheck} outside, these integrable comparisons give the
majorants and justify holomorphy.

Use the Bernstein ellipse of parameter $R=1100$ on the segment,
contained in that disc. For bound $B$ and degree $n$, truncation
of the Laurent series in $z$ with $l=\la+h(z+1/z)/2$ costs at most
\[
 E_n=\frac{2BR^{-n-1}}{1-1/R},\qquad
 E_n'=\frac{2BR^{-n-1}(n+1)^2}{h(1-4/R)}
\]
in value and derivative by $|T_j'|\le j^2$. At the centre the
absolute Lobatto differentiation weights for odd $n$ sum to $n$
and their second moment is one. Indeed at $x_j=\cos(j\pi/n)$
their magnitudes are $1/(n c_j x_j^2)$, $c_j=2$ at the ends
and one elsewhere, with alternating signs up to a common sign.
Apply to $T_n$ for the sum. The first absolute moment is thus
at most $\sqrt n$. Take $n=13,11$ respectively. Add
$n(a+E_n)/h+4b+E_n'$ for each and restore the frozen data at cost
$.18\cdot5.17\ten{-9}+.77(1.028\ten{-7}+11M)$. This gives
\eqref{frozen}. Cauchy's inequality gives uniform remainders and
the real weight ratios tend uniformly to one.
The separate contributions for orders 13 and 11 and the restoration
are at most $.000046975,.000145808,.000002723$.

\subsection{Passage to the derivative}
Write $d_g=g(l)-g(\la)$, $h=|l-\la|$,
$N=\norm{\grad d_g}_{2,D}$, $P=\norm{[d_g]}_{\mathcal U,l}$.
Subtract $l/\la$ times the old equation from the new. With
$\delta C=C(l)-C(\la)$, $\delta f=f_l-(l/\la)f_\la$ and $\delta n$
the change of $g\cdot\grad g$, the new local form on $d_g$ has data
\[
 \frac{l-\la}{\la}(-\Delta)g-l\mathbf1_{D_{R_2}}B_{\delta C}g
 -\delta f-l\delta n-l\mathbf1_{r>R_2}(B_{C(l)}d_g+B_{\delta C}g).
\]
The first two terms cost $h(K_g+o(1))$. Put
\[
 \rho_1=3.87\ten{-10}+\rho/23.44,\quad
 m_1=1.03\ten{-7}+m/23.44,\quad m_e=4.01\ten{-9}+m/23.44.
\]
These bound the three residual norms of $\delta f/h$ up to $o(1)$.
Uniform comparability follows on bounded regions by positivity and
on the tail by the $.02$ floor and the differentiated kernel bounds.

Split the difference at $l$ alone. Use~\eqref{y1} with the exterior
convection difference, leaving out $\delta f$. Send $\delta f$ beyond
$r_e$ through a separate free convolution. In~\eqref{y0} use the
remaining exterior $\delta f$, the annular $\delta n$, and include
the transport of the separate convolution in the annular return.
Thus the multipliers for the first and combined remaining sources,
up to $o(h+P)$, are
\[
 P+11Mh,\qquad C_f\vartheta P+h R_f,\qquad
 R_f=C_f(m_1+2\cdot.0024m_e).
\]
One distant contribution is direct and the other enters the return.
Subtract the sum of the lifted incident fields from $d_g$. Its
equation has just the local sources, with the incident functionals
at the two cuts. Apply the cutoff argument above. Combine it with
\eqref{frozen} and the differences in the arguments of $Z_l$.
Explicitly, with $q=2H_4 H_*$, $w=2K_4H_*$, put
\begin{align*}
 e&=t_1+t_0 C_f\vartheta,& s&=T_s+T_0 C_f\vartheta,&
 a&=D_1+D_0 C_f\vartheta,\\
 \tau_g&=11Mt_1+t_0R_f,& b&=K_g+\rho_1+11MT_s+T_0R_f,&
 z&=11MD_1+D_0R_f .
\end{align*}
The two inequalities are
\[
 \begin{pmatrix}1-2q&-2s-e\\-C_f(D_*q+w)&1-C_f(D_*s+a)\end{pmatrix}
 \binom NP\le h\binom{\tau_g+2b}{C_f(D_*b+z+.000196)}+o(h+P).
\]
The diagonal and determinant are positive. The inverse is
nonnegative, so the little-oh term can be absorbed. Rational
evaluation in \code{linear/tools/target.py} gives
$\limsup N/h<.00000684$ and $\limsup .35P/h<.000466$.
Analyticity in $X^{2,q}$ identifies the distributional derivative
and proves~\eqref{speed}.
Indeed the determinant exceeds $.68302$, and the separate bounds
before multiplying the second by $.35$ are $6.83072\ten{-6}$ and
$.00133050$. Distributional passage uses analyticity in $X^{2,q}$
and weak lower semicontinuity locally, without differentiating a
weighted supremum.

\section{The crossing}\label{cross}
Identify $\V_\kappa$ with its antidual. Let $\K,\mathcal M$ be its
gradient and mass forms and set
\[
 \dual{\T(b)v}{z}=-\int_\Om(b\otimes v+v\otimes b):\grad\bar z .
\]
After multiplying $\mu-A$ by $\la_c/\la$ the uniform drift is
constant. The resulting pencil and variables are
\begin{align}
 \mathcal L&=(\la_c/\la)\K+\widehat\mu\mathcal M+
                          \la_c\T(e_1+C(\la)+g),\label{pencil}\\
 s&=h_\la/h_*,\qquad \widehat\mu=\la_c\mu/\la=\nu_0+\nu_1h_\la+t_*t,\nonumber\\
 h_*&=.04,\quad t_*=.00125,\quad \nu_0=.00010026+8.55646741\ii,
 \quad \nu_1=.0971924+.0353097\ii .\nonumber
\end{align}
In this pencil use the nearest binary64 values for the constants,
including the stored centre $\la_c$. Inequality endpoints throughout
are decimals. Let $\mu_r=(\la/\la_c)(\nu_0+\nu_1h_\la)$.
The parameter sets used below are
\[
 \begin{gathered}
 I=[23.44,23.49],\qquad J=[23.4608,23.4671],\qquad
 \la_1\in J,\quad |\la-\la_1|\le.014,\\
 \la_0\in(23.4639607,23.4639762),\qquad
 |\la-\la_0|\le.01\quad\text{for the refined derivative}.
 \end{gathered}
\]
On each disc hold $g$ fixed at its real centre. The interval for
$\la_0$ is used only after locating the crossing. In particular
$|h_\la|<.03901$. The real set means the real centres, with complex
$t$ still allowed.

\subsection{Separation by an estimate on the complement}
Reflection separates even and odd streams. The even stream has
velocity components odd and even, respectively. In the first
frequency test $\kappa$ is the stored binary number
$.034901162609676274$ (rounded for display). In particular
$\sqrt\kappa>.186$. We give the finite tests as bounds on the
continuum forms. Section~\ref{spectest} gives their reduction to
matrix inequalities, including control off the finite meshes.

\begin{computation}\label{separate}
For $|t|\le1$ on the above discs the forms have index zero. In
the even stream space the spectral subspace of $|\mathcal L|$
for $[0,.090]$ has dimension at most one. In the odd space the
kernel is zero. Put $\widehat\omega=\la_c\om/\la$. For real $\la\in J$, $|\widehat\omega-8.5561|\le.00251$,
substitution of $\widehat\mu=\ii k\widehat\omega$ gives no kernel in either parity
for $k=2,\ldots,11$. The rotated coercivity test at 12 gives
the same conclusion for every $k\ge12$.
\end{computation}
\verif Section~\ref{spectest} reduces each assertion to an upper bound
for a positive form on a finite element space plus an estimate off the
mesh. A program assembles the
forms on an assembly tree with directed binary64 arithmetic (A.2) and
charges every entry error to the diagonal by weighted dominance, as
in A.4. There are 24 runs, one per harmonic $k=1,\ldots,12$ and
parity; at $k=1$ each tree covers all 23\,200 elements. The bounds and
targets are tabulated in Section~\ref{spectest}; all off-mesh bounds are
negative and a favourable increment per harmonic covers $k>12$.
The frequency uncertainty is multiplied by $k$; negative $k$ follow
by conjugation.

Use the even stream trial polynomials $U(s,t),Z(s,t)$, of total
degree two, the second in the conjugate variables. For each $s$
put $u=U(s,0)$, $z_0=Z(s,0)$, with orthogonal projections $P,Q$
onto their respective orthogonal complements. The polynomials
are specified by their stream coefficients in Section~\ref{spectest}.
If
\[
 \norm{\mathcal L u}/\norm u\le r,\qquad
 \norm{\mathcal L^* z_0}/\norm{z_0}\le q ,
\]
then $Q\mathcal L|_{u^\perp}$ has lower bound
$(.090^2-r^2-q^2)^{1/2}$. Indeed the span of $u$ and any orthogonal
unit vector contains a unit vector whose image has norm at least
$.090$. The squares of the two column norms bound its squared
norm from above. Projection costs at most $q^2$ more. Polar
decomposition and equality of nullities give the same assertion
for the adjoint, proving surjectivity when the bound is positive.

Write $C_\perp$ for this inverse. Introduce the scalar
\begin{equation}\label{schur}
 j=\dual{\mathcal L U}{Z}-
       \dual{C_\perp Q\mathcal L U}{P\mathcal L^* Z}.
\end{equation}
It is holomorphic in $t$ for fixed $\la$. In fact
$U-C_\perp Q\mathcal L U$ maps into the line of $z_0$ and has
the same projection on $u$ as $U$. Thus $j$ is the scalar Schur
complement times the two trial projections in unit coordinates.
These factors are nonzero by the next test. Analytic block
elimination preserves root chains, so a simple zero of $j$ gives
algebraic simplicity. In particular a chain of length two would
force $j$ to vanish to order at least two.
In fact $.090^2-.0128^2-.0054^2>.088^2$. A generalised
$L^2$ eigenvector would solve the weak chain after scaling the second
vector, since $\partial_t\mathcal L=t_*\mathcal M$. Elimination would
give precisely the forbidden second-order zero.

\begin{computation}\label{jet}
On the discs and $|t|\le1$, both reference norms exceed $.98$,
their relative residuals are below $.0128,.0054$, and the sums
of norms of the positive $t$ degrees are less than the corresponding
reference norms. Hence $\norm{C_\perp}<1/.088$. For either stored
stress pairing $P$ or $B$ use as $A_1^P,A_1^B$ the sum of its
entries $(0,2),(2,0)$. Both sums have real part $>.0000167$,
tested separately. They are
distinct approximations to the linear coefficient. In the following
table $A_1$ denotes the direct reference $A_1^P$.
\[
 \begin{array}{l|ccc}
 &\norm{\mathcal L U}&\norm{\mathcal L^*Z}&
                  |j-A_1t|/|A_1|\\\hline
 \text{discs}&.000149&.000270&.110\\
 \text{real centres}&.000121&.000189&.068
 \end{array}
\]
Use the direct restriction $R=R_P$ defined just below,
with $G=1.437\ten{-8}$, on the real set.
\[
 R(.6251,.068)<.0261,\qquad R(.031,R(.106,.068))<.00402.
\]
\end{computation}
\verif The residual norms of the trials are enclosed cell by cell
with directed binary64 arithmetic and MPFR elementary functions (A.2)
on 26\,264 jet cells, 39\,066 cells
for $U$ and 35\,860 for $Z$, with Gauss rules whose Gram error is
checked exactly to be below $10^{-12}$ (A.5). The rules are exact
for the degrees used: at most 17 for the jet, and 24 for one factor
of the second harmonic, which uses the rule of order 25. The frozen
residual pairs are $(.000147220,.000267969)$ on the discs and
within $(.000121,.000189)$ at the real centres. The scalar implications,
including the two restrictions, are exact rational evaluations (A.5).

For precision we specify the restriction test. For $k=P,B$
take the direct or adjoint stress respectively and the opposite
trial. Let $r_i,d_i,v_j,e_j$ denote stored stress norms and errors
and trial norms and errors, $m_i=S^{i_1}D^{i_2}$ for their listed
bidegrees, and $u=1.0000001$. Sum
\[
 \sum_{ij}m_i m_j\bigl(|k_{ij}|+
 u(r_i e_j+d_i(v_j+e_j)+10^{-8}r_i v_j)+10^{-135}\bigr)
\]
with only the two reference \emph{moduli} omitted, before collecting
like powers. Equal bidegrees of the direct polynomial are grouped and
its error is charged before the linear entry is removed.
Here $S,D$ bound $|s|,|t|$ respectively. Put $h=Sh_*$, $n=.000025(h/.04)^2$, $d=(h/\la_c)^3/(1-h/\la_c)$,
$e=\la_c G$, $o=\la_c\,2\ten{-6}$, and let $w_i$ denote the stored
weights increased by $u$. Denote the two sums of $u(r_i+d_i)m_i$
by $r,z$ and of $u(v_i+e_i)m_i$ by $U_0,Z_0$, in primal, adjoint order.
Add to $r,z$, respectively,
\[
 ew_0+ow_6+nw_4+dU_0,\qquad
 (ew_1+ow_7+nZ_0)/\sqrt\kappa+dZ_0
\]
using the lower square root in the program. Add
$ew_2+ow_8+nw_3+dU_0Z_0+rz/.088$ to the pairing sum and divide by
$.0000167$ to obtain $R_k$. For $P$ the first, intermediate and
last bounds are $.026055,.004827,.004012$. Use the intermediate
restriction on the same root before shrinking $S$.

\subsection{A single crossing}
Rouch\'e's theorem gives one zero counted with multiplicity in
$|t|<1$ and none on its boundary. Local holomorphy in $\la$
follows by fixing the projections
at a point and using the implicit function theorem. Uniqueness in
the moving disc identifies these local functions, also for the true
real analytic steady branch. The two local continuations, with
and without variation of $g$, need agree only at the centre.

Apply Cauchy's inequality to $(\la/\la_c)t_*t(\la)$ on the whole
circle, with both projections frozen for local differentiation.
Here are the derivative estimates. On a disc with $g$ fixed the
error in the derivative of $\mu_r$ is bounded by
$(1+.03901/\la_c)t_*\cdot.110/.014$ by Cauchy's inequality. At a zero
write $X=C_\perp Q\mathcal L U$, $Y=C_\perp^*P\mathcal L^*Z$.
For an operator change at fixed trials,
\[
 \delta j=\dual{\delta\mathcal L(U-X)}{Z-Y}.
\]
The two differentiated corrections pair to zero by the complementary
equations. For $b$ real the trace-free part of $b\otimes v+v\otimes b$
has squared norm $2|b|^2|v|^2$. Put $D_z=\sqrt2|\operatorname{sym}
\grad z|$, so $\norm{D_z}_2=\norm{\grad z}_2$ by incompressibility
and zero trace. In $D$ use radial integration from the wall for $g'$.
For example, with
\[
 T_D(f)^2=\int_1^{R_1}r\log r\sup_\theta|f(r,\theta)|^2\dd r ,
\]
one has $\norm{g'f}_{2,D}\le\norm{\grad g'}_{2,D}T_D(f)$.
For two corrections use
$\norm v_4\le(8\kappa)^{-1/4}\norm v_{\V_\kappa}$, by the
planar inequality $\norm v_4^4\le\frac12\norm v_2^2\norm{\grad v}_2^2$
(obtain it by integrating $|v|^2$ from both ends on each coordinate
line and multiplying).

\begin{computation}\label{moving}
On the real set
\[
 T_D(U)\le12.7,\quad T_D(D_Z)\le1.27,\quad
 \int_1^{R_1}\sqrt{\log r}\norm{|U|D_Z}_{L^2_\theta}r\dd r\le.034.
\]
On $O$ we have $\norm U_2\le3.2\ten{-6}$,
$\norm{D_Z}_2\le9\ten{-6}$ and $\int|U|D_Z\le1.1\ten{-12}$.
\end{computation}
\verif The same directed programs give $12.62421$, $1.26378$ and
$.033463$ for the three inner quantities and $3.082\ten{-6}$,
$8.101\ten{-6}$ and $9.512\ten{-13}$ on $O$.

The trial element sums include a straddling strip on both sides. With
$a=.000121/.060$, $b=.000189/.060$ the coefficients on the
inner and outer norms of $g'$ in $|\delta j|/\la_c$ are at most
\begin{align*}
 &.034+1.27a/.186+12.7b+92ab<.089,\\
 &1.1\ten{-12}+9\ten{-6}a/.186+3.2\ten{-6}b+ab/.186<.000035 .
\end{align*}
Here $66.5/(8\kappa)^{1/4}<92$ and $C_4\sqrt{R_1}<66.5$.
The first test uses the inner and outer derivative bounds
$.000334$ and $.00920$, which~\eqref{speed} implies. The sharper test
uses~\eqref{speed} itself.
Thus~\eqref{speed} gives $|\delta j|/\la_c<.000042$ per unit
parameter. Cauchy's inequality in $t$ gives
$|j_t|\ge(1-.068/.932)|A_1|$ at the zero. The total derivative
error is less than
\[
 (1+.03901/\la_c)t_*\frac{.110}{.014}
 +\frac{23.49t_*\cdot.000042}{(1-.068/.932)\cdot.0000167}
 <.089496.
\]
Differentiating $\mu_r$ now gives $\Re\mu'>.007$.

For real $\la\in J$, $|s|\le.106$. Even the coarser restriction
$|s|\le.6251$ gives $|\mu-\mu_r|<.000033$ by
Computation~\ref{jet}. At the two ends of $J$ the reference real
parts are approximately $-.000307893$ and $.000304391$. They exceed
$.000033$ in modulus, so the real parts of $\mu$ have opposite signs there.
At the two points $23.463916,23.464021$ we may use $|s|\le.031$
after the first restriction, hence $|t|<.00402$. Substitution in
\eqref{pencil} gives opposite signs again. At the unique crossing
we therefore have $|s|<.028$ and $|t|<.00402$. Also
$|\Im\widehat\mu-8.5561|<.0011$. Computation~\ref{separate}, conjugation
and the weak-to-strong argument of Section~\ref{criterion} prove
(H2$'$). With (H1$'$) and (H3$'$), Section~\ref{reduction} gives the family.
At the two inner points their moduli exceed $.0000050963$ and
$.0000051084$ against a loss below $.000005025$. Uniqueness here
concerns only the zero tracked on $J$.

\subsection{Using the adjoint at the zero}
We next improve the root location and choose scales for the two
null vectors. Use the fixed primal and adjoint fields $P_*,Z_{\rm trial}$
at $\la_*=23.46396844$, $t=0$, stored in \code{modeC.npz}.
They are compressed versions of the trial polynomials evaluated
at $s_*=(\la_*-\la_c)/h_*$. The scales used below are the projections
of the refined trials, as specified in Section~\ref{spectest}.
The pairing $d_p=(p,z)_2$ of Section~\ref{reduction} refers to these
scales. Set $d_{\rm ref}=.01336003+.00066265\ii$ in the rest of the paper.

\begin{computation}\label{tight}
On the initial crossing bounds, $\norm{Z-Z_{\rm trial}}_{\V_\kappa}<.00004018$
and there is a left null vector with
$\norm{z-Z_{\rm trial}}_{\V_\kappa}<.00003437$. At the zero the adjoint
polynomial comparison with the product term replaced by
$\norm{\mathcal L U}(.00004018+.00003437)$ gives a ratio below
$.000597$. With $|s|<.026$, $|t|<.000597$,
$|s-s_*|<.000195$ the refined vector estimates are
\[
\begin{array}{l|cc}
 &p&z\\\hline
 \text{distance from fixed field in }\V_\kappa&.00003467&.00002262\\
 \text{complementary correction}&.00000589&.00000641\\
 \text{same including quadratic changes}&.000005893&.000006412
\end{array}
\qquad
 |d_p/d_{\rm ref}-1|<.00602 .
\]
On the radius $.01$ disc with $g$ fixed at the crossing, two ordinary
restrictions starting at $.110$ give $|t|<.007159$. At the centre
$|j_t|/|A_1^B|>1-.01139$, and the error in $\mu'$ from the change
of $g$ is below $.000613$.
\end{computation}
\verif The distances and corrections come from the directed runs on
the fixed modes; the small-disc totals are below
$.00003466471$ and $.00002261320$, the corrections below
$.00000588592$ and $.00000640909$. The phase error $.006017$ and the
remaining inequalities are exact rational evaluations.
The improvement at the zero is valid
because $\dual{\mathcal L U}{Z}=\dual{\mathcal L U}{Z-z}$.
Use the adjoint stress sum $B$ and its own reference throughout
the sharper test, including the derivative circle. With
$G=4.2\ten{-9}$ the ordinary bound is $.003040749$. Only at a zero
may one deduct $r(z/.088-.00004018-.00003437)/.0000167$, giving
less than $.000596684$. Both reference errors remain in the sum.

Since $\la/\la_c>0$, the real equation at the zero bounds
$\la_0$ between $\la_c+(-\Re\nu_0\pm t_*\cdot.000597)/\Re\nu_1$.
These limits are inside $(23.4639607,23.4639762)$, which verifies
the smaller bounds used in Computation~\ref{tight}. In the imaginary
equation restore $\la/\la_c$. Both limiting affine expressions
times this factor increase, giving
$8.5560509<\om_0<8.5560587$. On the derivative disc $|s|\le.2761$.
The Cauchy loss in $j_t$ uses radius $1-.000597$. The two derivative
errors, with the unrounded bounds, are below $.00089630$ and
$.00061204$, respectively. Thus
\begin{equation}\label{slope}
 .09567<\Re\mu'(\la_0)<.09870,\qquad
 .39844<\Im\mu'(\la_0)<.40147 .
\end{equation}
This finishes the spectral assertion.

\section{Side, frequency and energy}\label{side}
We give the precise response estimates used in the proof. The corresponding comparisons occupy Section~\ref{responsescheck}. Let $M_0$ solve
the first equation of~\eqref{responses} with $P_*$ in place of $p$.
Write $M_0=m+v$ for the explicit trial and its correction, and
$\delta m=M-M_0$. Put $\gamma_0=\overline{d_{\rm ref}}/|d_{\rm ref}|$.
The rotation fixes the phase of the approximate denominator.

\begin{computation}\label{responsecomp}
At the crossing the following bounds hold, with paired outputs
multiplied by $10^6$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The real and imaginary parts of
$10^6\gamma_0\B(M_0,P_*;Z_{\rm trial})$ differ from $(1.74215,-6.2822)$
by less than $(.12,1.36)$. Also $\norm{\grad v}_{2,D}\le.019$,
$\norm v_{\infty,O}\le.35\cdot1.85$.
\item The components of $10^6\gamma_0\B(\delta m,P_*;Z_{\rm trial})$
have moduli below $(.042,.21)$. The energy bound is
$\norm{\grad\delta m}_{2,D}\le.0026$.
On $O$, $\delta m=b+a$ with $\norm b_\infty\le.154$ and $a$
a plane field of $H^1$ norm at mass weight $.186^2$ at most
$4\ten{-7}$. The exterior bounds include traces.
\item Replacing the two output modes $P_*,Z_{\rm trial}$ by $p,z$ costs
in absolute value at most $.4161$ for $M_0$, and at most
$16.41\cdot.0026+.00628\cdot.154+.00821\cdot4\ten{-7}$
for $\delta m$.
\item $10^6\B(h,\bar p;z)$ lies within $.1161$ of
$-.05024-.167052\ii$.
\end{enumerate}
\end{computation}
\verif Parts (a) and (b) are the mean computations of
Section~\ref{responsescheck}. A directed program traverses all cells of both meshes ($542$ and $669$ radial strips,
$215\,004$ and $269\,576+3\,577$ cells) with directed rounding (A.2),
and an exact program checks the implications in rational arithmetic
(A.5). The records give centre errors below $.119703$ and $1.354697$,
the energy image below $.018439823$ and the exterior image below
$1.827266$ in $\eta$ units, the incident errors below $.04125$ and
$.20818$, $\norm{\grad\delta m}_{2,D}\le.00259474$ and the plane part
below $3.234\ten{-7}$. Part (c) uses the fixed-mode records of
Computation~\ref{tight}, with variable coefficients below $16.406754$,
$.006277855$ and $.008209592$ and a total below $4.16094\ten{-7}$.
Part (d) is the directed second-harmonic run, with radius $1.1609643\ten{-7}$ in
absolute units.

Write $F_\sigma=\la_0\,10^{-6}(X_{\rm cub}-\ii Y_{\rm cub})/(|d_{\rm ref}|(1+\delta))$
with $\delta=d_p/d_{\rm ref}-1$. By~\eqref{F} the centre of the numerator
in these units is
\[
 1.74215-6.2822\ii+\gamma_0(-.05024-.167052\ii).
\]
Add the two coordinate errors and both absolute errors in
Computation~\ref{responsecomp}. This gives
$.94586<X_{\rm cub}<2.42153$, $4.30072<Y_{\rm cub}<8.59240$.
For $\eps=.00602$ the reciprocal of $1+\delta$ is in the disc
of centre $1/(1-\eps^2)$ and radius $\eps/(1-\eps^2)$.
Thus enlarge each interval by $\eps\sup\sqrt{X_{\rm cub}^2+Y_{\rm cub}^2}$ before
applying the common positive multiplier. With unrounded endpoints,
\begin{equation}\label{cubic}
 .0015649<\Re F_\sigma<.0043421,\qquad
 .0074500<-\Im F_\sigma<.0151670 .
\end{equation}
The real and imaginary equations give
\[
 \la_\sigma=\frac{\Re F_\sigma}{\Re\mu'},\qquad
 \frac{\dd\om}{\dd\la}=\Im\mu'+
                 \Re\mu'\frac{-\Im F_\sigma}{\Re F_\sigma}.
\]
Using the unrounded rational bounds on $\Re F_\sigma$ (lower
$>.0015649494$, upper $<.0043420920$) and on $\Re\mu'$ from
\eqref{slope} gives $.0158556171<\la_\sigma<.0453861392$, hence
$.0158556<\la_\sigma<.0453862$. The rounded endpoint $.0015649$ alone
would not suffice. Positive derivative
gives a local inverse in $\sigma$ and precisely the stated side.
At fixed $\sigma>0$ all phases are translations. The nonzero first
coefficient excludes a shorter period. The frequency derivative is
positive and stays positive locally by continuity.

Finally $K_{\rm osc}=\sigma\norm p_2^2/4+O(\sigma^2)$ by Section~\ref{reduction}.
For the compressed primal polynomial the $L^2$ norm of its constant
term lies in $(1.803,1.804)$: the exact order-eight integral in
\code{oscillation/proof/fixed.txt} gives its square in
$(3.25208824756,3.25208824758)$. Adding the degree-one and degree-two
changes to the first radius of Computation~\ref{tight} bounds the
$\V_\kappa$ distance from the constant term to $p$ by $.000282$.
Divide the unrounded bound by $.186$ for the $L^2$ change.
Even $.000282/.186$ gives $(17.8762,51.3997)$ for the
energy slope. The factor $1/4$ includes both time averaging and
the energy convention. Use
\[
 \frac{\dd K_{\rm osc}}{\dd\la}=\frac{\norm p_2^2}{4\la_\sigma},\qquad
 \frac{\dd\St}{\dd\Rd}=\frac{\la_0\om'(\la_0)-\om_0}{2\pi\la_0^2}.
\]
Rational interval substitution in \code{oscillation/tools/side.py}
gives, before outward rounding to Theorem~A, limits of about
$17.8764,51.3992$ for the energy slope, $.562587,1.358037$ for
the frequency slope and $.00134261,.00673812$ for the Strouhal
slope. The same calculation gives the stated $\St$ interval.
This proves part (iii).

\section{The computations}\label{arithmetic}
The argument of Sections~\ref{criterion}--\ref{side} uses the
computations only through the numbered statements. Each statement is an
inequality between exact quantities: the explicit field of
Section~\ref{base}, the trial functions, the Oseen kernel and rational
constants. Sections~\ref{basecheck}--\ref{responsescheck} reduce each
statement to finitely many tests. The programs, their inputs and the
records of the full runs are in the folder \code{certificates} of the
repository. Folder names below are relative to it. The families
\code{exterior}, \code{linear} and \code{oscillation} lie in
\code{certificates/certificates}, and the steady residual programs and
the joint replay in \code{certificates/verified}.

\emph{Exact data.} Stored binary numbers defining meshes, spline
coefficients and trial polynomials are exact dyadic rationals. An angle
stored as a fraction of a half-turn is multiplied by the mathematical
$\pi$. Decimal constants in the text are rational numbers. We use the
stored binary64 centre $\la_c$ in~\eqref{pencil} and in $h_\la,s$, and
the exact decimal endpoints for the parameter intervals; the gap between
the two at the ends of $I$ is treated in Section~\ref{endpoint}.

Appendix~\ref{rounding} states the rounding model once. The table lists
the folder and the size of the cover of each computation.

\begin{center}\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{5.2cm}>{\raggedright\arraybackslash}p{5.6cm}@{}}
\toprule
Computation & Folder & Cover or size\\\midrule
\ref{basecomp} & \code{verified/base} & 174 strips; 17\,378, 29\,082, 1\,490 cells; 72 charts\\
\ref{conv} & \code{exterior/far3}, \code{exterior/tail} & 24\,972 targets, 26\,638 accepted leaves\\
\ref{inf} & \code{linear} & $261\times72$ and $261\times78$ cells\\
\ref{obs} & \code{linear}, \code{exterior/flux}, \code{exterior/serial} & 4\,283 records; 2\,304 and 40\,391 leaves\\
\ref{boxes} & \code{exterior}, \code{linear/tools} & rational\\
\ref{variation}, \ref{complexbound} & \code{verified}, \code{linear/tools} & $132\times538$ cells; rational\\
\ref{separate}, \ref{extra} & \code{oscillation/proof} & harmonics 1--12, both parities; 23\,200 elements at $k=1$\\
\ref{jet}, \ref{moving}, \ref{tight} & \code{oscillation/proof}, \code{oscillation/tools} & $536\times49$ cells; rational\\
\ref{responsecomp} & \code{linear/runs/verified}, \code{oscillation/proof} & 215\,004 and 269\,576 cells\\
\bottomrule
\end{tabular}
\end{center}

The joint replay \code{verified/verify.py} rereads the complete records,
reconstructs the exterior covers, repeats the exact coefficient test of
Section~\ref{basecheck} and redoes every rational comparison for the
lift, the fixed point, the mean, the rotation and the response. It
requires that the three families use the same field, candidate, mode
and mean data, byte for byte. The controls in \code{verified/controls.py}
alter an index entry, an inertia count, a chart record, a codimension
and a leaf count, and replace the third-derivative charge of the
base program by a smaller one; each must be rejected. The input
arrays are in the data deposit named in the introduction.

Two polynomial bounds recur. For a polynomial of degree $d$ on
$[-1,1]$, the maximum on $n>d$ Chebyshev zeros bounds the supremum
after multiplication by $\sec(d\pi/(2n))$. Indeed, compose with cosine.
The Bernstein--Szeg\H{o} inequality $T'^2+d^2T^2\le d^2\norm T^2$
for the resulting trigonometric polynomial $T$~\cite{Rivlin} gives
$T(\theta)\ge\norm T\cos(d(\theta-\theta^*))$ near a point $\theta^*$
of maximum, and the nearest sample is within $\pi/(2n)<\pi/(2d)$. The factors multiply on rectangles, and
the rule applies to norms of vector polynomials by fixing a norming
functional at a maximum. Tensor Gauss quadrature of order $n$ integrates
degrees through $2n-1$ in each variable; for piecewise polynomials on
different meshes we integrate on the intersections.

\section{The approximate flow}\label{basecheck}
At large radius the separate terms of the differential equation
have the wrong decay. We combine them before estimating.

\subsection{Completion of the formula}
In the spline of Section~\ref{base} the degree is twelve. On a
radial span we use the union of all angular breaks of the active
rows. With $\xi=\log r$, put $a=\sqrt{\la}/2$, $b=12/5$,
$v=b\theta/t$, $y=av/b$. Write the exterior perturbation stream as
$H+W$ and $q_b=tQ$. Subscripts $jk$ designate the coefficient of
$t^j\xi^k$ and a single subscript $j$ retains the polynomial in
$\xi$. In addition to the leading terms $H_0,W_0$ given earlier
take, with $D_f=F^2/(4\pi\la^{3/2})$,
\begin{align*}
 H_1&=-D_f\sqrt{\pi/2}\cos(\theta/2),\\
 H_j&=\Re\{\e^{-\ii j\theta/2}u_j A_j(\xi+\ii(\theta-\pi))\},
 \quad 2\le j\le6,\qquad
 u_j=\begin{cases}1&j\text{ odd},\\ \ii&j\text{ even},\end{cases}\\
 W_1&=D_f\{\sqrt{\pi/2}\operatorname{erfc}(\sqrt2 y)
           +\tfrac12\sqrt\pi\,\e^{-y^2}\operatorname{erf} y\},
 & W_{21}&=s_f y\e^{-y^2}.
\end{align*}
Here $A_j$ is a polynomial of degree $\lfloor j/2\rfloor$. Its
coefficients, the scalar $s_f$ and the Chebyshev coefficients below
are stored polynomials of degree six in $h_\la/H_b$, $H_b=.02500000001$.
The real part in $H_j$ acts on the basis before any complex
extension of the coefficients. Put $Q=\la b W_v+J_b$. For the
elementary terms use primes for $y$ derivatives and set
\[
 (J_b)_{10}=\la a^2 W_0'^2/2,\quad
 (J_b)_{20}=\la a^2 W_0'(W_1'-F/(2\pi\la a)),\quad
 (J_b)_{31}=\la a^2 W_0' W_{21}' .
\]
Apply the decreasing quintic cutoff from $\pi/4$ to $\pi/2$ to
the elementary $W,Q$ after forming these expressions.

The other $W_{jk}$ for $2\le j\le6$ and $(J_b)_{jk}$ for
$3\le j\le6$ are sums $\sum_{n<95}c_nT_n(2v/9-1)$ on $0\le v\le9$.
Unlisted entries are zero. Before cutting off, correct the value
and second derivative of each polynomial stream profile at zero to
\[
 -H_{jk}(0),\qquad
 b^{-2}[t^{j-2}\xi^k]\,\partial_\xi^2 H(\xi,0)
\]
by adding multiples of $(1+v^2)\e^{-v^2}$ and $v^2\e^{-v^2}/2$.
Here the derivative is at fixed angle and includes differentiation
of $t$. Include the initially zero profiles at orders seven and
eight. The elementary exceptional coefficient already has the
required data. Apply the decreasing quintic on $7\le v\le9$ to
the adjusted profiles and polynomial $J_b$. In this part $W_v$
includes differentiation of the cutoff. Harmonicity of $H$ now
gives the two exact zero traces of stream and second angular
derivative on the axis. At $\pi$ they vanish term by term.

\subsection{Residual on a spline rectangle}
On each cell of the common refinement of the active spline meshes put
$\xi=\xi_c+h_xX$, $\theta=\theta_c+h_tT$ and $\la=\la_c+2H_bu$ with
$|X|,|T|\le1$, $|u|\le1/2$ and $H_b=.02500000001$. The B-spline
recursion with rational knot factors gives the local polynomials
exactly. The residual~\eqref{rf} is a polynomial in $X,T,u$ times
smooth factors, which are expanded through degree 19 with the first
omitted term doubled as tail bound. All products are formed in the
integer fixed point of A.1, each derivative with Lemma~\ref{onestep};
discarded coefficients are charged by their absolute sums.

For the inner dual norm write $r^2f=\bar F+\partial_\theta L_f$ in
Cartesian components, with angular mean $\bar F$ and mean-zero
primitive $L_f$. Radial integration from the wall and angular
integration by parts give the two bounds
\[
 \sqrt{2\pi}\int\sqrt{\xi}\,|\bar F|\dd\xi,\qquad
 \norm{L_f}_{L^2(\dd\xi\dd\theta)},
\]
combined in the Euclidean norm since they act on the radial and
angular derivatives separately. Both are evaluated from Legendre
coefficients, carrying the primitive across cell edges; subtracting
the mean and the constant of integration costs at most one in $L^2$
by Fourier expansion, and orthogonality gives the squared norms.
These sums use upward rounding (A.2). Values are summed with weights
$2^{-k}$ over parameter orders $k$, and $H_b\partial_\la$ with $k2^{-k}$,
which is Cauchy's estimate on the circle $|u|=1/2$; $1/H_b<40$.

In $O$ compare with lower bounds for the two positive denominators on
each cell, taking the supremum of the numerator and the infimum of the
whole denominator over the parameter interval separately. For the
envelope first subtract the signed Oseen column $FEe_1$. With
$T_b=\la r/2$ the scaled $K_0,K_1$ expansions through degree two in
$1/T_b$ have errors at most $.08/T_b^3$ and $.11/T_b^3$ inside the
common factor (Laplace integrals with the first omitted binomial
remainder). For $\exp d$ approximated by $p$ the error is at most
$\exp(\norm{d-d(0)}_1)(|p(0)-\exp d(0)|+\norm{D_ep-pD_ed}_1)$, with
$D_e$ the Euler derivative.

\subsection{The infinite strip and the join}
Put $X=\partial_\xi+(y\partial_y-t\partial_t)/2$ on the formal series,
$P=H+W$ and $Z=a^2W_{yy}+t^2X^2W$. The two expressions for $rf$ become
\begin{align*}
 t\{(X-1/2)Q-\la Z(\sin\theta/t+t XP)-aZ_y\},\\
 aQ_y-\la Z(\cos\theta+ta P_y)+t^2(X-1)Z .
\end{align*}
Before taking bounds remove the coefficients of order below three
and the logarithms at order three. This uses only exact identities:
\[
 W_0''+2yW_0'=0,\quad
 (W_1''+2yW_1'+2W_1)'=-4D_f\e^{-2y^2},\quad
 W_{21}''+2yW_{21}'+4W_{21}=0
\]
in the first expression, and in the second the cancellation of the
highest profile derivative by $Q_y$, of the products by the three
displayed $J_b$ terms, and $yW_0'''-2W_0''-2yW_0'+2y^2W_0''=0$. The
identities extend to the doubled parameter disc by holomorphy.

Beyond the spline, 72 compact charts cover the wake up to $v=9$.
On a chart with inner radius $R$ the coefficients of $t^j\xi^k$
carry $T^jl^k$ with $T=R^{-1/2}$, $l=\log R$, and are truncated above degree seven with the dropped
products charged; division by $t^n$ costs $T^{-n}$ since
$\exp(-(j-n)\xi/2)\xi^k$ decreases for $\xi\ge\log R>8$.

Beyond the charts set $Y=\sqrt{\Re\la}\,v/4.8\ge1.008v$. On the
doubled disc $|y|\le1.00001Y$ and $2.4<|a|<2.43$. For $tY\le1/2$ use the
absolute coefficient norm with weights $1/Y,4Y$ for $t,\xi$; division
by $t^3$ then costs $Y^3$, since $t^{j-3}\xi^k$ increases up to
$t=\min(10^{-5/2},1/(2Y))$ where $\xi\le4Y$. With $|F|\le33.1$,
harmonic coefficients below $10^6$, $10^9$ for either flat derivative
of $H$, $2000Y^{1+d}$ for the elementary profiles through $d=3$
derivatives and $6Y^2$ per application of $X$, the bounds for
$Z,Z_y,XZ$ are $10^5Y^3,10^5Y^4,10^6Y^5$ and for $Q,Q_y,XQ$ are
$10^6Y^2,10^6Y^3,10^7Y^4$, times $\e^{-Y^2}$. Both cancelled expressions
are below $10^{17}Y^7\e^{-Y^2}$ after division, against
\[
 \frac{\la\Phi_i[\eta]}{t^5}\ge
 \frac{23.44(10^5/6400)1.1(33.1)^2(.002836)5.2205}
 {(1+10^{-5})^2(1+2.04Y^2)} .
\]
For the envelope the substitution error in the Bessel factors is
$2t^2Y^4\e^{-.996Y^2}$ and the allowance $10^{12}Y^{10}\e^{-.996Y^2}$.
If $tY>1/2$ then $1/t<2Y$, and a crude majorant
$10^{50}Y^{40}\e^{-.4Y^2}$ suffices. Every majorant here is a polynomial
times a Gaussian that decreases from its stated endpoint $Y\ge9.072$;
it is evaluated there in ball arithmetic (A.3), giving residual ratios
below $2.363\ten{-14}$ and $10^{-10}$ for the two tails.

On the join $160\,000<r<500\,000$ with $D$ the far minus the inner
stream and blend $\chi$, the flat Laplacian gains $2\chi'D_\xi+\chi''D$,
its derivative $2\chi'D_{\xi\xi}+3\chi''D_\xi+\chi'''D$, and every
quadratic product $\chi'D$ in the radial derivative. Beyond $v=9$ only
the elementary profiles remain, and
\[
 \big[2000Y(1+1800Y+6Y^2+200)^2+10^6Y^2\big]\e^{-Y^2}<10^{-21}
\]
bounds $W$ through two flat derivatives and $q_b$. The extra velocity
of the blend changes the envelope ratio by less than $6\ten{-6}$.

\subsection{The records}
The base programs give, for the stated constants,
\[
 \rho<6.147730\ten{-10},\quad \rho_w<4.237790\ten{-9},\quad
 m<7.63\ten{-9},\quad m_a<2.297\ten{-9},
\]
and $|F|<33.01365$.
On the spline alone the residual ratio is below $6.165\ten{-9}$; beyond
$r_e$ it is below $1.001\ten{-10}$. The largest envelope ratio is
$.987322$ ($.972855$ on the join). The parameter derivatives are below
$2.122826\ten{-10}$ and $1.542597\ten{-9}$ inside, $7.104\ten{-8}$ in $O$
and $4.01\ten{-9}$ beyond $r_e$.

\section{An energy estimate by counting negative squares}\label{energycheck}
Here is the comparison for Computation~\ref{inf}. A finite dimensional approximation
of the inverse alone would leave open the possibility of a missed
null vector. The calculation instead bounds a
quadratic form from below on \emph{all} velocities.

\subsection{The comparison form}
Let $\la_b$ be the stored centre and $f_b$ the fixed reference
disturbance in the energy calculation. On the rectangles in
\code{data/extended.npz} use
$\la_b r|C-f_b|\le D_b$. The comparison in \code{branch.py}
takes a common refinement of both spline meshes up to $\xi=8.8125$.
Extract Bernstein control points by the knot recurrence, subtract
the constant orders before differencing adjacent points, and sum
the five higher orders with weights $.02500000000001^k$. The
lifts cancel. At a table break use both one-sided bounds. The
maximum ratio to $D_b$ is below $.962836$.

For a trial space $W$ of tests put $z=(u+w)/2$, $w\in W$, and
\[
 J=2a(u,z)-\norm z_V^2-\tfrac14\norm u_V^2.
\]
Divide by $\la/(2\la_b)$. The gradient terms are
\[
 (\la_b/\la)(\norm u_V^2+(\grad u,\grad w)-\tfrac12\norm w_V^2).
\]
The remaining terms are $2\la_b$ times
\[
 -\int u\cdot\partial_1 w+
 \int_{D_{R_2}}\{(u\cdot\grad C)\cdot(u+w)
             -(C\cdot\grad w)\cdot u\}
 +\int_{r=R_2}(C\cdot n)u\cdot(u/2+w).
\]
Put $c\ge|1-\la_b/\la|$. In replacing the gradient prefactor
by one subtract $1.5c\norm u_V^2+c\norm w_V^2$.
For $d=C-f_b$, integration by parts in the original form leaves
the volume tensor $d\otimes u+u\otimes d$ and its normal flux.
Its trace-free part has squared length $2|u|^2|d|^2$.
Since $2\norm{\operatorname{sym}\grad v}_2^2=\norm v_V^2$ on
$V$, the volume error is bounded by
\[
 \tau_b\norm{u+w}_V^2+\tau_b^{-1}\int_{\xi<\log R_2}D_b^2|u|^2
                   \dd\xi\dd\theta,\qquad \tau_b=1/16 .
\]
At $R_2$ subtract $2D_b(|u|^2+|u+w|^2)$ per unit angle, shared
equally by the two adjacent cells. Denote the remaining gradient
coefficients by $G_b=1-1.5c-\tau_b$, $2m_b=1-2\tau_b$ and
$-K_b=-(1/2+c+\tau_b)$.

\subsection{Test space and the exterior}
Work separately on the upper half in each parity, with $R_b=10^6$.
Compact tests have streams $rX$ on $1<r<R_b$ with tensor quintic
splines $X$, clamped at the radial ends, with $X=0$ on the axis for
symmetric velocities and $X_\theta=0$ for antisymmetric ones. In the
antisymmetric space add $-F(\xi)e_\theta/r$ for $F=C_b',C_b$, where
$C_b$ is the increasing quintic from $\log R_2$ to the next mesh line
at distance at least $1.5$; these allow a change of the stream
constant and a circulation at infinity. Their adjoint drift, after
adding the gradient of $\la F\sin\theta/r$, is $\la F'e_2/r^2$, so the
mixed terms involve only the transition. The last test belongs to $V$
after cutting its stream at large radii, and its adjoint plane
equation has a bounded compact source, so it is an admissible test.

\subsection{Retained and omitted moments}
Write $(a,b)$ for the polar components of $u$, so $a_\xi+a+b_\theta=0$
in flat coordinates and
\[
 \norm{\grad u}_{2,D_{R_b}}^2=
 \int(|\partial a|^2+|\partial b|^2-3a^2+b^2)\dd\xi\dd\theta
                  -2\int_{\xi=\log R_b}a^2\dd\theta .
\]
Keep orthonormal Legendre moments through degree $p=5$ in each
variable on cells and edges, the nonconstant divergence moments and
the vertex values $Y$ of the stream divided by $r$; flux fixes the
constant $a$ moment on vertical edges and
$\int_0^h \e^s b(\xi_L+s,\theta)\dd s=Y_L-\e^hY_R$ the constant $b$
moment on horizontal ones. For derivative moments $g$,
$u_{ij}=\tfrac h2(d_{i-1}g_{i-1,j}-d_i g_{i+1,j})$ with
$d_i=((2i+1)(2i+3))^{-1/2}$, so the omitted part of each block has
norm at most $l=h(d_{p+1}+d_{p+2})/2$, or $h(d_p+d_{p+1})/2$ with both
indices high. For volume terms $u^TNu+2u^Tg(w)$ with $N\ge-\sigma I$,
subtract $l^2\norm{\Pi(NIu+g)}_2^2/\Gamma$ in each omitted block, with
$\Gamma=G_b-.005-\sigma l^2$ less the trace charges; this completes the
square in the omitted derivative. Traces on circles are charged with
$|v(\text{end})|^2\le\zeta\norm{v'}_2^2+(1/\zeta+1/h)\norm v_2^2$, the extra
edge moment with $.005$ of the flat $b$ energy, and every remaining
$\Gamma$ is tested positive.

The coefficients $rf_b$ and their scaled derivatives are interpolated at
seven Chebyshev zeros per direction, with error
$h^n2^{1-2n}\sup|f^{(n)}|/n!$ times the interpolation norm
$1+(2/\pi)\log n$ in the other direction; derivative bounds come from
spline differences. Products of separate degrees at most 13 use 14
Gauss points.

\subsection{Inertia}
After the substitutions, add multiples of the divergence equations
times linear forms and positive multiples of their squares. These
vanish on the physical coordinates. Write the cell matrix with
interior block $A$, off-diagonal $B$ and retained block $S_2$.
Certify $A\ge\alpha I>0$ by subtracting a numerical square
$PP^T$ and using absolute row sums on the residual from a scalar
matrix. For any stored $Z$ and $E_b=B-AZ$ a lower bound after
eliminating the interior is the symmetric part of
\[
 S_2-Z^TB-Z^TE_b-E_b^TE_b/\alpha .
\]
This follows by translating the interior variable and completing
one more square.

The program \code{linear/tools/branch.py} checks the spline archive
and the Bernstein tube through $8.8125$ on the common refinement,
including both traces at each break. The omitted moment, positive
shifted block and Schur residual tests are required in every cell in
each parity.
Let $S_b$ denote the assembled lower form. The program
\code{linear/tools/front.c} eliminates coordinates once all their
cell occurrences have been assembled, with the signed rule of A.4;
the second calculation applies the same rule to $-S_{b,WW}$. The
unit triangular change to the signed squares shows that the negative
count bounds the negative index above. Zero remaining dimension and
nonzero pivots are required. The records \code{linear/runs/verified/even.txt} and
\code{odd.txt} give
\[
\begin{array}{lrrrr}
 &\text{mesh}&\dim W& S_b&-S_{b,WW}\\\hline
 \text{symmetric}&261\times72&76504&76504&0\\
 \text{antisymmetric}&261\times78&82794&82794&0 .
\end{array}
\]
Thus the test block $S_{b,WW}$ of the lower form is negative
definite. For the original form the same negative subspace follows
directly from $J(0,w)=-\norm w_V^2/4$. Domination bounds its
negative index from above. Maximising the lower form in $W$
uses all its negative directions and leaves a nonnegative form. The maximiser is a fixed linear function of the retained
coordinates, hence has the required coefficient bound. Combine
the two parities before rescaling. For $u\ne0$ multiply $z$ by
$2\norm u_V^2/(\norm z_V^2+\norm u_V^2/4)$. Since $J\ge0$ this
gives both inequalities of Computation~\ref{inf}. Take zero for
$u=0$.

\section{The incident fields}\label{sourcecheck}
We describe the tests for the first table of Computation~\ref{obs}. The distinction
between an arbitrary incident field and one satisfying the return
equation is important only in the sharper test on $I'$.

\subsection{Source and trace}
Write $a=y(0)$, $u=y-a$, $R=b_i$ and $L=\log R$. For the
nonconstant part, integration by parts gives the bounds
\[
 B_y=\la\norm{|C||u|}_{2,D_R},\qquad
 |h(\theta)|\le\la R(|C\cdot n|+|C|)|u|
\]
for the volume dual norm and the density on the circle per unit
angle, respectively. The volume estimate uses the trace-free
identity of Section~\ref{energycheck}.

To retain cancellation in the constant part let $\psi$ be the
disturbance stream, $\Psi$ the test stream and
$Y=-\e^{-\xi}(\Psi_{\xi\xi}+\Psi_{\theta\theta})$.
Its flat $L^2$ norm is the test energy norm. With $H_a=r a\cdot
\grad\psi$ the functional divided by $\la$, up to overall sign,
is represented in angular mode $n\ge0$ by
\[
 \mathbf1_{\xi<L}(H_a)_n+(H_a)_n(L) K_n(\xi).
\]
Indeed integrate the two stream gradients by parts and solve
$-\Psi_n''+n^2\Psi_n=\e^\xi Y_n$ for the boundary derivative.
For $\xi<L$ the kernels are $-\e^{\xi-L}$,
$-(1+\e^{2(\xi-L)})/2$ and $-\e^{(n+1)(\xi-L)}/2$ for
$n=0,1,n\ge2$, respectively. Beyond $L$ only the last case is
nonzero, with kernel $\e^{-(n-1)(\xi-L)}/2$. For $n\ge2$ project
off $\e^{-(n-1)\xi}$, the sole square integrable annihilator
obtained by solving the homogeneous adjoint equation. This also
gives the projection onto the span of the two radial trace kernels.
The two coordinate forces have opposite parity. The entries below
are bounds for their norms $S$ and trace projections $P$, to be
combined in quadrature with factors $|a_1|,|a_2|$.
\[
 \begin{array}{c|rr|rr}
 R&S_1&S_2&P_1&P_2\\\hline
 1600&33.24&324.9&28.5&104\\
 1800&33.31&333.22&28.47&108.78
 \end{array}
\]
The computation \code{linear/tools/dual.py} integrates the reference
coefficients and bounds the change by the rectangle bounds $D_b$
in the volume and on the trace.

Put $m_h=\norm h_1/\sqrt{2\pi}$ in angle, $N=100$ and
$f_N=1/(4(N+1))$. The circle contribution has squared norm at most
\[
 C_y^2=f_N\norm h_2^2+
 \left(L/2+3/4+\tfrac12\sum_{j=1}^N1/j-(2N+1)f_N\right)m_h^2 ,
\]
since mode $n$ gives Cartesian frequencies $1\pm n$ whose radial
kernels have squared weights at most $1/(4|1\pm n|)$, mode one has
weight $L/2$ at zero frequency and mode zero $1/2$ at frequency one.
On $1<r<2$ the circle representer has gradient norm at most $.61m_h$.

For $L_y$ use the $L^2$ norm $A_y$ of the trace-free part of
$\grad L_y-\la(L_y\otimes(e_1+C)+C\otimes L_y)$.
The bound used in \code{source.py} is therefore
\[
 B_y+\sqrt{S^2+C_y^2+2PC_y+A_y^2+2A_y(S+.61m_h)} .
\]
For symmetric data put $a_2=0$. The constant lift has squared
gradient integral $495\pi|a|^2/7$ by integrating the quintic.
For the remaining lift use $|y-a|\le r\sup_{r\le2}|\grad y|$
and the corresponding stream bound obtained by radial integration.

\subsection{Integration and return}
The program \code{source.cpp} (A.2) bounds the centre, its change on
the disc and the derivatives by integrating the kernel of
Section~\ref{farcheck} against the two component bounds. Near a pole
with radial gap $d$ the angular integral of the inverse distance over
an interval of length $h$ is at most $2\operatorname{arsinh}(kh/(2d))/k$,
$k$ the geometric mean radius times a lower sinc bound. All three
source tables dominate the recomputed bounds with ratio below
$.999210$. The distant source alone gives dual and gradient bounds
$.000029$ and $.00000164$.

For the improved return start with the local convolution bounds
on $\gamma\eta$ on $1800<r<6400$. In the rectangle
$1700\le x_1\le6400$, $|x_2|\le192$ use boxes of widths $100,2$,
clipped to the annulus. Update the five upper bounds up to
$x_1=6200$, $|x_2|=128$ by convolving the smaller of the current
and initial bounds through $\la\Phi$. Retain the original bound
elsewhere. In a displacement box $(m,n)$ a target box $(i,j)$
can see the four source indices
$\{i-m-1,i-m\}\times\{j-n-1,j-n\}$. Take their maximum, reflecting
a negative second index $p$ to $-1-p$. The majorants have this
symmetry even for nonsymmetric velocities. Induction proves every
update since the source there is $-\la By$. After 24 steps take
all boxes touching each integration cell. The directed run
(\code{linear/runs/verified/boxes.txt}, 168\,340 polar groups and
$10\,763\,344$ cells) gives $.003113164$ and $.001638433$, inside the
improved entries $.00337$ and $.00169$.

\subsection{Variation of the transport}
For a measure on $0\le\xi\le L$ with angular marginal of mass $U$
and density at most $m$, the squared embedding constant from $V$
is at most
\[
 \frac U{2\pi}(L+1+\log(4\pi m/U)).
\]
Indeed the scalar Dirichlet Green kernel on the half-cylinder is
\[\frac1{4\pi}\log((\cosh(\xi+\xi')-\cos\alpha)/
(\cosh(\xi-\xi')-\cos\alpha))\] at angular separation $\alpha$.
Bound it by $(L+\log(2\pi/|\alpha|))/(2\pi)$ and concentrate the
density around zero to bound its row integral. The Schur test
gives the assertion, applied componentwise in Cartesian coordinates.

Take $L=\log R_2$, $b=\partial_\tau C(\tau)$ and
$Q=23.49r\sup_{\tau\in I'}|\partial_\tau C(\tau)|$.
Integrate $lB_b v$ against $z\in V$ on $D_{R_2}$. Both fields
$b,v$ are solenoidal. The volume term pairs $l(b\otimes v+v\otimes b)$
with $-\grad z$. The trace-free part of the tensor in parentheses
has norm $\sqrt2|b||v|$ and
$2\norm{\operatorname{sym}\grad z}_2^2=\norm z_V^2$ by zero trace
and density. Thus the absolute value is bounded by
\[
 \norm{Qv}_{L^2(\dd\xi\dd\theta)}\norm z_V+
 2\int_{\xi=L}Q|v||z|\dd\theta ,
\]
where the two normal fluxes give the last term. Use the embedding
above with $Q^2\dd\xi\dd\theta$ in volume and $Q\dd\theta$ at $L$.
If the resulting squared bounds are $A,T$, the cost per unit
$\norm v_V\norm z_V$ is $\sqrt A+2T$. For the additional field
$Y$, use $|Y|\le Y_*$ and the square root of each mass on its
side of Cauchy--Schwarz. Each mass is at most the corresponding
displayed squared bound since $L+1>2\pi$.

On each cell let $D_j$ bound the Euclidean length of the flat
stream gradient at parameter order $j$, taking separate Bernstein
maxima for its components. A majorant for $Q$ is
$23.49\sum_{j=1}^5 j h^{j-1}D_j$, where $h$ is the stored upper
radius $.02500000000001$. On the $132\times538$ grid
\code{variation.py} includes the whole cell meeting the cut.
The reported $\sqrt A$ and $T$ are below $11.602351201$ and
$3.111322131$, so $\sqrt A+2T<17.824996$. This gives the uniform
transport bound of Computation~\ref{variation}.

For independent parameters drop the absolute Oseen column and retain
$1.1(33.1)^2c_k/\sqrt{r_{\rm hi}}$ in $W_k$ units, with $.02\alpha_k$ added
beyond $R_2$. For $v\ge9$ the packet estimate above leaves a tail below
$40\cdot10^{10}Y^9\e^{-Y^2}<10^{-12}$. On the join add $\chi'D$,
$2\chi'D_\xi+\chi''D$ and $\chi'D_\theta$ to the jets, $D$ the parameter
derivative of the stream difference; there the $.02\alpha_k$ term alone
exceeds $.0006$ in each row. The program \code{transport.py} gives the
annular maximum $3.555094$ and far ratios including the join below
$(4.157,8.168,6.226,6.548,5.527)$, which gives the bound 11. For the
distant class both the dual and the gradient cost are at most $.0024$
times their unreduced values.

\section{Bounds on the Oseen integrals}\label{farcheck}
We give the details of Computation~\ref{conv} and of the lower
table in Computation~\ref{obs}. Files in this section are relative
to \code{exterior}. For the moment the parameter ranges over
$K_b=[2\,{\rm fl}(11.72),2\,{\rm fl}(11.745)]$, with nearest
binary64 rounding.

\subsection{Cancellation in the kernel}
Write $s=|z|$, $(c,b)=z/s$, $t=\la s/2$, $q=t(1-c)$ and set
\[
 U=\e^{tc}K_0(t)/(4\pi),\quad V_1=\e^{tc}K_1(t)/(4\pi),\quad
 Z=V_1-1/(4\pi t),\quad J_1=t(V_1-U).
\]
Here $K_j(t)=\int_0^\infty\e^{-t\cosh u}\cosh(ju)\dd u$.
Then
\[
 E=U I+Z\begin{pmatrix}c&b\\b&-c\end{pmatrix}.
\]
Indeed the scalar convected fundamental solution is $2U$ by
exponential conjugation of the modified Helmholtz equation (the
logarithmic coefficient is $-1/(2\pi)$). The first column is
$2Ue_1+\la^{-1}\grad(-\log s/(2\pi)-2U)$ by the Fourier formula.
Symmetry and the trace give the rest. Differentiation yields
\begin{align*}
 s\partial_1 E_{11}&=(1+c)qU+(1-2c^2)Z,\\
 s\partial_1 E_{12}&=b(qU+J_1-2cZ),\\
 s\partial_1 E_{22}&=(1-c)qU-2cJ_1-(1-2c^2)Z,\\
 s\partial_2 E_{11}&=-b((1+c)tU+J_1+2cZ).
\end{align*}
Divergence gives the last two entries. In particular one must
subtract the two Bessel functions before estimating $J_1$.
With $B=\e^{-q}/\sqrt{32\pi t}$,
\[
 1-1/(8t)\le U/B\le1,\quad 1\le V_1/B\le1+3/(8t),\quad
 1/2-3/(8t)\le J_1/B\le1/2 .
\]
Substitute $w=t(\cosh u-1)$ in the integrals. The first ratio
is the mean of $(1+w/(2t))^{-1/2}$ under the gamma law of shape
$1/2$ and rate one. The third has an extra factor $w$.
Integration by parts gives the second as the mean of
$(1+w/(2t))^{1/2}$ at shape $3/2$. Tangents at zero suffice.

For small arguments use
\[
 K_0(t)=\sum_{j\ge0}
 (H_j-\log(t/2)-\gamma_E)(t/2)^{2j}/(j!)^2,\quad K_1=-K_0',
\]
where $H_j$ are harmonic numbers and $\gamma_E$ is Euler's constant.
The equation $(tK_0')'=tK_0$ gives the recursion and the integral
fixes the constant. For example the difference between the
integrals with $\cosh u$ and $\e^u/2$ tends to zero by the bound
$t\e^{-u}/2$. In the table calculation the scaled functions are
continued backwards using this differential equation. The
series tails are bounded by geometric sums, also after
differentiation. The check \code{far3/table_exact.py} encloses
the table generation errors, allowing amplification $2^{18}$.
For a bound directly at the pole put $X=t\e^t K_0$,
$Y=t\e^t K_1$, $k=\sqrt{\pi t/2}$. Then
\[
 \sqrt{2\pi}t/\sqrt{1+4t}\le X\le k,\qquad
 1-2k/3\le(Y-1)/t\le1.
\]
Use Jensen's inequality, $Y(0+)=1$ and
$1-X\le Y'=Y-X=\int_0^\infty\e^{-w}\sqrt{w/(w+2t)}\dd w\le1$.
Thus $4\pi Z=\e^{-q}(Y-1)/t-(1-c)(1-\e^{-q})/q$ is regular
as a function of direction at the pole.

\subsection{Integration on bounded ranges}
The two polar systems are centred at zero and at
$x$. A smooth partition uses the second around the kernel pole,
vanishing before it reaches the inner source circle. In the first
system split off a strip of width $d_{\min}/64$ there, where
$d_{\min}$ is the lower target distance. Integrate the factor
$(|y|-R_1)^{-.6}$ explicitly. In the second system the Jacobian
cancels the gradient pole. The remaining logarithmic singularity
has primitive $s^2(\log s-1/2)/2$ with the area factor.
For the smooth cells the test integrates a centred affine
expansion, bounding its remainder by interval differentiation.
Equivalently, in each coordinate with half-width $a$ the cost in
the average is at most $a^2\sup|f''|/6$. At a change of active
formula take a range or a first derivative bound on the pieces.
The target coordinates and $\la/2$ also range over intervals.
The absolute values are taken inside the source integral.
The codes sometimes reflect the wake axis, which just changes
signs in the component formulae.

The cell programs \code{far3.cpp} and \code{near3.cpp} use binary64
with outward widening and their own enclosed elementary functions
(A.2); the scaled Bessel functions are interpolated from tables at
9\,217 nodes whose entries, including the cancellation in the fourth,
are checked in exact integer arithmetic by \code{table_exact.py}, and
the interpolation error is charged separately. A target rectangle is
accepted only if every row is strictly below its cap. An exact
rational checker then reads the dyadic results of all accepted
leaves, adds the first-band correction, and proves that the accepted
rectangles cover each target with no gap. There are six coverage
tests:
\[
\begin{array}{lll}
 \text{target radii}&\text{cap}&\text{leaves}\\\hline
 r_b\text{ to }1600.00501&(.170,.238,.161,.010,.088),\ .281\text{ with }\gamma&149\\
 r_b\text{ to }6400&Q_k,\ .92\text{ with }\gamma&15\,621\\
 6400\text{ to }10^{11}&Q_k&4\,216\\
 r_b\text{ to }1601,\ |y|\ge R_e&.0006&581\\
 1601\text{ to }6400,\ |y|\ge R_e&.0024&966\\
 6400\text{ to }1.07\ten{15},\ |y|\ge R_e&.15&5\,105
\end{array}
\]
Here $r_b={\rm fl}(1600.005)$ and $R_e=5\ten6$. In all, 24\,972 targets
are covered; the smallest absolute margin below a cap is
$2.702313806\ten{-6}$, and the endpoint increase from $K_b$ to $I$ is
below $10^{-9}$. Removing a rectangle or lowering a cap makes the
checker fail. The 180 local bounds in \code{runs/local_rows.txt}
are checked to tile the full radial and angular grid of
\code{row_bounds.py}. The observations of Computation~\ref{obs} read
the same 180 bounds and use them only as the caps $Q_k$ proved by the
second and third tests above. The floating-point sweep that proposed
these bounds is not used.

\subsection{The open strip at the inner circle}
Set $\delta=r_b-1600$, $D_*=.005000000001$ temporarily in this
paragraph. For $0<d\le\delta$ first take sources at distance
$v=|y|-1600<\delta$. Bound the two densities by $P_i+Q_iv^{-.6}$
on angular cells. In this strip $v^{.6}p_v\le13.26$, whereas
$p_d\ge318$ in the denominator. For arc difference $l=1600\Delta
\theta$ with $|l|\le a=.08429$ the distance exceeds
$\sqrt{(d-v)^2+(.99999999l)^2}$ and $t<1$. On $200\times400$
rectangles in $(t,c)$ the small argument formula above gives
$.169$ for $s$ times either axial column length or transverse
entry. Use degree 20 for $(1-\e^{-q})/q$, with error
$2^{21}/22!$. For $p=0,.6$, the integral of $v^{-p}/s$ in
$\dd l\dd v$ is at most
\[
 \frac{2D_*^{1-p}}{.99999999(1-p)}
 \left(4.22+\frac1{1-p}+\frac{(1-p)D_*}{4(2-p)a}\right).
\]
Integrate first in the arc coordinate $l$, then rearrange in $v$
against $v^{-p}$; this gives the decreasing bound $2\operatorname{arsinh}(2a/v)/.99999999$.
Allow the Jacobian $1+D_*/1600$. On the rest use the positive
lower distance and the exponential and potential bounds above.
The program \code{strip_direct.cpp} (A.2) uses $393(1+2\cdot506)$
cells and gives less than $.11,.003$ in rows 2 and 3, allowing
also the ratio of $\gamma$'s.

For $v\ge\delta$ dilate both variables by
$u=(1600+d)/r_b$, mapping the target back to $r_b$. The parameter
of the new kernel is $u\la$. The shift below $K_b$ is less than
$.0000733$. Section~\ref{endpoint} gives a factor $1.39$ for
the ring bounds $.161,.010$ and $.281$ (the last with $\gamma$)
from the 149-cell test. To compare the powers put $a_0=d/\delta$.
Then $v'=(v+\delta(1-a_0))/u$. If $v'\le.05$ the cost is at most
$((2-a_0)/u)^{.6}$. If $v'>.05$, then $v>.05u-\delta(1-a_0)>.0449$
whether or not $v$ lies above $.05$, and
$v/v'=u/(1+\delta(1-a_0)/v)\ge1-.113(1-a_0)$; with logarithmic slopes
of modulus at most one for each power product, also across the
break at $.05$, the cost is at most $1/.887<2^{.6}$. The factors involving $L$ are
unchanged. The exponential ratio through $120000$ costs at most
$1.000021$ and the remaining powers of $u$ at most $1.00004$
by substitution. This gives $1.517$ overall. In row 2 the
denominator contributes $a_0^{.6}$, so $a_0(2-a_0)\le1$ and
$a_0^{.6}\le1-.6(1-a_0)$ absorb either case and reduce the factor
to $1.0001$.
Thus the full ratios are below $.34,.028$, and the weighted
ones below $.71$. Row 4 follows by divergence. For the distant
source alone the dilated estimate is $1.517\cdot.00085<.0024$.

For values integrate along a radius from the ring. The ring
bounds are $.170,.238$ and $.281$ with $\gamma$, up to $10^{-9}$.
The value weight changes by a factor at most $1.00001$ in this
direction. Integrating the derivative weights with
$\int_0^\delta v^{-.6}\dd v=\delta^{.4}/.4$ gives multipliers
$.115,.177$ on rows 2 and 3 for the first value and $.21$ on
row 2 for the second, by divergence. Allow another $1.000005$
for $\gamma$. This gives $.34$ and $.92$ as required.

\subsection{Beyond the last circle}
Write $S(z)=1+\la(|z|-z_1)$. Each exponential term of the kernel is
bounded by a constant times $s^{-n}q^j\e^{-q}$, using $b^2\le2q/t$ and
the quadratic Taylor remainders of the gamma means above; the
potential term is a polynomial in the direction cosines times $s^{-1}$
or $s^{-2}$. For the first column at $\la=25$, $s\ge800$, division by
$W_k$ gives $(.063896,.0063742,.061782,.35036,.061773)$, since the
radial powers after division are nonincreasing. Dilation by
$\mu=\la/25$ costs $\mu^{j_k-a_k}$, and $\widehat w_k/W_k\le
(2.32,.256,2.406,12.967,2.419)_k$ on $O$. The remaining elementary
bounds of Computation~\ref{conv} follow by splitting at $6400$,
$121\,600$ and $R_e$.

For $r\ge1.07\ten{15}$ and $|y|\ge r/8$ bound the sources, divided by
$G_\infty=R_e/R_2$, by multiples of $W_c(y)=(1+|y|)^{-2}/S(y)$. Use
$S(x)\le S(y)+S(z)$ or $S(x)\le S(y)S(z)$ with
$q^j\e^{-q}\le C_{j,h}S(z)^{-h}$,
$C_{j,h}=\sup_{v\ge0}v^j(1+2v)^h\e^{-v}$, split at $|z|=r/2$ and
$|z|=1/2$, and integrate in angle with
$\int S^{-1}\dd\theta\le2\pi/\sqrt{2\la s}$ and
$\int S^{-1/2}\dd\theta\le2\pi\operatorname{arsinh}(\sqrt{2\la s})/\sqrt{2\la s}$.
The transverse derivative uses the curl and $\partial_1E_{21}$. For
$R_e\le|y|<r/8$ sum the mass in shells of ratio $1.15$ up to $10^{13}$
and by one integral beyond, comparing $\sqrt{S(x)}$ and $\sqrt{S(z)}$
along the segment with $|\grad\sqrt S|\le\sqrt{\la/(2|z|)}$. The
resulting upper bounds $.08561,.01700,.02531,.12597,.02030$ complete
the estimate $.15$ for distant sources.

It remains to add $1600<p=|y|\le R_e$ for $r\ge10^{11}$. With
$\dd\nu=\la\sum_i\Phi_i[\eta]\dd y/G_\infty$, the source envelopes and
$\int S^{-1}\dd\theta\le.92/\sqrt p$ give total mass $<1.65$ and
$\int b_0^2y_2^2\dd\nu<.83$, $b_0^2=\la/(2L_0)$, $L_0=10^{11}-R_e$.
Shifting first horizontally and then vertically,
\[
 \int W_k(x-y)/W_k(x)\dd\nu\le1.001(1.001\sqrt{1.65}+\sqrt{.83})^2<4.86 .
\]
Both columns cost at most $.08\alpha_kW_k$ at these distances, by
$|E_{22}|\le.008W_1$ and $|\partial_1E_{22}|\le.12W_2$, and
$.08\cdot4.86+.15<.55$. This holds also with $\gamma$, whose target
value is one.

\subsection{A loose comparison for complex parameters}
For Section~\ref{vary} put $\sigma_y=1+|y|-y_1$ and $p=|y|$. With the
weights at parameter one, convolution of
$(1+p)^{-2}\sigma_y^{-1}(1+(p-1600)^{-.6})\mathbf1_O$ against $W_k(x-y)$,
replaced by $1/|x-y|$ when $|x-y|<1$, costs at most $10^6W_k(x)$. The
mass is below 100; dyadic rings near the pole cost below 6000 since
$\sigma_x\le3\sigma_y$ there; on $1\le|x-y|\le r/2$ subadditivity gives
$2\sigma_x^{-b_k}$ and $p\ge r/2$; for $|x-y|\ge r/2$ either the mass
suffices or $\sigma_z\ge1+(x_2-p\sin\theta)^2/(6r)$ and the angular
measure of $|x_2-p\sin\theta|\le u$ is at most $16\sqrt{u/p}$.
Restoring the target parameter costs at most 24.

The constants of this subsection and the last are evaluated by
\code{tail_phi.py}, \code{tail_constants.py} and \code{tail_cut.py}
in \code{exterior/tail} with interval arithmetic (A.2).

\section{Observations of the inner solution}
\subsection{Two kernel norms and the incident fields}
Integrate in $w=x-z$. If $Y=\sup_{|z|\le2}|\phi_x(z)|$, then
$|\phi_x-L_{\phi_x}|\le|\phi_x|+rY|\chi'|$, which costs $3.6983Y$ in
$L^4$ and $1.3111Y$ in the half weighted norm. For target radii
$[r_0,r_1]$ enlarge the target sector by $\arcsin(R_1/r_0)$, split it
into 64 sectors and use, at angular distance $a$,
\[
 \max(r_0-R_1,(r_0^2-R_1^2)/b)\le|w|\le b,\qquad
 b=r_1\cos a+\sqrt{R_1^2-r_0^2\sin^2a},
\]
on radial pieces of ratio at most $1.1$. For the weighted square, at
most $2\pi((1+\log l)^{-1}-(1+\log h)^{-1})$ of the squared weight lies
between source radii $l$ and $h$; allocating it to cells in decreasing
order of the kernel bound maximises the sum. Near the circle split off
$|w|<.01$, where $w\cdot x/|x|\ge h$ and the integrals of
$|w|^{-4},|w|^{-2}$ are at most $\pi/(4h^2)$, $\pi\log(.01/h)$. Beyond
$10^7$ use suprema on the translated disc, the shift of
$|w|-w_1$ being at most
$R_1\min\{2,2\arcsin\sqrt{s(x)/(2|x|)}+\arcsin(R_1/|x|)\}$. The serial
program (A.2) on $40\,391$ leaves gives $805.5939722$ and
$.1799951696$.

For the incident functionals bound each component of $\la By$ outside
the lift by $23.49(|C|g+|(\grad C)_{i\cdot}|V)$ with the local gradient
and velocity bounds $g,V$ of Section~\ref{sourcecheck}, and integrate
against each absolute kernel entry. For a cell of radial width $h$ and
$v=a\sqrt{p|x|}\max(.63661,1-\Delta^2/24)$ the mean reciprocal
distance is at most $\operatorname{arsinh}(v/h)/v+\operatorname{arsinh}(h/v)/h$.
On the wall annulus, with $A=|y(0)|$ and $Y,J$ bounds for the kernel
and its gradient on $r\le2$, the lift and complement norms follow by
polynomial integration and the product rule. The program
\code{flux/incidents.cpp} (A.2) covers 18 shells with 4\,253 tests and
2\,304 leaves and gives $.03$, $.9$ and $.00216$ for the distant class.

\subsection{A test field and a flux}
The remaining estimate is $d(\ell_x)\le24.25\eta_k/\beta_k$. Use a
compactly supported solenoidal test $z$ with piecewise polynomial
stream. On the log cylinder put $D=(\partial_\xi,\partial_\theta)$,
$Q$ the frame of radius and tangent, $Z=z+L_{\phi_x}$ and
$P=\mathbf1_{r<R_1}\phi_x-\mathbf1_{r<R_2}Z$. Then
$\ell_x(u)-a(u,z)=\int(M:Du+f\cdot u)$ in flat measure with
\[
 M=-DZ+\la r(P\otimes Q^TC-Z\otimes Q^Te_1),\qquad
 f=\la r^2(\grad C)^TP.
\]
Subtract a matrix flux $F$ with matching normal components. Since
$Du:Q=0$, with $\Pi A=A-(A:Q)Q/2$,
\[
 d(\ell_x)\le\norm{Dz}_2+
 2\{\norm{\Pi(M-F)}_2+2\norm{\xi(f-\diver F)}_2\}
\]
by the one-dimensional Hardy inequality. On each cell the flux is
built from its four side integrals plus the primitives of the desired
divergence, which preserves normal traces and gives exactly the
proposed divergence. The angular tests use common Bernstein weights of
degree five; parameter variation rescales the flux by $\la/\la_c$ at
relative cost $.0011$.

\subsection{From charts to the entire observation region}
The infimum defining $d$ is a seminorm, so it suffices to bound a real
component after rotation. For $1600<r\le1660$ use horizontal lines in
the wake and interpolate between sampled bounds $C_j$ at distances
$x_j$ by a Blaschke product in $w=(\zeta^\nu-x^\nu)/(\zeta^\nu+x^\nu)$,
$\nu=6/5$, on the sector $|\arg\zeta|\le5\pi/12$, where the distance
function has real part at least $(\cos\sigma-.05)(S^2+|\zeta|^2)$. The
residue theorem gives
\begin{align*}
 &\sum_j C_j|\Psi(x_j)|(1-w_j^2)
    \prod_{i\ne j}\left|\frac{w_i}{\tanh((\nu/2)\log(x_i/x_j))}\right|\\
 &\quad+\prod_j|w_j|\frac{2\nu}{\pi}
   \int_0^\infty H(t)(t/x)^a\frac{(t/x)^\nu}{1+(t/x)^{2\nu}}\frac{\dd t}{t}
\end{align*}
for a multiplier $\Psi=(\zeta/x)^a$ and a ray bound $H$; a term
$Ct^{-b}$ integrates to $Cx^{-b}/\cos(\pi(a-b)/(2\nu))$.

Beyond 1660 split off the potential, expanded geometrically with
separately tested harmonic functionals up to order 120 and a uniform
bound beyond. The exponential part solves $(-\Delta+\la\partial_X)u=0$
in the target and tends to zero, so the maximum
principle propagates a majorant from a starting circle. The barriers
are positive sums of constants, $(1+2w/a)^{-m}$ with $w=\la(r-X)/2$,
$a\ge1$, $0\le m\le1$, and reflected pairs
$((R-c)/\varrho)^s\e^{-\la(\varrho-X+c)/2}$, $\varrho^2=(X-c)^2+(y-e)^2$, $s=.499$,
on which the operator is a positive multiple for $\varrho\ge12$. The 110
exponential records on eleven circles give the boundary comparisons.
The charts join along closed radial spans, $29,29,45,34$ for rows 0
to 3, up to $10^9$; row 4 follows from divergence. Beyond $10^9$ the
kernel bounds on the translated disc are $Y=.000202$ and $J=4\ten{-7}$
relative to $\eta_k$, and the zero witness gives
\begin{align*}
 &23.49\{(18+10\sqrt{\log1600})Y+65.24\sqrt{7500\cdot18}\,J\}\\
 &\quad+B+23.49\{2.85\cdot10.5Y+1.85\sqrt{2\log2-.75}\,B\}<.84,
\end{align*}
$B=33.46Y+3.1J$. The flux programs (A.2) and an exact checker of the
union of charts verify the table of Computation~\ref{obs}.

\subsection{Decimal endpoints}\label{endpoint}
The gap from either end of $I$ to $K_b$ is below $2\ten{-15}$. On
$l=c+ht$ take the Bernstein ellipse of parameter 950. For an analytic
function bounded by $B$ there put $E(r)=2B(r/950)^{n+1}/(1-r/950)$. If
its real bound on $K_b$ is $a+b|l-\la|$, $y=|\la-c|/h>1$ and
$r\ge y+\sqrt{y^2-1}$, the extrapolated bound is
\[
 aT_n(y)+bh(y^2-1)U_{n-1}(y)+E(r)+T_n(y)E(1),
\]
since the Lobatto cardinal values alternate in sign outside the
interval, with absolute sum $T_n(y)$ and first absolute moment
$(y^2-1)U_{n-1}(y)$. For the convolutions freeze signs, directions and
weights; each weight changes by at most the ratio of parameters, whose
fourth power is at most $1+.18|l-\la|$. Use $B=10^{30}$, $n=14$,
$r=1.000001$, and for the strip shift $n=11$, $r=1.08$, giving a
multiplier below $1.377$ and additive error below $.00002$. For
observations take witnesses $z_j$ at the nodes and use
$\sum L_j(l_j/\la)z_j$; the cost per node is at most $1+.18|l_j-\la|$,
and degree 16 with the majorant $10^{37}$ gives the $10^{-6}$ additions.
The majorants are those of Computation~\ref{complexbound}. The programs
\code{close_split.py} and \code{close_interval.py} evaluate the
extrapolation in exact rational arithmetic (A.5); the latter includes
the $10^{-9}$ addition to the convolution and the $10^{-6}$ additions to
the five observations on the closed decimal interval.

\section{Spectral comparisons}\label{spectest}
All files in this section are in \code{oscillation}. We explain
first how a finite matrix can bound the number of small singular
values on the infinite domain. We then use this information twice,
with different trial functions, to locate the zero and to approximate
its null vectors.

\subsection{A finite rank correction}
Use the half-plane, multiplying a restriction by $\sqrt2$ to
preserve norms. In this subsection $A$ denotes the centre of
\eqref{pencil}, at $\widehat\mu=\ii\omega$, $\omega=8.5561k$, $\la=\la_c$,
$g=0$. Write $U_b=e_1+C(\la_c)$, $d=(1+\delta^2)^{1/2}$.
With $E_b=\mathrm{sym}\,\grad U_b$ put
\[
 m=\delta\omega-\frac{\delta^2\la_c^2}{4\eta}|U_b|^2
                         -\frac{\delta\la_c}2|\curl U_b|.
\]
Then
\[
 \Re[(1-\ii\delta)\dual{Av}{v}]\ge
 (1-\eta)\norm{\grad v}_2^2+
 \int_\Om(m|v|^2+\la_c E_bv\cdot\bar v).
\]
Indeed drift is skew, so costs at most
$\delta\la_c|U_b||\grad v||v|$ before Young's inequality. The
antisymmetric part of the other term costs the curl term in $m$.

The parameters of the test are as follows. Use the stored numbers
for $\delta=2\vartheta\eta\omega/\la_c^2$,
$\kappa=\delta\omega-\delta^2\la_c^2/(4\eta)$, using
$\vartheta=1/2$ for $\kappa$ alone in the first row. No equality
between independently rounded numbers is required.
\[
\begin{array}{c|ccccccc}
 k&\eta&\vartheta&c&h_{\max}&\theta&l_g&l_m\\\hline
 1&.35&1&.30&.03901&.023&.026&.0075\\
 2\text{--}11&.35&.5&.30&.02501&.008&.010&.004\\
 12&.45&1&.45&.02501&.008&.010&.008
\end{array}
\]
Put $\rho=.014$, $n=.000382+.10343h_{\max}+.0012501$ in
the first row and $\rho=0$, $n=.002511k$ elsewhere. Define
\begin{align*}
 D_c&=66.5\la_c(8\kappa)^{-1/4}(2\ten{-7}+\rho\,2\ten{-5}),
 &D&=h_{\max}/(\la_c-h_{\max})+D_c,\\
 W&=.32 h_{\max}+\la_c(2\ten{-6}+\rho\,10^{-4}),
 &M&=W+n/\sqrt\kappa .
\end{align*}
Then, with unmarked norms in $\V_\kappa$,
\[
 |\dual{(\mathcal L-A)x}{w}|
 \le(D\norm x+M\norm x_2)\norm w .
\]
Use the trace-free estimate of Section~\ref{cross} on each real
coefficient, the inner fourth norm for $D_c$, the outer supremum for
$W$, and $|\widehat\mu-\ii\omega|\le n$. The terms containing $\rho$ in
the velocity errors are spare for frozen $g$. For $|h_\la|\le.04$ the base programs give
$\la_c\norm{\delta C}_\infty\le.32|h_\la|$ from the sums of absolute
Taylor terms (Computation~\ref{extra}).
In the rotated real part subtract $dD_c\norm v^2$ and
$l_g\norm{\grad v}_2^2+l_m\norm v_2^2$. The last two coefficients
cover $d(D-D_c)+\theta$ and $d^2W^2/(4\theta)$ plus $dn$ in the
first row or $\delta n$ for purely imaginary frequency changes.

On a rectangle in $(\xi,\theta)$, now using $\theta$ for angle,
set $N=r^2[(c\kappa+l_m-m)I-\la_c E_b]$. Off the mesh,
$r\ge17000$, the exterior bounds give $N\le0$. Inside use flat
measure and project Cartesian components onto tensor polynomials
by $P$. With $\bar N$ the cell mean, $u$ an upper bound for the
largest eigenvalue and $\tau_c>0$, orthogonality gives
\[
 \int Nv\cdot\bar v\le
 \int [N+(N-\bar N)^2/\tau_c]Pv\cdot\overline{Pv}
                  +(u+\tau_c)\norm{(1-P)v}_2^2 .
\]
Let the cell have sides $a$ in $\xi$ and $b$ in $\theta$, with
projection degrees $j$ and $j'$. For $m\ge0$ let
\[
 M'_m=\inf\Big\{\int_0^1|v'|^2\Big/\int_0^1|v-\Pi_mv|^2\Big\},
\]
the infimum over $v\in H^1(0,1)$ with $v\notin P_m$, where $\Pi_m$
is the $L^2$ projection onto polynomials of degree at most $m$.
Then
\[
 \norm{(1-P)v}_2^2\le\max(a^2/M'_j,\;b^2/M'_{j'})\norm{\grad v}_2^2
\]
on the cell. Indeed, with $P=\Pi_\xi\Pi_\theta$,
$v-Pv=(v-\Pi_\xi v)+\Pi_\xi(v-\Pi_\theta v)$; the second term lies
in the range of $\Pi_\xi$ and the first is orthogonal to it, and
$\Pi_\xi$ contracts, so $\norm{v-Pv}^2\le\norm{v-\Pi_\xi
v}^2+\norm{v-\Pi_\theta v}^2$. On each line scale to $(0,1)$,
apply the definition of $M'$, and integrate over the other variable.
Charge the derivative squared with $(u+\tau_c)_+$ times this
constant, within $1-\eta-c-l_g$.

The constant $M'_m$ is not the Poincar\'e constant $M_m$ of
functions orthogonal to $P_m$: the projection does not contract the
derivative, and $M'_m<M_m$ for $m\ge2$ ($80.763$, $132.870$,
$195.325$ against $87.863$, $150.894$, $225.505$ for $m=2,3,4$).
We use the following bound. $M'_0=\pi^2$, since $v-\bar v$ is
orthogonal to constants and has the derivative of $v$. For $m\ge1$,
if the spherical Bessel functions $j_{m-1}$ and $j_m$ have no zero on
$(0,X]$, then $M'_m\ge4X^2$. Proof: let $V$ be the Volterra
operator $w\mapsto\int_0^xw$. Since $v=v(0)+Vv'$ and $(1-\Pi_m)1=0$,
$1/M'_m$ is the largest eigenvalue $\sigma>0$ of the compact
self-adjoint operator $V^*(1-\Pi_m)V$. For an eigenfunction $w$, the
function $v=Vw$ is of class $C^2$ and $\sigma v''=-(1-\Pi_m)v$ on
$(0,1)$. The reflection $x\mapsto1-x$ commutes with $\Pi_m$ and with
$d^2/dx^2$, so we may take $v$ even or odd about $t=x-\frac12$ with
$(1-\Pi_m)v\ne0$. Put $k=\sigma^{-1/2}$ and let $q\in P_m$ solve
$q''+k^2q=k^2\Pi_mv$; $q$ has the parity of $v$. Then $v=A\cos kt+q$
or $v=B\sin kt+q$ with $A$ or $B$ nonzero, and applying $\Pi_m$
gives $A\,\Pi_m\cos(k\cdot)=q''/k^2\in P_{m-2}$ (likewise for the sine).
So $\cos(k\cdot)$, respectively $\sin(k\cdot)$, is orthogonal to the
Legendre polynomial $P_d(2t)$ of the largest even, respectively odd,
degree $d\le m$, and $d\in\{m-1,m\}$. Since
$\int_{-1/2}^{1/2}e^{\ii kt}P_d(2t)\,dt=\ii^dj_d(k/2)$, this means
$j_d(k/2)=0$, hence $k/2>X$ and $M'_m=k^2>4X^2$. The program
\code{proof/projpoinc.py} proves in exact rational arithmetic that
$j_{m-1}$ and $j_m$ have no zero on $(0,X_m]$ with $X_m$ just below the
first zero of $j_{m-1}$, which gives the lower bounds $9.869604$,
$39.478417$, $80.762914$, $132.869847$, $195.324774$ for
$m=0,\dots,4$, and lower bounds for $m\le8$ in the same way; a control with $X_m$ slightly above that zero is not
proved. The first and second harmonics use degree four in $\xi$ on
some cells, the third harmonic degree two, and the others degree at
most one.

Factor the positive part of the resulting moment matrices into
rows $\Lambda$, allowing a loss $\gamma\norm v^2$ for matrix
errors and any discarded directions. This gives
\begin{equation}\label{rotate}
 c_0\norm w^2\le\Re[(1+\ii\delta)\dual{\mathcal L^* w}{w}]
             +|\Lambda w|^2,\qquad c_0=c-\gamma-dD_c .
\end{equation}
Adding the finite rank term to the rotated form gives an isomorphism
by Lax--Milgram. This proves the index assertion.

\subsection{A test of the rank}
Write $D_f=(\partial_\xi,\partial_\theta)$ and $L_f=D_f^2$
for the flat gradient and Laplacian. A functional on tests with
stream $\chi$ can be represented by
$\int(bL_f\bar\chi+a\cdot D_f\bar\chi)$. Its squared dual norm is
bounded by
\begin{equation}\label{stressrep}
 \norm{r(b+H)}_2^2+\kappa^{-1}\norm{a+D_f H+D_f^\perp p}_2^2
\end{equation}
in flat measure, for compactly supported $H,p$ of class $H^1$
up to the wall. Their contributions vanish by integration by parts
since $D_f\chi=0$ there. The test norm squared is
$\norm{r^{-1}L_f\chi}_2^2+\kappa\norm{D_f\chi}_2^2$ by the curl
identity. For $A$ acting on a stream $\psi$, with $\Psi$ the
stream of $U_b$, take
\[
 b=r^{-2}L_f\psi,\qquad
 a=\ii\omega D_f\psi+\la_c r^{-2}
                 (L_f\psi D_f^\perp\Psi+L_f\Psi D_f^\perp\psi).
\]
This follows by removing a gradient from the two convection terms.

For each row choose $w_j$ and a representation of
$\Lambda^*e_j-Aw_j$. Form the Gram matrix of the two features
in \eqref{stressrep} augmented by $.2w_j$ in $\V_\kappa$ and
$.15w_j$ in $L^2$. Suppose on a subspace of codimension $q$
its upper bound is
\[
 B<\frac{c_0-d\sigma}
 {1+((\sigma+D)/.2)^2+(M/.15)^2}.
\]
In any $(q+1)$-dimensional low singular space for the adjoint
choose $w\ne0$ with $\Lambda w$ in that subspace. Pair the
residual combination of coefficients $\Lambda w$ with $w$,
using $\norm{\mathcal L^*w}\le\sigma\norm w$ on the trial term.
Cauchy--Schwarz on the three features bounds $|\Lambda w|^2$
by $B$ times the denominator times $\norm w^2$. This contradicts
\eqref{rotate}. Index zero and polar decomposition give the
assertion for the original operator.

The construction in \code{proof/joint.cpp} eliminates trial
coefficients locally over an assembly tree. An upper matrix on
eliminated and retained variables is written below
$XX^*+\diag(0,S)$ with the eliminated block of $X$ triangular and
nonsingular, so the eliminated variables can be chosen to annihilate
$X^*$ on the combined vector; $S$ is added at the next level. Entry
errors, including those of the congruences and of the elimination,
are charged to the diagonal by weighted dominance (A.2, A.4). At the
root restrict to the complement of the proposed exceptional direction
if $q=1$ and check the eigenvalue bound. Only existence of the trial
columns is used.

The grids have $464\times50$ cells for the first comparison and
$160\times31$ for the others. Streams are $C^1$ of degree seven in
each variable and auxiliary fields continuous of degree six or
seven. The residuals are tested with Gauss rules whose Gram error is
checked exactly. The upper bounds $B$ and the targets they must stay
below are
\[
\begin{array}{c|cccccc}
 k&1\text{ even}&1\text{ odd}&2&3&4&5\text{--}11\\\hline
 B&.160525&.219192&.167715&.043887&.055248&.059904\\
 \text{target}&.161163&.221693&.195179&.049036&.065003&.092897
\end{array}
\]
taking the worse parity from $k=2$ on. The first even comparison
is at $q=1$, $\sigma=.090$, the first odd one at $q=0$, $\sigma=.046$,
the second harmonic at $\sigma=.0733$, and the others at $q=0$ with
$\sigma=.20$, $.18$ and $.151$ for $k=3$, $4$ and $5$--$11$. At 12, with $\sigma=.091$, every
trial stream is zero; the auxiliary fields alone give
$.322369<.357617$. As $k$ increases further, keep the same norm and
rotation; only the favourable mass term increases. This gives the
reduction for Computation~\ref{separate}.

\begin{computation}\label{extra}
In the second harmonic test the normalised lower bound is $.0733$.
On the supports of the first trial fields, the change in the
base after the linear term, multiplied by $\la_c$, is bounded
by $.000025$ for $|s|\le1$. The constant $.32$ used above bounds
the corresponding full scaled change per unit $\la$.
\end{computation}
\verif The base programs of Computation~\ref{basecomp} expand the
change of $C$ in the parameter on every cell (A.1). On $|h_\la|\le.04$
the sum from degree one, divided by the radius and including $\la_c$,
is below $.304937$ per unit parameter, and the sum from degree two is
below $.0000143496$ on the trial supports (exact rationals). The
programs bound the Euclidean norm of the complex change $\beta$. For
complex $\beta$ and $v$ the trace-free part of
$\beta\otimes v+v\otimes\beta$ can exceed $2|\beta||v|$ by the factor
$\sqrt2$ (take $\beta=v=(1,\ii)$), so the transport by $\beta$ is
charged with $\sqrt2\cdot.0000143496<.0000203$, which is below the
$.000025$ stated. For $k=2$ use $c_0>.29969$, $d<1.0018$, $D<.00138$,
$M<.0215$ in the same fraction.
On a smaller disc the latter gains the square of the radius ratio
because both lower degrees vanish.

\subsection{The trial pairing}
For Computations~\ref{jet} and~\ref{moving}, use the six streams
on each side in orders $1,s,t,s^2,st,t^2$, conjugating the
arguments on the left null side. The mesh has $536\times49$
cells. In \eqref{pencil} omit $g$, use the affine part of $C$
and put $1-h_\la/\la_c+(h_\la/\la_c)^2$ in front of $\K$.
Denote this polynomial pencil by $\mathcal L_0$. Enclose each
coefficient of $\mathcal L_0U,\mathcal L_0^* Z$ by
\eqref{stressrep}, with separate auxiliary fields at trial orders.
For the adjoint one collects the coefficients of $L_f\psi,D_f\psi$
in the same integral before conjugation. Pair with the opposite
trial features to obtain the polynomial
$\dual{\mathcal L_0 U}{Z}$ in two ways. No estimate of an auxiliary minimiser is
required.
The quadrature nodes are the actual dyadic numbers. For a rule
of order $n$ the difference between the sampled and exact Gram
matrices of the Legendre basis is computed exactly; its
Hilbert--Schmidt norm $d$ gives an operator error $e=2d+d^2$, and
every inner product then carries a relative error at most
$e/(1-e)<10^{-12}$. Each factor of the residual has degree at most
17 except one factor of degree $7+7+10=24$ in the second harmonic,
which uses the rule of order 25 and a degree-ten surrogate for its
exponential. The residuals are enclosed with directed arithmetic
(A.2) and the restriction is evaluated in exact rationals (A.5).

Diffusion costs at most $5.1\ten{-9}$ in operator norm by the
geometric series. Put $e=\la_c(2\ten{-7}+.014\cdot2\ten{-5})$,
$f=\la_c(2\ten{-6}+.014\cdot10^{-4})+.000025$. The other errors
for the primal, adjoint and scalar are bounded respectively by
\begin{align*}
 &eT_D(U)+f\norm U_2,\qquad
       (eT_D(D_Z)+f\norm Z)/\sqrt\kappa,\\
 &e\int_1^{R_1}\sqrt{\log r}\norm{|U|D_Z}_{L^2_\theta}r\dd r+
                          f\int |U|D_Z .
\end{align*}
These are the ray and tensor estimates of Section~\ref{cross}.
For terms outside $D$ use the exterior supremum alone. For the
reference residuals take the constant $t$ order and add
$t_*/\sqrt\kappa$ times the reference mass norm. Sum the absolute
coefficients with the indicated radii, keeping the separate
references and their errors as in Section~\ref{cross}.

\subsection{Normalisation and local errors}
Differentiating \eqref{schur} at its zero, both complementary
corrections give null vectors, so $j_t/t_*$ is the mass pairing of the
trials. Differentiating the pairing polynomial with Cauchy's
inequality at radius $1-.00402$ puts it within $.000078$ of
$d_{\rm ref}$, or $.00584$ relatively. The compressions and changes to
$P_*,Z_{\rm trial}$ cost less than $.00005562$ and $.00004018$ in the two
trial norms. For the refined trials compare the scaled trials to the
fixed fields on the union of the two meshes before squaring; for the
constant coefficient a degree-nine correction is added on $8\,224$ of
$39\,066$ primal and $5\,492$ of $35\,860$ adjoint cells, using only basis
functions supported there so that the trace conditions persist. Define
the exact scales by projecting onto the original reference line. The
orthogonal correction costs at most the residual divided by $.088$, the
old projection has modulus at least $.979986$, and for bounds $a,b$ on
the two relative scale changes the pairing error is at most
$(1+a)(1+b)(1+.00584)-1$.

Beyond the trial join $154\,000<R<155\,000$ restore $C$ to the uniform
drift; its supremum there is below $.005$, the flux
$(C\cdot n)u+(u\cdot n)C-(u\cdot C)n$ has operator norm $|C|$, and a unit
test has trace norm at most $\kappa^{-1/4}$. For the inner steady error
use the Green kernel: with $L=\log R_1$, $\int q|v|^2\le W\norm{\grad
v}_{2,D}^2$ for fields zero on the cylinder, where $W$ is the supremum
over $x\in[0,L]$ of the integral against $q(y,\theta)$ of
\[
 \frac{\min(x,y)+H(|x-y|)+H(2L-x-y)}{2\pi},\qquad H(t)=-\log(1-\e^{-t}),
\]
by Schur's test on the Fourier modes of the mixed Dirichlet--Neumann
problem. With $q=r^2$ times the squared trial speed this gives
$\sqrt W<1.72241$ and $.46990$. The fourth-norm constant at mass weight
$K^2$ is at most $(12.56K^2)^{-1/4}$ by Young's and H\"older's
inequalities in Fourier variables. On the larger box this gives the
adjoint distance $.00003437$. After the scalar restriction the two
residuals are below $(.517961,.564000)10^{-6}$ and the trial distances
below $(28.77879,16.20412)10^{-6}$; division by $.088$ and addition give
the radii of Computation~\ref{tight}.

\section{Quadratic response estimates}\label{responsescheck}
We give the details for Computation~\ref{responsecomp}. The mean
and second harmonic require different inverses. The error in the
mean forcing is a divergence of an $L^2$ tensor and need not obey
the pointwise bounds imposed on the steady wake.

\subsection{The second harmonic}
Use the odd stream space, $\kappa_2=.1396046504387051$ to the
precision shown, and put $T=2\ii\om_0-A$ with $A$ the physical
linearisation. Computation~\ref{extra} gives
$\norm{T^{-1}}\le1.0011/.0733$ from the dual to the energy space.
Let $b$ be the second forcing of \eqref{responses} at $P_*$ and $l$
the functional $y\mapsto\B(y,\bar P_*;Z_{\rm trial})$. For trial
responses $h_0,d_0$ put $r=b-Th_0$, $q=l-T^*d_0$. Then
\[
 (h_0,l)+(r,d_0)=(b,d_0)+(h_0,q)
\]
with error at most $1.0011\norm r\norm q/.0733$. With $P,Z$ the
half-domain streams of the fixed fields, $w=r^{-1}$ and
$k=\sqrt{\kappa_2}$, the forcing and output against the features
$(wL_f\psi,kD_f\psi)$ of \eqref{stressrep} are
\[
 b=-\frac{\la}{4\sqrt2}(0,w^2 L_fP\, D_f^\perp P/k),\qquad
 l=\frac1{\sqrt2}\big(w(P_\theta Z_\xi-P_\xi Z_\theta),
                                -w^2 L_fP\,D_f^\perp Z/k\big),
\]
from $\curl\grad^\perp P=-w^2L_fP$. Expand the pencil about $\la_*$
with frequency $8.55605483$ and return to the true pencil with the
ray estimates of Section~\ref{cross}. The two residuals are below
$.00003613$ and $.000006472$, and the fixed-mode error is below
$3.922\ten{-9}$.

Let $a,b'$ be the two mode radii of Computation~\ref{tight},
$C_1,C_2$ the fourth-norm constants at $K=.186,.373$, $P_4,Z_4,H_4$ the
fourth norms of $P_*,Z_{\rm trial},h_0$ and $W=23.464021/4$. The forcing
and output changes have dual norms at most
\[
 R=W\sqrt2(P_4+C_1a/2)C_1a,\qquad
 S=(C_1+C_2)Z_4a+\sqrt2(P_4+C_1a)C_2 b'.
\]
With $[f,g]=\norm{|f||g|}_2$ and $N(f,g)^2=[f,g]^2+[\curl f,g]^2/.186^2$
the linear terms cost $WaN(P_*,d_0)+aN(h_0,Z_{\rm trial})+\sqrt2b'[h_0,P_*]$;
add $W(C_1a)^2\cdot.001249/\sqrt2+\sqrt2 H_4C_1ab'$ and
$(1.0011/.0733)\{R(S+.000006472)+S\cdot.00003613\}$. The directed
second-harmonic run gives a total below $1.1609643\ten{-7}$.

\subsection{The mean with fixed forcing}
Write $a_\infty$ for the full steady linearised form with disturbance
$C+g$, $f_0$ for the first forcing of \eqref{responses} at $P_*$ and
$j$ for either component of the rotated output. For the trial $m$ and
an adjoint trial $H$,
\[
 j(M_0)=f_0(H)+(j-a_\infty(\cdot,H))(m+v),
\]
and the residual is bounded separately on $m$ and on the unknown $v$.
The interior trials are splines of degree seven (primal) and six
(adjoint), joined at $R=1280$ and $1600$ to
\[
 \sigma a(T-\pi+\pi\chi(T)\operatorname{erfc} Y)
 +\frac{c}r\chi(T)Y\e^{-Y^2}
 +\sum_{n=1}^4\frac{b_n}r(R/r)^{n-1}\sin(n\theta),
\]
with $(\sigma,T)=(1,\theta)$ or $(-1,\pi-\theta)$, $Y=\sqrt{\la r}\sin(T/2)$
and $\chi$ a cutoff between $\pi/2$ and $3\pi/4$. Hermite lifts in
$\log r$ match values and slopes at the join, so no surface term
arises. The residuals use the curl representation \eqref{stressrep}
with the null pair $(H_1,D_fH_1+D_f^\perp H_2)$ subtracted; for the
exterior primal $H_1=J_M$, $H_2=\la(\partial_2F+C\cdot m)$ with
$J_F=r^{-2}L_fF$, and the harmonic part of the adjoint has explicit
traces. In $1280<r<1600$ the difference of the two transports and the
mode force is formed before bounding. The cells are the common
refinements ($215\,004$ primal and $269\,576$ adjoint cells per phase,
plus $3\,577$ tail cells), with directed rounding (A.2). Testing with
$H$ is legitimate after cutting its stream between $R$ and $2R$.

For observations near a sector boundary use a cutoff $\eta$ of slope
$D$ on the homogeneous adjoint row $\phi$, with $z=\curl\phi$,
$X=\norm{\eta^2\grad z}_2$ and $Y=\norm{\eta z}_2$. Testing the curl
equation against $\eta^4z$ gives $X^2\le4DXY+2\la DY^2$ and
$Y^2\le\norm\phi_2(X+2DY)$, so the factor on the enlarged velocity
norm is $4D+\sqrt{4D^2+2\la D}$, plus $2D$ for the whole gradient.

With $q=.77$, $\theta=.000142$, $c=(1-q(1+\theta))^{-1}$, $k=1.631$,
$L=23.49$ and $g_0=4.2\ten{-9}$, let $E$ be the inner gradient error,
$M$ the exterior tuple error and $n$ the trial gradient norm. The
split of Section~\ref{steady} gives
\begin{align*}
 P&=M+m_e,\quad A=c(m_a+\theta M),\\
 B&=.00169P+.06252A+\rho+2Lk^2\,1600g_0(E+n),\\
 E'&=2B+.00085P+.02842A,\\
 M'&=c\{24.25B+.03P+.9A+qm_a+.18\rho_w+o_c
                            +2Lk\cdot40\cdot805.6g_0(E+n)\},
\end{align*}
where $m_a=.00534$, $m_e=.0051$ and $\rho,\rho_w,o_c,n$ are the measured
interior residuals. At $(E,M)=(.019,1.85)$ the records give
$E'<.018439823$ and $M'<1.827266$; the comparison is positively
homogeneous, hence contracting on the same radii, and the regularity
argument of Section~\ref{steady} applies after adding the trial back.
The fixed-mode force is a divergence of a continuous quadratic stress,
so local $L^q$ regularity of the force suffices. The recentred output
radii are below $.119703$ and $1.354697$ millionths
(\code{linear/runs/verified/mean-gate.txt}).

\subsection{Identification for square-integrable stresses}
Let $G:V\to V^*$ be the gradient form and $J=\partial_1$ on solenoidal
tests. Give $\{u\in V:Ju\in V^*\}$ the graph norm and let
$\mathcal D_{\rm av}$ be the subspace of zero limiting disc average.
The full linearisation with positive diffusion is an isomorphism
$\mathcal D_{\rm av}\to V^*$ and agrees with the physical inverse.

First $G+\la J$ is such an isomorphism. Represent $f\in V^*$ as
$\diver T$, $T\in L^2$, and extend by zero; on solenoidal tests the
extension differs from a plane functional only by a bounded $H^{-1}$
defect $C_0$ in a fixed disc, obtained from a local lift and
Poincar\'e's inequality. With $Q=|\zeta|^2+\ii\la\zeta_1$ and $\Pi$
the solenoidal projection, the solution has transform
$\Pi(\ii\widehat T\zeta+\widehat C_0)/Q$, which is locally integrable
since $1/|Q|$ and $|\zeta|^2/|Q|^2$ are. Only a constant can be
missing, and it is the limiting average. Skew symmetry of the drift
on $\mathcal D_{\rm av}$ follows from a common annular Fourier truncation;
surjectivity from adding mass $\eps>0$, solving by coercivity and
passing to the limit in the plane formula.

Modulo a bounded rank-two term the extension is a plane field $a$
with $\norm{\grad a}_2^2+\la^2\norm{a_2}_2^2\le\norm T_2^2$. This
controls $\norm a_6$ and $\norm{Wa_1}_2$ for
$W=((1+r)(1+r-x_1))^{-1/2}$: use
$\sup_t\norm{a_1(t,\cdot)}_2^2\le\norm{\partial_za_1}_2\norm{a_2}_2$
and Schur's test with weight $W|t|^{-1/4}$ for the kernel
$(2\la)^{-1}\sqrt{\la/(4\pi|t|)}\exp(-\la z^2/(4|t|))$ of the
reciprocal multiplier. With $w=C+g$ and $S_0=(G+\la J)^{-1}$, all
products in $K=\la S_0\T(w)$ except $w_1v_1$ are compact into $L^2$;
the square of the remaining term is compact by these bounds and local
Rellich. Hence the index of $I+sK$ is zero for $0\le s\le1$. For
smooth compact forcing the solution in $X^{2,q}_0$ given by (H1$'$)
has square integrable gradient, velocity in $L^p$, $p=3q/(3-2q)\in(3,6)$,
zero average and $wv\in L^2$, so it lies in $\mathcal D_{\rm av}$. Such
data are dense, so closed range gives surjectivity and index zero
injectivity, and the inverses agree.

\subsection{Changing the mean force}
Let $\delta=p-P_*$ and take the trace-free part of
$S=\tfrac\la2\Re(P_*\otimes\bar\delta+\delta\otimes\bar P_*+\delta\otimes\bar\delta)$.
Put the square and the cross terms beyond 1280 in $S_\infty$. Extend
$w$ inside $T=1600$ by radial reflection of $C$ and harmonic extension
of the trace of $g$, both multiplied by $(1+r-T)_+$, to obtain $W$, and
solve on the plane
\[
 (-\Delta+\la\partial_1)a+\grad p_a
       =-\diver(S_\infty+\la[W,a]),\qquad \diver a=0 ,
\]
with $[\cdot,\cdot]$ the traceless symmetric sum. Replacing the wake by
its supremum in the first row would lose the estimate at low frequency,
so the two rows are treated separately. With $N=\ii\la\zeta_1/Q$,
$M=2\zeta_1\eta/k^2$ and $C_f=(\eta^2-\zeta_1^2)/k^2$ the rows act on
$X=W_1a_1-W_2a_2$, $Y=W_2a_1+W_1a_2$ by
\[
 N(2\eta^2/k^2)X+(\ii\la\eta C_f/Q)Y,\qquad -N(MX+C_fY),
\]
and on the prescribed stress with bounds $f_1=.26\norm{S_\infty}_{6/5}$,
$f_2=\norm{S_\infty}_2/\la$. Let $v,w_2,L$ bound
$\norm{W_1}_\infty,\norm{W_2}_\infty,\norm{W_2}_3$ and $H,J$ bound
$\norm{W_1d}_2,\norm{M(W_1d)}_2$ for the adjoint images $d$ of unit
tests, which satisfy $\sup_t\norm{d(t,\cdot)}_2\le(2\la)^{-1/2}$. With
$u=2w_2+\la H$ and $t_0=v+w_2$, elimination of the second row gives
the contraction constant
\[
 \alpha=2v+.26\la L+2w_2t_0+\la(vJ+w_2H)+ut_0^2/(1-t_0).
\]
The exterior envelope gives $(v,w_2,L)=(.052,.00016,.040)$, transverse
$L^2$ norms $1.62t^{-1/4},1.6t^{-5/4},4.4t^{-3/4}$ for
$C_1,\partial_tC_1,\partial_zC_1$, and then $H=1.01$, $J=.255$ and
$\alpha<.732$; the omitted part of $W_1$ costs below $.06902873<.08$.
With $A_1=(f_1+uf_2/(1-t_0))/(1-\alpha)$ and
$A_2=(f_2+t_0A_1)/(1-t_0)$ the directed tests give
\[
 \norm a_2<A_0=2.5\ten{-7},\qquad
 \max(\norm{\grad a}_2,\norm{p_a}_2)<3.19474\ten{-7}<G_0=3.2\ten{-7}.
\]
By uniqueness in the contraction, $a$ is reflection symmetric. Remove
its wall value by $c=\grad^\perp(\chi\psi_a)$ with a cutoff $\chi$
between $r=1$ and $2$; then $\norm c_2\le4.75A_0$ and
$\norm{\grad c}_2\le G_0+16.4A_0$. The correction to $a-c$ has the
compact sources $-\diver(S-S_\infty)$, $(-\Delta+\la\partial_1)c$ and
$-\la\diver([w,a-c]-[W,a])$, the last without a jump at 1600. The same
comparison as before, with $m_e=m_a=n=\rho_w=0$, maps $(.00259,.44)$
into $(.002500,.35432)$. Adding back $a-c$ gives an inner gradient
below $.00259474$; outside, the tuple part costs $.35\cdot.44$ and the
plane part has norm below $4\ten{-7}$. The sum lies in
$\mathcal D_{\rm av}$, so the identification applies. Testing the
changed force on the two adjoints gives totals below $.04125$ and
$.20818$ millionths.

\subsection{Changing the output}
Split each mode change into the measured difference at $s_*,0$ plus
its linear motion, and the remainder of Computation~\ref{tight}. For
measured parts $u,w$ the densities $|u|D_{Z_{\rm trial}}$ and $|P_*|D_w$
are integrated against unit inner energy with the Green estimate of
Section~\ref{spectest}, and against unit fourth norm with
$\norm\rho_{4/3}\le\sqrt{\norm\rho_1\norm\rho_2}$. Both motion radii
shrink by a factor at most $.15$, so one may take $.85$ times the
central bound plus $.15$ times the full bound. For remainder radii
$U,V$ the linear cost on $m$ is at most
$UN(m,Z_{\rm trial})+V[m,P_*]$ inside; for the unknown inner part it
is $U(.470+C_1\cdot.1982)+1.729V$ per unit energy, plus $12ab'$ for
the product of changes, where 12 bounds the angular multiplier by
splitting its kernel at frequency $10\,000$. Outside use the strain form
and the trace at 1600. The directed change runs cover $927\times99$
primal and $594\times102$ adjoint cells. In millionths the fixed mean
costs less than $.416094$, and the costs per unit of the three
changed-mean bounds, including the phase factor $1.006057$, are below
$16.406754$, $.006277855$ and $.008209592$. These are the bounds of
Computation~\ref{responsecomp}.

\section{Formal verification}\label{formal}
The final step of the proof is checked in the Lean proof assistant
with the Mathlib library; the files are in the folder \code{lean} of
the repository. The Lean theorem has the conclusion of Theorem~A,
stated for the objects defined in Lean: the exterior domain, the
spaces of Section~\ref{criterion}, Galdi's conditions, the steady
branch, the eigenvalue crossing and the periodic family, with every
number of Theorem~A. It also states the crossing derivatives and
$\la_\sigma,\om_\sigma$ for the normalisation by $p$ in
Section~\ref{side}. Lean checks that this conclusion follows from
four kinds of hypotheses, with no axioms beyond the three standard
ones of Lean (propositional extensionality, choice and quotient
soundness).

Lean does not check Corollary~\ref{smooth}, which was added in version 2.

\emph{(a) Published theorems.} Two: the description of the spectrum
of the exterior Oseen operator \cite[Prop.~3.3]{Galdi} and the
Fredholm property of index zero of the periodic operator
\cite[Lemma~3.5]{Galdi}.

\emph{(b) Certified computations.} Each is the comparison that a
program in \code{certificates} asserts on stored data, stated in Lean
for the exact quantities: the jet and trial-field tests of
Computations~\ref{jet} and~\ref{moving}; the cell sums and the mass of
the compressed polynomial of Computation~\ref{tight} and
Section~\ref{side}; the change of the base with the parameter of
Computation~\ref{extra}; the cell and separation records for
$k=1,\dots,12$ of Computation~\ref{separate}; and the signed
envelope of the base on the spline of Computation~\ref{basecomp};
and the projection Poincar\'e constants for degrees $2$ to $7$ of
Section~14.1 and A.5.
The folders are \code{oscillation/proof} and \code{verified/base}.

\emph{(c) Analytic steps.} The steps in the table are proved in the
sections named there and are hypotheses of the Lean theorem; Lean does
not check their proofs.

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{9.2cm}l@{}}
\toprule
Analytic step & Proved in\\\midrule
Steady fixed point: image and contraction & Sections~\ref{base}, \ref{steady}\\
Agreement of the two estimates at the fixed point & Section~4.5\\
Steady chart, index and identification & Section~\ref{regsteady}\\
Regularity and bound of the steady correction & Sections~\ref{regsteady}, \ref{vary}\\
Parameter derivatives of the steady correction & Sections~\ref{vary}, 6.3\\
Null lift and data of the reflection-even block & Sections~\ref{criterion}, \ref{cross}\\
Corrected modes at the zero & Sections~6.3, 14.4\\
Mean responses with fixed and changed force and output & Sections~\ref{side}, 15.2--15.5\\
Second-harmonic response & Sections~\ref{side}, 15.1\\
Phase coordinates and Fourier data of the reduction & Sections~\ref{reduction}, \ref{side}\\
Bounds of the base velocity for $r\ge1.797\ten5$ & Sections~9.3, 14.1\\
\bottomrule
\end{tabular}
\end{center}

\emph{(d) Data facts.} Six hypotheses state digit and row facts of
the stored record files, which are fixed by their SHA-256 digests.
They are checked when the files are compiled, by Lean's evaluator
rather than by its kernel.

Since the conclusion does not mention the hypotheses, the Lean
theorem says something about the flow only if its hypotheses hold for
the intended objects. For (a) and (b) this is the content of the cited
theorems and of the runs in the repository; for (c) it is the content
of the sections named; (d) rests on Lean's evaluator. Lean does not check this.

The results of the paper and their Lean names, all in
\code{Karman/Statement.lean} unless stated:

\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{7.4cm}>{\raggedright\arraybackslash}p{6.6cm}@{}}
\toprule
Result & Lean name\\\midrule
Theorem~A & \code{Karman.Wake.cylinder_wake_rem24} (\code{Karman/ConcreteWakeRem24.lean}), conclusion \code{CylinderWake}\\
Intervals $I$, $J$ & \code{I}, \code{J}\\
(i) steady branch, (H1$'$), decay & \code{SteadyBranch}, \code{Steady}, \code{H1}, \code{UniformDecay}\\
(i) bounds on $g$ & \code{WakeBounds}, \code{correction}\\
(ii) simple pair, single crossing, $\la_0,\om_0,\Rd$ & \code{Crossing}, \code{Simple}\\
(ii) (H2$'$), (H3$'$) & \code{H2}, \code{Resolvent}\\
(ii), (iii) periodic family, side, uniqueness, monotonicity, derivatives & \code{Family}, \code{Periodic}, \code{Translate}\\
$\St$, $\Rd$, $K_{\rm osc}$ & \code{St}, \code{ReD}, \code{K}\\
\bottomrule
\end{tabular}
\end{center}

\appendix
\section{Arithmetic and rounding}\label{rounding}
This appendix states once how the programs enclose their rounding
errors. No accuracy of a library elementary function, a floating-point
linear solve, an eigenvalue routine or a matrix product is assumed
anywhere. The compiled programs are built without fast-math, contraction
or reassociation (\code{-ffp-contract=off}, and \code{-frounding-math}
where the rounding mode is changed). Each executable tests the
floating-point format and the rounding mode at start. It clears the
status flags before the values it accepts are computed, and tests the
invalid, overflow and division flags after they are computed and before
it reports a verdict. A NaN that reaches a running maximum or minimum
is rejected explicitly. Gradual underflow is the processor default
without fast-math; its absolute error is charged in A.2. A program that
fails any test reports failure and contributes nothing. The table gives
the place of these tests in each family of compiled programs. In the
Python drivers the ball arithmetic of A.3 runs with NumPy set to raise
an exception on an invalid operation, overflow or division by zero; the
other Python programs use interval libraries or exact rationals (A.5).
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.38\textwidth}>{\raggedright\arraybackslash}p{.13\textwidth}>{\raggedright\arraybackslash}p{.25\textwidth}>{\raggedright\arraybackslash}p{.16\textwidth}@{}}
\hline
Programs&Flags cleared&Flags tested&On a NaN\\\hline
\code{verified/base}&at start&before each \code{PASS}&exit\\
\code{exterior/far3}: \code{far3.cpp}, \code{near3.cpp}, \code{enclosed.cpp}, \code{balance.inc}&for each target cell&before the cell is recorded, also underflow&flag, cell rejected\\
\code{exterior/strip_direct.cpp}&at start&before \code{PASS}&exit\\
\code{exterior/serial}: \code{d4_enclosed.cpp}&at start&at the end, also underflow; required by the driver&flag\\
\code{exterior/flux}: programs on \code{observed.h}&at start&before each \code{END} line and at exit&flag\\
\code{exterior/flux}: \code{witness.cpp}, \code{rotated.cpp}, \code{harmonic.cpp}&for each call&before returning&flag\\
\code{linear/tools}: \code{source.cpp}&at start&at the end, also underflow; required by the driver&flag\\
\code{linear/tools}: \code{front.c}, \code{ball.c}, \code{extract.c}; \code{exterior/flux}: \code{spline.cpp}, \code{ball.c}, \code{extract.c}&for each call&before returning&exit\\
\code{linear/tools}: \code{mean*.cpp}&at start&after the bounds, before the exit status&exit\\
\code{oscillation/proof}; \code{oscillation/tools}: \code{polyprod.cpp}&for each rounding scope or call&at its end, before output&exit\\\hline
\end{tabular}
\end{center}
The last column says what happens when a NaN reaches a running maximum
or minimum. Here ``exit'' means that the program stops with failure and
its buffered output is discarded, and ``flag'' that the invalid flag is
raised, so that the flag test rejects the result.

\subsection*{A.1. Integer fixed point}
The steady residual programs (\code{verified/base}) evaluate the spline
and its derivatives in signed integers with fixed binary units,
$U=2^{-116}$ for the two basis transforms and $Q=2^{-104}$ afterwards.
Every product of two 128-bit numbers is truncated towards zero and costs
at most one output unit; all additions, multiplications and conversions
are overflow checked. The local Taylor coefficients of the elementary
factors, the cell centres, half-widths and inverse half-widths are
enclosed in 190-bit ball arithmetic and then converted to integers with
a checked error of at most one unit. Each polynomial carries a
coefficient sum $n$ and a uniform error $r$ on its cell; a product is
charged $r_a(n_b+r_b)+n_ar_b$ plus one unit per retained multiplication
and the absolute value of every discarded term.

Differentiation in a spatial variable changes the unit. Write
$U(a,b)=0$ if $ab=0$ and $U(a,b)=1+\lfloor ab/2^{104}\rfloor$ otherwise.

\begin{lemma}\label{onestep}
Let the incoming coefficient be $(x+e)/2^{104}$ with $x\in\mathbb Z$,
$|e|\le r$, let the inverse half-width be $(A+f)/2^{104}$ with
$A\in\mathbb Z_{\ge0}$, $|f|\le1$, let the power be $n\ge1$ and let the
output unit be $S/2^{104}$ with $S\in\{1,2^{20}\}$. Put
$E=U(r,A+1)+U(|x|,1)$, $x'=n\operatorname{trunc}(xA/(2^{104}S))$ and
$r'=n(1+\lceil E/S\rceil)$. Then the exact differentiated coefficient,
in output units, lies in $[x'-r',x'+r']$.
\end{lemma}

\begin{proof}
In output units the coefficient is $n(x+e)(A+f)/(2^{104}S)$, and
$|e(A+f)+xf|\le r(A+1)+|x|$. Each nonzero product in $U$ is rounded up,
so the deviation from $nxA/(2^{104}S)$ is at most $nE/S$ before truncation of
the centre. Truncating $xA/(2^{104}S)$ costs less than one output unit, and
$\lceil E/S\rceil$ is computed exactly as the integer quotient plus the
indicator of a nonzero remainder.
\end{proof}

Applying the lemma successively to the radial and then the angular
exponents gives an enclosure of every spatial derivative through total
order three, starting from the initial radius of four units; $S=2^{20}$
occurs only at a third step. The parameter derivative is taken on the
polynomial: the $k$th coefficient is multiplied by $k2^{-k}$, each
inexact division costs one unit, and the uniform remainder is kept by
Cauchy's estimate on the half disc. The norms of the residual are then
summed in binary64 with upward rounding (A.2).

\subsection*{A.2. Binary64 with outward or upward rounding}
The convolution, strip, tail, source, flux, lift and oscillation
programs use IEEE binary64, with square root correctly rounded, in one
of two ways. The mean programs of Computation~\ref{responsecomp} use
the x87 extended format, $64$-bit significand, with upward rounding. Either all operations are rounded to nearest and every
endpoint is widened outward by an explicit relative factor (for
example $4.5\ten{-16}$ for products and $10^{-14}$ after elementary
functions in \code{exterior/far3}), or the rounding mode is set upward
and a lower bound is computed as the negative of an upper bound on the
negative. A basic operation then has relative error at most $u=2^{-53}$,
or $2^{-64}$ in the extended format,
plus an absolute $10^{-323}$ in the gradual range, and a path of $n$
rounded factors has relative error at most $\gamma_n=nu/(1-nu)$. Sums
with cancellation are charged through the absolute values of their
terms. Positive sums of at most $9\times10^6$ terms are enlarged by a
relative factor $1+10^{-7}$.

Elementary functions are computed by the programs themselves. The
exponential, logarithm, sine, cosine and inverse hyperbolic functions
use argument reduction by exactly representable multiples and Taylor
series whose remainders are bounded by geometric tails; the reduced
arguments and the tail bounds are checked in exact rational arithmetic
(\code{exterior/far3/enclosed_constants.py}). The scaled Bessel functions
$\e^tK_0(t),\e^tK_1(t)$ are tabulated at 9\,217 nodes with integer
nearest-number certificates (\code{exterior/far3/table_exact.py}), and
interpolated with derivative bounds from their gamma integrals
(Section~\ref{farcheck}). Where higher precision is needed, MPFR with
directed rounding at 150--192 bits encloses the values.

\subsection*{A.3. Ball arithmetic}
The energy comparison of Section~\ref{energycheck} uses balls with x87
extended midpoints and binary64 radii, with unit roundoffs $2^{-64}$ and
$2^{-53}$ respectively and MPFR for the Gauss nodes and weights. Opposite
rational signs of the Legendre polynomial at $\pm2^{-240}$ about each
candidate node bracket the Gauss roots. For centres $A,B$ and radii
$R,S$ the product is charged, entry by entry for inner dimension $k<2000$,
\[
 |A|(S+(k+3)2^{-63}|B|)+R(|B|+S),
\]
and the final positive binary64 sums are increased by a factor
$1+10^{-12}$.

\subsection*{A.4. Signed elimination}
A lower bound for a symmetric matrix is obtained by eliminating
variables in floating point and charging the errors to the diagonal.
Let $w_i>0$ be weights, $L_i$ a bound for the weighted input errors of
row $i$, and $B_i$ the weighted row sum of the absolute final entries
before the diagonal subtraction plus the absolute pivot products
$|y_{li}y_{lj}/d_l|$. If row $i$ meets at most $m$ updates and the
subtraction $p_i$ from its diagonal satisfies
\[
 (1-u)p_i\ge\{L_i+(\gamma_{m+3}+u)B_i\}/w_i,
\]
with $u=2^{-64}$, the unit roundoff of the x87 extended format in which
\code{linear/tools/front.c} eliminates, then the computed signed squares, with $p_i$ subtracted, give a lower
bound for the exact form. Expanding the updates backwards gives this
independently of the pivot signs, and weighted diagonal dominance
proves the comparison. The program \code{linear/tools/front.c} uses
$g_i=(m+6)2^{-63}$ and subtracts
$g_i((\mathrm{err}_i+\mathrm{norm})/w_i+|a_{ii}|)+10^{-280}$, which
dominates the required amount for at most 16\,000 variables in a front,
since $2(m+6)\,2^{-64}\ge\gamma_{m+3}+2^{-64}$ for $m\le16\,000$.
The number of negative pivots then bounds the negative index.

\subsection*{A.5. Exact rational arithmetic}
All final comparisons, the scalar implications of Sections~\ref{steady}--\ref{side},
the Gram comparisons of the quadrature rules and the margins are
evaluated in exact rational arithmetic (Python fractions and
\code{gmpy2}). Binary64 endpoints enter as the dyadic rationals they
denote; square and cube roots are bracketed by integer powering.
The lower bounds of the projection constants $M'_m$ of
Section~\ref{spectest} replace each spherical Bessel function by a
Taylor polynomial of degree 48 with its alternating tail bounded by
the first omitted term, and prove positivity on $(0,X_m]$ by
bisection with a second-order Taylor bound.
A strict comparison is required before any number is rounded for
printing.

\subsection*{A.6. Floating-point proposals}
The spline coefficients of the approximate flow, the trial fields of
Sections~\ref{cross} and~\ref{responsescheck}, the cell factorisations,
the test spaces of the energy comparison and the witnesses of the
observation bounds were proposed by floating-point calculations, whose
outputs are among the stored inputs. The tests use the stored
values exactly and bound the residuals that they leave; nothing depends
on how accurate the proposals were.


\begin{thebibliography}{99}

\bibitem{Amick}
C.~J.~Amick,
On Leray's problem of steady Navier--Stokes flow past a body in the plane,
Acta Mathematica \textbf{161} (1988), 71--130.

\bibitem{Book}
G.~P.~Galdi,
An Introduction to the Mathematical Theory of the Navier--Stokes Equations:
Steady-State Problems, 2nd ed., Springer Monographs in Mathematics,
Springer, New York, 2011.

\bibitem{FS}
R.~Finn and D.~R.~Smith,
On the stationary solutions of the Navier--Stokes equations in two dimensions,
Arch. Ration. Mech. Anal. \textbf{25} (1967), 26--39.

\bibitem{Jackson}
C.~P.~Jackson,
A finite-element study of the onset of vortex shedding in flow past variously shaped bodies,
J. Fluid Mech. \textbf{182} (1987), 23--45.

\bibitem{PMB}
M.~Provansal, C.~Mathis and L.~Boyer,
B\'enard-von K\'arm\'an instability: transient and forced regimes,
J. Fluid Mech. \textbf{182} (1987), 1--22.

\bibitem{Williamson}
C.~H.~K.~Williamson,
Oblique and parallel modes of vortex shedding in the wake of a circular cylinder at low Reynolds numbers,
J. Fluid Mech. \textbf{206} (1989), 579--627.

\bibitem{KM}
B.~Kumar and S.~Mittal,
Prediction of the critical Reynolds number for flow past a circular cylinder,
Comput. Methods Appl. Mech. Engrg. \textbf{195} (2006), 6046--6058.

\bibitem{GL}
F.~Giannetti and P.~Luchini,
Structural sensitivity of the first instability of the cylinder wake,
J. Fluid Mech. \textbf{581} (2007), 167--197.

\bibitem{SL}
D.~Sipp and A.~Lebedev,
Global stability of base and mean flows: a general approach and its applications to cylinder and open cavity flows,
J. Fluid Mech. \textbf{593} (2007), 333--358.

\bibitem{Barkley}
D.~Barkley,
Linear analysis of the cylinder wake mean flow,
Europhysics Letters \textbf{75} (2006), 750--756.

\bibitem{Galdi}
G.~P.~Galdi,
On Bifurcating Time-Periodic Flow of a Navier--Stokes Liquid Past a Cylinder,
Arch. Ration. Mech. Anal. \textbf{222} (2016), 285--315,
\href{https://doi.org/10.1007/s00205-016-1001-3}{doi:10.1007/s00205-016-1001-3}, arXiv:1506.02945v1.

\bibitem{GS}
M.~Golubitsky and D.~G.~Schaeffer,
Singularities and Groups in Bifurcation Theory, Vol.~I,
Applied Mathematical Sciences \textbf{51}, Springer, New York, 1985.

\bibitem{KPR1}
M.~Korobkov, K.~Pileckas and R.~Russo,
On convergence of arbitrary D-solution of steady Navier--Stokes system in 2D exterior domains,
Arch. Ration. Mech. Anal. \textbf{233} (2019),
\href{https://doi.org/10.1007/s00205-019-01359-8}{doi:10.1007/s00205-019-01359-8}.

\bibitem{KPR2}
M.~Korobkov, K.~Pileckas and R.~Russo,
Leray's plane steady state solutions are nontrivial,
Adv. Math. \textbf{376} (2021), Paper No. 107451,
\href{https://doi.org/10.1016/j.aim.2020.107451}{doi:10.1016/j.aim.2020.107451}, arXiv:1911.11546.

\bibitem{KR}
M.~V.~Korobkov and X.~Ren,
Leray's plane stationary solutions at small Reynolds numbers,
J. Math. Pures Appl. \textbf{158} (2022), 71--89.

\bibitem{Padhi}
J.~S.~Padhi,
A time-periodic flow past a cylinder,
preprint, 31 December 2026, hexagon:2612.13011.

\bibitem{Scott}
L.~R.~Scott,
The Strouhal Prize, 16 March 2025,
\url{https://people.cs.uchicago.edu/~ridg/prizes/strouhalprize.pdf}.

\bibitem{Tveide}
T.~Tveide,
A periodic flow past a circular cylinder,
preprint, 30 December 2026,
\href{https://doi.org/10.5281/zenodo.25775571}{doi:10.5281/zenodo.25775571}.

\bibitem{GW}
J.~Guillod and P.~Wittwer,
Optimal asymptotic behavior of the vorticity of a viscous flow past a two-dimensional body,
J. Math. Pures Appl. \textbf{108} (2017), 481--499.

\bibitem{VB}
G.~van Baalen,
Downstream asymptotics in exterior domains: from stationary wakes to time periodic flows,
J. Math. Fluid Mech. \textbf{9} (2007), 295--342,
\href{https://doi.org/10.1007/s00021-005-0200-8}{doi:10.1007/s00021-005-0200-8}.


\bibitem{AK}
G.~Arioli and H.~Koch,
A Hopf bifurcation in the planar Navier--Stokes equations,
J. Math. Fluid Mech. \textbf{23} (2021), Paper No.~70.

\bibitem{BBLV}
J.~B.~van den Berg, M.~Breden, J.-P.~Lessard and L.~van Veen,
Spontaneous periodic orbits in the Navier--Stokes flow,
J. Nonlinear Sci. \textbf{31} (2021), Paper No.~41.

\bibitem{LNO}
X.~Liu, M.~T.~Nakao and S.~Oishi,
Computer-assisted proof for the stationary solution existence of the Navier--Stokes equation over 3D domains,
Commun. Nonlinear Sci. Numer. Simul. \textbf{108} (2022), Paper No. 106223, \href{https://doi.org/10.1016/j.cnsns.2021.106223}{doi:10.1016/j.cnsns.2021.106223}.

\bibitem{CLN}
M.~Cadiot, J.-P.~Lessard and J.-C.~Nave,
Rigorous computation of solutions of semilinear PDEs on unbounded domains via spectral methods,
SIAM J. Appl. Dyn. Syst. \textbf{23} (2024), 1966--2017.

\bibitem{HW}
M.~Hillairet and P.~Wittwer,
On the existence of solutions to the planar exterior Navier--Stokes system,
J. Differential Equations \textbf{255} (2013),
\href{https://doi.org/10.1016/j.jde.2013.07.003}{doi:10.1016/j.jde.2013.07.003}.

\bibitem{Rivlin}
T.~J.~Rivlin,
Chebyshev Polynomials, 2nd ed.,
Wiley, New York, 1990.

\end{thebibliography}
\end{document}